\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{maincorollary}[maintheorem]{Corollary}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\title[Local factors of hypergeometric truncations]{Signed local factors, Newton polygons and ramification of hypergeometric truncations}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\hypersetup{pdftitle={Signed local factors, Newton polygons and ramification of hypergeometric truncations},pdfauthor={Vedran Menđušić and Santiago Pineda Montoya}}
\date{30 December 2026}
\newcommand{\ord}{v}
\newcommand{\OO}{\mathcal O}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\begin{abstract}
The derivative of a truncated hypergeometric polynomial determines
two signs above each residual zero, after a quadratic change at the
singular residue. We show that these signs occur equally often and
control every difference of power sums. This yields the leading
unit of the local discriminant and congruences between the two
factors in arbitrary height. At length $p^2$ we determine the local
splitting ramification index by a Taylor coefficient test,
including the case of a vanishing boundary by specialization. A residue rank determines the wild part of the global index. In particular the field of
all integral roots for the parameter $1/2$ has ramification index
exactly $p+1$ for every odd prime. At arbitrary height $e\ge2$
for the same parameter the index is divisible by $p^{e-2}(p+1)$.
A continued fraction obtained by differential coefficient extraction
gives the successive outer slopes. At the third height we obtain
a residue vector formula for three consecutive digits. For
parameter $1/2$ it gives the exact index $p(p+1)$ for every odd
prime. Over the maximal unramified base we identify a common cyclic
extension and determine its two ramification breaks. At the other three modular parameters with nonempty
reduction, the same cyclic extension occurs for $p\ge5$.
For independently reflected parameter digits the wild rank is
one, three or five, determined by a first derivative and a
boundary valuation. We also give a Kummer formula and a finite,
more costly index test for all patterns at every height.
For a unit boundary and zeros common to every digit we determine
all same-sign distances within each group of equal valuation
and express the wild exponent by successive joint ranks.
A simultaneous norm criterion detects equality in the lower
bound, also for shorter initial strings and arbitrary boundary.
A correction by characters of truncated unit groups gives the
exact degree beyond equality under explicit depth conditions.
At three for the half parameter the wild exponents in heights
four through ten are $2,3,7,12,18,25,36$. The last two
fields form successive elementary abelian layers of ranks
seven and eleven above height eight. The outer-root stabilizer
at ten is nonabelian of class two. We compute it by a
character transfer and an alternating commutator pairing.
For arbitrary digit patterns an iterated intersection of unit
norm groups computes the wild exponent, with at most the base-$p$
logarithm of the number of roots in changes of field for a
nonempty set. The proofs use the finite
differential identity of Li and Sun.
\end{abstract}
\maketitle
\tableofcontents
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[th:A]{\ref*{th:A}~signs}
$\cdot$ \hyperref[th:B]{\ref*{th:B}~multiple roots}
$\cdot$ \hyperref[th:C]{\ref*{th:C}~second digit}
$\cdot$ \hyperref[th:D]{\ref*{th:D}~prime squares}
$\cdot$ \hyperref[th:E]{\ref*{th:E}~global index}
$\cdot$ \hyperref[th:F]{\ref*{th:F}~digit pairs}
$\cdot$ \hyperref[th:G]{\ref*{th:G}~sectors}
$\cdot$ \hyperref[th:H]{\ref*{th:H}~rank}
$\cdot$ \hyperref[th:uniform13]{\ref*{th:uniform13}~uniformity}
$\cdot$ \hyperref[th:four14]{\ref*{th:four14}~reflection}
$\cdot$ \hyperref[th:tower15]{\ref*{th:tower15}~distances}
$\cdot$ \hyperref[th:correction16]{\ref*{th:correction16}~correction}
$\cdot$ \hyperref[cor:67exact16]{\ref*{cor:67exact16}~two spans}
$\cdot$ \hyperref[th:normtower16]{\ref*{th:normtower16}~norms}
$\cdot$ \hyperref[th:joint17]{\ref*{th:joint17}~height ten}.\par\endgroup\medskip

\section{Introduction and results}
Our starting object is a monic local factor $W$ with roots in
one open residue disc, together with an analytic unit $B$
such that $W'(x)^2=\eta^2 B(x)^2$ at each root. The two
choices of sign define complementary root sets. Truncations
supply this structure through a differential identity, and
their residual digits supply the extra nonvanishing needed
for the Newton polygons. At the level of wild ramification a
second abstraction is useful. A monic polynomial with specified
root distances admits the residue calculation of
Theorem~\ref{th:H}, irrespective of the differential identity.

Li and Sun \cite[Theorem 6.2, Corollaries 6.3 and 6.5]{LS}
determine derivative valuations above regular residual zeros, calculate
the field in residual multiplicity two and obtain lower bounds on
ramification at higher multiplicity. At length $p^2$ and $s=1/2$
their bound already gives at least $p+1$ by integrality for $p\ge5$,
and at least two for $p=3$. Our contribution in this example is an
upper bound matching the first lower bound and the exact index four
at three. In general different
residues can produce tame and wild extensions at the same length.
The distinction comes from how the two signs of the derivative
are distributed inside a single residue class.
Theorem~\ref{th:zeroindex} completes the second-height index formulas
at a vanishing boundary.

Let $p$ be odd, $e\ge1$, $q=p^e$, $s\in\Z_p$ and $v(p)=1$ in
$\overline{\Q}_p$. Set $(u)_k=\prod_{i=0}^{k-1}(u+i)$ and
\[
 a_k=\frac{(1/2)_k(s)_k(1-s)_k}{(k!)^3},\qquad
 F(z)=\sum_{k=0}^{q-1} a_k z^k,\qquad b=2a_q.
\]
We call $b$ the boundary coefficient. Except in
Section~\ref{sec:zero} and subsequent statements explicitly allowing zero, assume $b\ne0$. Write
$m=v(b)$, $d=e+m/2$. All coefficients are integral since
$(u)_k/k!=(-1)^k\binom{-u}k$ is the limit of integral binomial
coefficients. A bar denotes reduction in the residue field.
Take a finite unramified extension $K/\Q_p$ containing a lift
$\lambda$ of a zero of $\bar F$. Since $F(0)=1$, the lift is a unit.
Use one of the following coordinates, choosing $\lambda=1$ in
the second row.
\begin{equation}\label{coords}
\begin{array}{c|c|c}
 & G(X)& \eta^2\\\hline
 \bar\lambda\ne1& F(\lambda+X)&
 q^2 b\lambda^{q-2}/(1-\lambda)\\
 \bar\lambda=1 & F(1-X^2)&4q^2 b
\end{array}
\end{equation}
Choose a square root $\eta$, put $D=K(\eta)$, and denote by $W$
the monic product of all factors $X-x$ of $G$ with $v(x)>0$,
counting multiplicities. We include $x=0$ by setting $v(0)=+\infty$.
Write $G=WU$, $u_0=U(0)$, and $E_X$ for the ramification index over
$K$ of the splitting field of $W$. Write $E_z$ for the analogous
index of the original roots above $\bar\lambda$. Positive valuation
means membership in the open unit disc, without restriction to
rational points.

\subsection{Main results}
\begin{maintheorem}[Signed factors]\label{th:A}
For the polynomials in \eqref{coords} the roots of $W$ are simple,
$u_0$ is a unit, and $\deg W=2n<q$. There is a factorization
$W=P_+P_-$ into monic degree-$n$ polynomials over $\OO_D$.
Each root $x$ generates an extension of $K$ containing $D$. Assign
$x$ to $P_\pm$ by the residue of $G'(x)/\eta$, equal to $\pm1$.
For each integer $j\ge0$ and each $1\le i\le n$,
\begin{align}
 v\left(\sum_{P_+(x)=0}x^j-\sum_{P_-(x)=0}x^j\right)&\ge d,
 \label{power}\\
 v\left([X^{n-i}](P_+-P_-)\right)&\ge d-\lfloor\log_p i\rfloor .
 \label{coeff}
\end{align}
The discriminant with the convention $\prod_{i<j}(x_i-x_j)^2$
satisfies
\[
 \frac{\disc W}{(\eta/u_0)^{2n}}\in1+p\OO_K,\qquad
 0\le v(\disc P_\pm)\le n\lfloor\log_p n\rfloor .
\]
\end{maintheorem}
The proof in Section~\ref{sec:signs} also gives a general criterion
for polynomials outside this family. In the regular coordinate the
square class of the discriminant is
$[b\lambda(1-\lambda)]^n$. The valuation alone loses the unit in
this class.

\begin{maintheorem}[A repeated residual zero]\label{th:B}
In \eqref{coords}, if $n=p+1$, every root of $W$ satisfies
\[
 v(x)=1/(p+1),\qquad E_X=p+1.
\]
All differences within each sign have valuation $1/(p+1)$.
Each root has exactly one opposite-sign partner at distance
of valuation $d-2p/(p+1)$, and all other differences have valuation
$1/(p+1)$. In particular $v(G(0))=2$.
\end{maintheorem}

\begin{maintheorem}[A zero in the second digit alone]\label{th:C}
In \eqref{coords}, suppose $n=p$. Put $g_i=[X^i]G(X)$ and define
the residues
\[
 u=\overline{g_p/(p g_{2p})},\qquad
 w=\overline{g_0/(p^2g_{2p})}.
\]
The fractions are integral. Let $A,B$ be the roots of
$Y^2-uY+w$ in the algebraic closure of the residue field, with
$A\ne0$ if possible. Then
\[
 E_X=(p-1)
 \begin{cases}
 1 & A=B=0,\\
 p & A\ne0,\quad B/A\in\Fp,\\
 p^2 & A\ne0,\quad B/A\notin\Fp .
 \end{cases}
\]
\end{maintheorem}

The proofs are in Sections~\ref{sec:tame} and \ref{sec:wild}.
Both statements apply at any height at which their indicated
multiplicities occur. For the remaining case $n=1$, the factors
are linear and $E_X=1$ for even $m$, $2$ for odd $m$.

\begin{maincorollary}[Second prime power]\label{th:D}
At $q=p^2$, $b\ne0$, each residue gives $n\in\{1,p,p+1\}$.
At a regular residue $E_z=E_X$. Above $1$, $E_z=1$ if $n=1$.
Above $1$ with $n>1$ one has
\[
 E_z=
 \begin{cases}
 E_X/2 & m\ \text{odd and } E_X\equiv2\pmod4,\\
 E_X &\text{otherwise}.
 \end{cases}
\]
In particular, for $s=1/2$, if $L$ is generated over $\Q_p$ by
all integral roots of $F$, then
\[
 e(L/\Q_p)=p+1 .
\]
\end{maincorollary}

Section~\ref{sec:descent} proves this assertion. It concerns each
individual residual splitting field. For general $s$ the wild
subfields from distinct residues need not be identified by an
index computation alone.

\subsection{A single rank for all wild residues}
To combine local indices one must account for intersections of the
wild fields. The next test only uses the reduction of Taylor
coefficients. At each residue giving $n=p$ define
\begin{equation}\label{eq:beta}
 \beta=\tfrac12\left(
 \overline{g_{p+1}/(p g_{2p})}
 - u\,\overline{g_{2p+1}/g_{2p}}\right),\qquad
 \rho^{p-1}=-\beta\quad\text{in }\overline{\Fp}.
\end{equation}
Coefficients beyond the degree are zero. We prove that $\beta\ne0$.
Use both roots $A,B$ of Theorem~\ref{th:C} and collect the two
numbers $A/\rho^p,B/\rho^p$ from each such residue. Different choices
of $\rho$ rescale the pair by a member of $\Fp^\times$.

\begin{maintheorem}[Global index]\label{th:E}
For $q=p^2$ and $b\ne0$, let $h$ be the dimension over $\Fp$ of
the span of the collected numbers in $\overline{\Fp}$. Let $N_0$
be the least common multiple of the prime-to-$p$ parts of the
indices $E_z$ over all residual zeros. Empty data give $h=0$,
$N_0=1$. The field $L$ of all integral roots over $\Q_p$ satisfies
\[
 e(L/\Q_p)=N_0p^h .
\]
\end{maintheorem}
The proof in Section~\ref{sec:global} derives a residual additive
equation directly from each signed factor. Thus the formula also
records intersections even when the residue fields differ.

\subsection{Higher powers}
Theorems~\ref{th:continued} and \ref{th:F} turn the descending
positions of the vanishing digits into a continued fraction and
explicit Newton slopes. In particular for $s=1/2$,
\[
  p^{e-2}(p+1)\mid e(L_e/\Q_p)\qquad(e\ge2),
\]
where $L_e$ is generated by all integral roots at length $p^e$.
At $e=3$ the index in this example is $(p+1)p^{h_3}$ with
$h_3\ge1$ given by the individual resolvents of
Corollary~\ref{cor:joint}. Equivalently, Theorem~\ref{th:H}
and Proposition~\ref{prop:taylor3} give $h_3$ by a finite
residue calculation directly from Taylor coefficients.
We prove $h_3=1$ in Theorem~\ref{th:uniform13}. The proof combines
a congruence modulo $p^2$, normalized Cartier extraction and
two moment estimates from \cite[Theorem~6.1]{Return}. Only the
regular residues require that companion result. At the singular
residue the bracket in Theorem~\ref{th:continued} suffices.
Theorem~\ref{th:four14} treats the four modular signatures and
independent reflections of their first three parameter digits.
The sign of the supersingular return can change, while the four
exact signatures have identical ramified fields over the maximal
unramified base when the root sets are nonempty. The calculation
also detects two distinct ways for the rank to increase under
parameter variation. Corollary~\ref{cor:all14} extends the
divisor to every height for the repeated digit patterns there.
Theorem~\ref{th:finite} covers all
other patterns by an exhaustive precision bound.
Theorem~\ref{th:normtower16} gives a second formula for the wild
exponent at every height and for every pattern. For $n\ge1$
distinct roots it uses at most $\lfloor\log_p n\rfloor$ changes
of field. At each step take the index of the intersection of
unit norm groups from the irreducible factors. The product of
these indices is $p^{h_e}$. The initial tame enlargement and
the precisions of the finite unit groups are explicit.

Theorem~\ref{th:tower15} replaces this search for zeros common to
all digits at unit boundary by a tower of elementary abelian
extensions. Corollary~\ref{cor:strings15} allows arbitrary boundary
and strings of different lengths beginning at digit zero. Even for the half parameter, the groups in this tower
cannot in general all have order $p$. At $p=3$ the change occurs
at height six. We detect it using two traces of series in even
powers of an outer root. The obstruction is visible in the
original coordinate, independently of the choice of sign.
Proposition~\ref{prop:normgeneral15} gives a finite test for
the minimum wild exponent in the full setting of
Corollary~\ref{cor:strings15} when the longest string has
length at least three. It asks for one unit satisfying additive
congruences across the different root fields.
When those congruences fail at the last levels,
Theorem~\ref{th:correction16} computes a conjugate span after
a correction on principal units.
Corollaries~\ref{cor:67exact16} and~\ref{cor:eight16} give the
first three nonminimal indices for the half parameter at three,
\[
  e=6\colon\ 4\cdot3^7,\qquad
  e=7\colon\ 4\cdot3^{12},\qquad
  e=8\colon\ 4\cdot3^{18}.
\]
The same supersingular residue discs occur in \cite{Return}.
There the observable is a weighted moment transported around
a disc. Here we keep the individual zeros of the truncation
and recover the ramification of their joint field.

What changes when the common subfield ceases to be normal?
At height ten the missing information is a commutator pairing.
For $p=3$, $s=1/2$, let $E_e$ be the splitting field of all
integral roots over the maximal unramified base, $h_e$ its
wild exponent and $S_e$ the stabilizer of a root minimizing
$v(1-z)$. Theorem~\ref{th:joint17} gives the further values
\[
 h_9=25,\qquad h_{10}=36,\qquad
 S_{10}'\simeq C_3^3,\qquad S_{10}/Z(S_{10})\simeq C_3^4 .
\]
Here $C_m$ denotes a cyclic group of order $m$. In particular the
formula $\binom{e-1}{2}-3$ agreeing with heights five through
nine fails at ten. The finite checks start again with the
defining polynomials. The class-two calculation rests on a
general commutator test, Proposition~\ref{p:wedges17}.
A presentation over a degree-$108$ intermediate field and
its simultaneous root stabilizers are given in
Proposition~\ref{p:sectors17}.

\section{Proof strategy and dependencies}
The key is a residue sum applied to a square root of a unit power
series. Bounding individual derivatives would give only one
equation for all distances from a fixed root. Instead the residue
sum constrains two monic factors separately.
\begin{center}
\begin{tikzpicture}[node distance=7mm and 6mm,
 basic/.style={draw,rounded corners=1.2pt,align=center,inner sep=4pt,
 font=\small,text width=55mm},
 mainResult/.style={basic,thick,fill=gray!10},
 ext/.style={basic,dashed,draw=citeblue},arr/.style={-Stealth}]
\node[ext](in){Li--Sun \cite[\S6]{LS}\\boundary and residual digits};
\node[basic,right=of in](trace){Lemma~\ref{lem:trace}\\integral residue sum};
\node[basic,below=of in](bd){Lemma~\ref{lem:boundary}\\analytic square root};
\node[mainResult,below=of trace](a){Theorem~\ref{th:A}\\equal signs and coefficients};
\node[mainResult,below=of bd](b){Theorem~\ref{th:B}\\$n=p+1$};
\node[mainResult,below=of a](c){Theorem~\ref{th:C}\\$n=p$};
\node[mainResult,below=of c,xshift=-30mm](d){Corollary~\ref{th:D}\\descent and index};
\node[mainResult,right=of d,text width=27mm](e){Theorem~\ref{th:E}\\global index};
\draw[arr](d)--(e);
\draw[arr](in)--(bd);\draw[arr](trace)--(a);\draw[arr](bd)--(a);
\draw[arr](a.south west)--(b.north east);\draw[arr](a)--(c);
\draw[arr](b)--(d);\draw[arr](c)--(d);
\end{tikzpicture}
\end{center}
The dashed box gives the source of the identities rederived below.
Shaded boxes are the main results. The case $n=1$ of
Theorem~\ref{th:A} also enters Corollary~\ref{th:D} directly. Theorem~\ref{th:E} also uses the scaling argument of Theorem~\ref{th:C}
and specializes to Corollary~\ref{cor:Frob}. Theorem~\ref{th:zeroindex}
uses Theorems~\ref{th:A}--\ref{th:C} and \ref{th:E}, together
with Proposition~\ref{prop:zero} and a separate descent.

\begin{center}
\begin{tikzpicture}[node distance=5mm and 6mm,
 basic/.style={draw,rounded corners=1pt,align=center,inner sep=4pt,
 font=\small,text width=53mm},
 arr/.style={-Stealth}]
\node[basic](a){Theorem~\ref{th:A}\\and coefficient extraction};
\node[basic,right=of a](b){Theorem~\ref{th:continued}\\continued fraction};
\node[basic,below=of a](c){Theorem~\ref{th:finite}\\finite index test};
\node[basic,below=of b](d){Theorem~\ref{th:F}\\successive slopes};
\node[basic,below=of c](e){Corollary~\ref{cor:joint}\\Kummer rank};
\node[basic,below=of d](f){Theorem~\ref{th:G}\\cyclic sectors};
\draw[arr](a)--(b);\draw[arr](a)--(c);\draw[arr](b)--(d);
\draw[arr](d)--(f);\draw[arr](f)--(e);
\end{tikzpicture}
\end{center}
The specialization proof of Theorem~\ref{th:zeroindex}
also supplies continuity in the higher index formulas.
Theorem~\ref{th:G} supplies the distance hypotheses for
Theorem~\ref{th:H}. The bracket in Theorem~\ref{th:continued}
also enters Proposition~\ref{prop:taylor3}.
For Theorem~\ref{th:tower15} we return to the same bracket at
each slope of Theorem~\ref{th:F}. Two successive Laurent
coefficients after Cartier extraction determine the polygon
centred at a root. This argument is independent of the companion
moment estimates. The numerical assertions at three and the simultaneous norm
test in Proposition~\ref{prop:normgeneral15} use local class
field theory. For the nonminimal indices the final steps are
\begin{center}
\begin{tikzpicture}[node distance=6mm and 6mm,
 basic/.style={draw,rounded corners=1.2pt,align=center,inner sep=3pt,
 font=\small,text width=48mm},
 arr/.style={-Stealth}]
\node[basic](a){Theorem~\ref{th:tower15}\\distances and different};
\node[basic,right=of a](b){Norm equations\\\eqref{eq:bad16} and \eqref{eq:coeff16}};
\node[basic,below=of a](c){Theorem~\ref{th:correction16}\\corrected unit character};
\node[basic,below=of b](d){Corollaries~\ref{cor:67exact16}, \ref{cor:eight16}\\conjugate span};
\draw[arr](a)--(c);\draw[arr](b)--(c);
\draw[arr](b)--(d); \draw[arr](c)--(d);
\end{tikzpicture}
\end{center}

Theorem~\ref{th:normtower16} is independent of the distance
argument in this diagram. It uses norm limitation, the maximal
subgroups of finite $p$-groups and a tame base extension.
For the exact calculation in Theorem~\ref{th:joint17}, the
arrows below show where the arithmetic and group arguments meet.
The unit rows also give independent evidence about overlaps
between successive fields. All input arrays are included in the
source of the last table.
\begin{center}
\begin{tikzpicture}[node distance=5mm and 6mm,
 basic/.style={draw,rounded corners=1.2pt,align=center,inner sep=4pt,
 font=\small,text width=55mm},
 mainResult/.style={basic,thick,fill=gray!10},
 ext/.style={basic,dashed,draw=citeblue},arr/.style={-Stealth}]
\node[ext](a){Local reciprocity\\and norm limitation \cite{CFT15}};
\node[basic,right=of a](b){Eisenstein tests \eqref{eq:hensel17}\\and embeddings};
\node[basic,below=of a](c){Unit rows \eqref{eq:row17}\\and restriction \eqref{eq:transfer17}};
\node[basic,below=of b](d){Coordinate test \eqref{eq:coef17}\\and span \eqref{eq:five17}};
\node[basic,below=of c](e){Central extension\\Section~\ref{s:transfer17}};
\node[basic,below=of d](f){Alternating forms\\Proposition~\ref{p:wedges17}};
\node[mainResult,below=of e](g){Degrees and layers\\Theorem~\ref{th:joint17}};
\node[mainResult,below=of f](h){Stabilizers\\Proposition~\ref{p:sectors17}};
\foreach \s/\t in {a/c,b/c,c/d,c/e,d/f,e/f,e/g,f/g,f/h,h/g}
 \draw[arr](\s)--(\t);
\end{tikzpicture}
\end{center}

\section{Boundary and residual multiplicities}\label{sec:boundary}
We give the short derivation so that all uses of the finite truncation
are explicit. For $t\in\Z_p$ put $t^\dagger=(t+r)/p$ where
$r\in\{0,\ldots,p-1\}$ represents $-t$ modulo $p$. Write
$s_0=s$, $s_{j+1}=s_j^\dagger$ and $F_{t,p}$ for the length-$p$
polynomial with parameter $t$.

\begin{lemma}[Boundary and signs]\label{lem:boundary}
In the notation above,
\[
 b\in s_e(1-s_e)(1+p\Z_p),\quad
 \bar F=\prod_{j<e}\bar F_{s_j,p}^{\,p^j},\quad
 n=\sum_{\substack{0\le j<e\\\bar F_{s_j,p}(\bar\lambda)=0}}p^j .
\]
Every root $x$ of $W$ is simple, and there exists a single
$H\in\OO_K[[X]]$ with $H(0)\in1+p\OO_K$ such that
\[
 G'(x)^2=\eta^2 H(x)^2\qquad(W(x)=0).
\]
\end{lemma}
\begin{proof}
For the first two identities we use Li--Sun
\cite[Lemma 6.1]{LS}. In $(t)_q/q!$ isolate the factors divisible
by $p$. Their quotient is $(t^\dagger)_{q/p}/(q/p)!$.
The remaining quotient reduces to one since all nonzero residues
occur equally often on either side. Iterate and use
$(1-t)^\dagger=1-t^\dagger$ and $(1/2)^\dagger=1/2$.
Also $(1+X)^{-t}\equiv(1+X)^r(1+X^p)^{-t^\dagger}\pmod p$
by continuity of binomial coefficients. Comparison at $pi+j$
with $0\le j<p$ gives the digit factorization for each of the
three parameters, with matching signs since $p$ is odd.
The degree of $\bar F_{t,p}$ is $\min(r,p-1-r)$ by the same
coefficients. Hence $\deg\bar F\le(q-1)/2$.

Let $\theta=z\,d/dz$, $c=s(1-s)$, and set
\[
 J(f)=(1-z)(2f\theta^2 f-(\theta f)^2)-zf\theta f-czf^2 .
\]
In $\theta J(f)$ the two terms containing
$(\theta f)(\theta^2 f)$ cancel, leaving
$2f(\theta^3-z(\theta+1/2)(\theta+s)(\theta+1-s))f$.
The coefficient ratio in $F$ leaves only $-q^3a_qz^q$ after
application of the operator in parentheses. Integrating each
monomial with zero constant term as in \cite[(3.5), (6.1)]{LS}
gives
\begin{equation}\label{eq:J}
 J(F)=-q^2b z^q T(z),\qquad
 T(z)=\sum_{k<q}\frac{q a_k}{q+k}z^k\in1+p\Z_p[z].
\end{equation}
Indeed $v(q+k)=v(k)<e$ for $0<k<q$.

At length $p$ the reduction of $J$ vanishes. At a zero of
multiplicity $h$ with leading coefficient $a$ and residue
$\ell\ne0,1$, the coefficient in order $2h-2$ is
$\ell^2(1-\ell)a^2h(h-2)$. At $1$ the coefficient in order
$2h-1$ is $-a^2 h(h-1)$, the additional $-a^2h$ coming from
$-zf\theta f$. Since $1\le h<p$, the multiplicities are two
and one respectively, extending the same calculation in
\cite[Proposition 3.3]{LS} to $1$. The second coordinate in
\eqref{coords} doubles the latter multiplicity.

To count roots, write $F=\prod_\alpha(1-z/\alpha)$ in a splitting
field, with multiplicities. No $\alpha$ has positive valuation since the
constant term is one. Negative valuations contribute constant factors
upon reduction. This proves the count for the first coordinate.
In the second each $\alpha$ reducing to $1$ has two preimages
counted with multiplicity. The roots under consideration form a
Galois-stable set, so $W\in\OO_K[X]$, and monic division gives
$U\in\OO_K[X]$. The multiplicity just computed implies
$\bar U(0)\ne0$ and $2n\le q-1$.

At an integral zero $z$ of $F$, \eqref{eq:J} yields
\[
 (1-z)F'(z)^2=q^2b z^{q-2}T(z).
\]
Thus $z\ne1$, and the derivatives in both coordinates are nonzero.
In the first coordinate $H^2$ can be taken to be
$(1+X/\lambda)^{q-2}(1-\lambda)T(\lambda+X)/(1-\lambda-X)$.
In the second it is $(1-X^2)^{q-2}T(1-X^2)$ by the chain rule.
Both constant coefficients reduce to one. Lift the square root
at zero starting at one modulo $p$ and solve successively in
$X$ by division by twice the constant root, a unit. This gives
the required convergent series on the open disc.
\end{proof}

\section{Signed residues and local discriminants}\label{sec:signs}
\begin{lemma}[Integral residue sum]\label{lem:trace}
Let $W$ be monic and separable over a complete discrete valuation
ring, with all roots of positive valuation. For any integral power
series $B$,
\[
 \sum_{W(x)=0}\frac{B(x)}{W'(x)}
\]
belongs to the ring. Its residue is the coefficient of
$X^{\deg W-1}$ in $\bar B$.
\end{lemma}
\begin{proof}
For a polynomial, interpolate the remainder modulo $W$ using
$W(X)/((X-x)W'(x))$ and take its leading coefficient in degree
$\deg W-1$. Monic division is integral and modulo the maximal
ideal reduces to truncation since $\bar W=X^{\deg W}$.
For a series use polynomial truncations. Each summand converges
since $v(x)>0$ and $W'(x)$ is fixed and nonzero. The ring and
each of its residue classes are closed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:A}]
Write $\epsilon_x=G'(x)/(\eta H(x))\in\{1,-1\}$ by
Lemma~\ref{lem:boundary}. In particular $K(x)$ contains $\eta$
and the two sets are Galois-stable over $D$. Since the series $H/U$
is integral,
\begin{equation}\label{eq:trace}
 \sum_{W(x)=0}\epsilon_x x^j
 =\eta\sum_{W(x)=0}\frac{x^j H(x)}{U(x)W'(x)}\ \in\ \eta\OO_K
 \qquad(j\ge0).
\end{equation}
Here we used $G'(x)=U(x)W'(x)$ and
Lemma~\ref{lem:trace}. Equality of valuations holds at $j=2n-1$
since $H(0)/u_0$ is a unit. At $j=0$ the left side is a rational
integer of absolute value at most $2n<p^e$ divisible by $p^e$.
It is zero. This proves the balance assertion and \eqref{power}.

Reverse the monic factors, writing $R_\pm(Y)=Y^nP_\pm(1/Y)$.
Their quotient has formal logarithm
\[
 \log(R_+/R_-)=-\sum_{j\ge1}
 \left(\sum_x\epsilon_x x^j\right)Y^j/j .
\]
Through order $i\le n$ all its positive coefficients have valuation
at least $a=d-\lfloor\log_p i\rfloor\ge1$. In the exponential the
term of power $r\ge1$ in this logarithm has valuation at least
$ra-v(r!)\ge a$, since $\sum_{j\ge1}\lfloor r/p^j\rfloor<r$.
Multiplication by $R_-$ proves \eqref{coeff}. There is no restriction
on analytic convergence of the logarithm because each coefficient
uses only finitely many operations.

The derivative product for $\disc W$ contributes the parity factor
$(-1)^{n(2n-1)}$. The product of signs contributes $(-1)^n$.
These cancel. Each $H(x)/U(x)$ reduces to $1/\bar u_0$. The
normalized discriminant therefore reduces to one and lies in
$K$, proving its stated precision. For a root of $P_+$ we have
\[
 v(P_+'(x))=d-v(P_-(x))\le\lfloor\log_p n\rfloor
\]
because $P_-(x)=(P_--P_+)(x)$. Interchanging signs gives the other
inequality, and multiplication over the roots gives both
discriminant bounds. This completes Theorem~\ref{th:A}.
\end{proof}

\begin{remark}[Generality]
The residue proof only needs $G=WU$, $U(0)$ a unit, a separable
factor $W$ reducing to a power of $X$, and
$G'(x)^2=\eta^2 H(x)^2$ at its roots with $H$ an integral analytic
unit and $H(0)\equiv1$. It works over any finite extension of
$\Q_p$ with $p$ odd, $\eta^2$ in the base, $v(\eta)=d\ge e$ and
$\deg W<p^e$. The normalized unit conclusion uses the maximal
ideal of the base in place of $p\OO_K$. In contrast, the following
ramification arguments use an unramified base.
\end{remark}

For later use note that every nonleading coefficient of $P_\pm$
has valuation at least one. Indeed their average polynomial is
fixed by the Galois group over $K$ since it permutes the two
signs. Its nonleading coefficients have positive valuation, hence
valuation at least one in $K$. The half-difference has the same
bound by \eqref{coeff}.

\section{Two consecutive vanishing digits}\label{sec:tame}
\begin{proof}[Proof of Theorem~\ref{th:B}]
Set $n=p+1$. Write $P=P_+$, $Q=P_-$, interchanging the labels when
needed. In $Q-P$ the coefficients of $X^j$ for $j\ge2$ have
valuation at least $d$, while the last two have valuation at
least $d-1$. To sharpen the estimate for the constant coefficient,
use the Newton identity in degree $p+1$ for the reversed quotient.
Writing $R_+/R_-=1+\sum_{i\ge1}r_iY^i$ and
$S_j=\sum_x\epsilon_x x^j$, one has
\[
 (p+1)r_{p+1}=-S_{p+1}-\sum_{j=1}^{p} S_jr_{p+1-j}.
\]
All $r_i$ are integral by power series division, so
$v(r_{p+1})\ge d$. On multiplying back by $R_-$ the term $r_p$
is multiplied by a nonleading coefficient of valuation at least
one. Consequently the constant coefficient of $Q-P$ has valuation
at least $d$.

For any root $x$ of $P$ put $a=v(x)>0$. We have
\[
 v(Q(x))\ge d-1+\min(a,1),\qquad
 v(P'(x))\le1-\min(a,1).
\]
In $P'(x)=(p+1)x^p+\cdots$ the lower terms have valuation at
least one. Thus $pa<1$, and $pa\le1-a$. The equation $P(x)=0$
also gives $(p+1)a\ge1$. Hence $a=1/n$ for every root of
either sign. This proves $v(G(0))=2$.

Take $\pi^n=p$ and make a finite unramified extension of $K$ as
necessary. Adjoining $\pi$ now includes $D$ because $n$ is even
and the square root of any unit can be included by unramified
extension at odd $p$. The scaled polynomial $P(\pi Y)/p$ is integral
and reduces to $Y^n+\overline{P(0)/p}$ with nonzero constant
since the product of its unscaled roots has valuation one. This
reduction is separable. Each simple root lifts uniquely by iteration
$y\mapsto y-f(y)/f'(y)$, which at least doubles the positive error
valuation for an integral polynomial $f$ with unit derivative.
The same holds for $Q$, with the same reduced polynomial because
$d\ge2$. All roots therefore split over the field of $\pi$ after
a finite unramified enlargement, and $v(x)=1/n$ forces index
$n$. Differences in the same sign have valuation $1/n$, with
exactly one closer partner of opposite sign. Subtracting the
contribution of $2p$ other roots from $v(W'(x))=d$ gives the
claimed remaining valuation. This proves Theorem~\ref{th:B}.
\end{proof}

\section{A wild index test}\label{sec:wild}
\begin{proof}[Proof of Theorem~\ref{th:C}]
Here $n=p$ and $d\ge2$. Write
\[
 P=P_+=X^p+\sum_{i=0}^{p-1}a_i^*X^i,\qquad
 Q=P_-=X^p+\sum_{i=0}^{p-1}b_i^*X^i .
\]
Interchange the signs if necessary so that the first constant
corresponds to $A$. All displayed nonleading coefficients have valuation at least one.
The differences have valuation at least $d$ for $i>0$ and at least
$d-1$ for $i=0$. If $P(x)=0$, then $v(P'(x))\ge1$ by the
factor $p$ in the leading derivative and integrality of the
remaining terms after division by $p$. The bound following
\eqref{eq:trace} gives equality. Therefore $a_1^*/p$ is a unit:
all other summands in $P'(x)/p$ have positive valuation. Also
$v(Q(x))=d-1$, so $v(a_0^*-b_0^*)=d-1$ exactly. In particular
\[
 A=\overline{a_0^*/p},\qquad B=\overline{b_0^*/p}
\]
are distinct if and only if $d=2$. In $PQ$ all coefficients
of degree less than $p$ have valuation at least two. The coefficient
in degree $p$ is $a_0^*+b_0^*$ modulo elements of valuation at least
two. Multiplying by $U$ shows $g_{2p}\equiv U(0)$ modulo the maximal
ideal, $u=A+B$ and $w=AB$. This verifies the extraction rule.

Enlarge $K$ by finite unramified extensions whenever needed, and
adjoin $\pi$ with $\pi^{p-1}=p$, so $D$ is included. For a root
$x$ of $P$ the polynomial $P(x+\pi Y)/\pi^p$ has separable reduction
\begin{equation}\label{eq:scale}
 Y^p+\overline{a_1^*/p}\,Y .
\end{equation}
Indeed terms of degrees $2\le j<p$ before scaling have coefficient
of valuation at least one by $p\mid\binom pj$ and the coefficient
bounds, and $1+(j-p)/(p-1)>0$. The linear term follows from
$P'(x)/p$. It follows by simple lifting that all roots of $P$
are available after adjoining $x$, $\pi$ and unramified elements.
All internal differences have valuation $1/(p-1)$, forcing at
least this denominator in the index. The calculation applies
to $Q$ as well. For a center $x$ of positive valuation that need
not be a root it still applies, with an extra constant, whenever
$v(P(x))\ge p/(p-1)$. Every use of a residue extension here can be
realized by a finite unramified extension of the original base:
it suffices to include the required finite residue field and lift
simple roots.

If $A=B=0$, both constants have valuation at least $3/2$
since $[D:K]\le2$. This is at least $p/(p-1)$, so center both
scalings at zero. The exact index is $p-1$.
Otherwise suppose $A\ne0$. Any root $x$ of $P$ has valuation $1/p$
since the constant has valuation one and the intermediate terms
have valuation strictly greater than one at $x$. Thus $p(p-1)$
divides the index. If $d>2$, then $A=B$ and
$v(Q(x))=d-1\ge3/2$. We may scale $Q$ about $x$. The total index
is at most $p(p-1)$ since the degree of $x$ over the field
already containing $\pi$ is at most $p$.

Finally let $d=2$. The field $D$ is unramified. Take an unramified
lift $t$ of the unique residue satisfying $\bar t^p=B/A$.
For $B=0$ take $t=0$. In
\[
 Q(tx)-t^pP(x)=b_0^*-t^pa_0^*
  +(tb_1^*-t^pa_1^*)x
  +\sum_{i=2}^{p-1}(t^ib_i^*-t^pa_i^*)x^i
\]
the constant has valuation at least two and the sum at least
$1+2/p\ge p/(p-1)$. The linear coefficient divided by $p$ reduces
to $(\bar t-\bar t^p)\overline{a_1^*/p}$. If $B/A\in\Fp$
this vanishes, so $Q$ may be scaled about $tx$ and the same
upper bound $p(p-1)$ holds. Otherwise $v(Q(tx))=1+1/p$.
For a root $y$ of $Q$, put $h=v(y-tx)>0$. In the expansion
of $Q(tx+(y-tx))$ every intermediate coefficient has valuation
at least one. If $h\le1/p$, the leading term would have strictly
smallest valuation since $ph\le1<1+h$. Hence $h>1/p$ and all
intermediate terms have valuation greater than $1+1/p$. Necessarily
\[
 ph=1+1/p,\qquad h=(p+1)/p^2 .
\]
The unramified lift $t$ does not increase ramification. Thus
$p^2(p-1)$ divides the index. Adjoining both centers $x,y$ over
the field containing $\pi$ costs at most $p^2$ by their degrees,
and \eqref{eq:scale} finishes the splitting. This proves
Theorem~\ref{th:C}.
\end{proof}
\section{Descent at the singular residue}\label{sec:descent}
\begin{proof}[Proof of Corollary~\ref{th:D}]
The digit formula in Lemma~\ref{lem:boundary} gives precisely the
indicated possibilities for $n$. When $n=1$ each sign is a singleton
over $D$. Theorem~\ref{th:A} shows that each root generates $D$.
At the singular residue the pair is $x,-x$, giving just one original
root in $K$.

It remains to consider $\bar\lambda=1$ and $n>1$.
Here $G$ is even and $H$ can be chosen even by uniqueness of
the chosen square root. Thus $x$ and $-x$ have opposite signs.
If $L_z$ is generated over $K$ by the projected roots $1-x^2$
and $L_X$ by the roots $x$, then
\begin{equation}\label{eq:descent}
 L_X=L_zD .
\end{equation}
Indeed any automorphism fixing both $L_z$ and $D$ fixes the sign
and square of every $x$, hence each $x$. The reverse inclusion
uses Theorem~\ref{th:A}. This settles the case of even $m$.

For odd $m$ the extension $D/K$ is ramified quadratic. If $n=p$,
then $u=0$ by parity and $A=B$ since $d>2$, giving $A=B=0$.
Thus in both remaining cases the lifted splitting is tame, of
index $N=p-1$ or $N=p+1$. Enlarge $K$ by a finite unramified
extension containing the required units' square roots, the $N$th
roots of unity and the residue fields used in the scaling proofs.
Then $L_X$ over this enlarged base equals the cyclic extension
generated by $\pi^N=p$. Containment follows from the scalings and
equality from the index. Unramified enlargement preserves these
indices, as the compositum over a local field with an unramified
extension is unramified over that field, with residue extension
obtained by adjoining the corresponding finite field.

By \eqref{eq:descent} the index can drop by at most two. The only
possible nontrivial element fixing the projections is the involution
$\iota(\pi)=-\pi$. It negates $\eta$ exactly when $N/2$ is odd:
up to a base unit and an integral power of $p$, $\eta$ is
$\pi^{N/2}$. If it fixes $\eta$, it cannot fix all projections
since it would then fix $L_X$. If it negates $\eta$, it exchanges
the signs. For each $x$ the elements $\iota(x)$ and $-x$ now have
the same sign and the same residue after division by $\pi$.
The reductions used in the two scaling proofs are separable
within each sign, including the possible zero residue when
$n=p$. Therefore $\iota(x)=-x$ for every $x$, proving the index
drop and the stated formula.

For $s=1/2$ both digits have the same parameter and $m=0$.
The first residual polynomial has positive degree $(p-1)/2$
and hence at least one zero over a finite residue extension.
Every such zero gives $n=p+1$ at height two. All its lifted roots
lie in the same extension obtained by adjoining $p^{1/(p+1)}$ after
one common finite unramified enlargement, and the local index is
already $p+1$. The global assertion about the integral roots follows,
completing Corollary~\ref{th:D}.
\end{proof}

\section{Combining wild fields by a residue span}\label{sec:global}
\begin{proof}[Proof of Theorem~\ref{th:E}]
First fix a residue with $n=p$. In the notation of the proof of
Theorem~\ref{th:C}, the coefficient of degree $p+1$ of $PQ$ is
$a_1^*+b_1^*$ up to terms of valuation at least two. Hence
\[
 g_{p+1}=U(0)(a_1^*+b_1^*)+[X]U\,(a_0^*+b_0^*)+O(p^2).
\]
Here $O(p^2)$ means valuation at least two. Reduction of $G=WU$
also gives $\bar g_{2p+1}=\overline{[X]U}$. Thus
$\beta=\overline{a_1^*/p}=\overline{b_1^*/p}\ne0$.

Pass to the maximal unramified extension of $\Q_p$ and adjoin
$\pi^{p-1}=p$, calling this base $M$. Use $v_\pi=(p-1)v$.
The value group of $M$ is $\Z$ and its residue field is
$\overline{\Fp}$. Hensel lifting in any algebraic extension under
consideration takes place in a finite complete subfield containing
the data and a lift of the selected simple residual root. All coefficients of the signed factors with $n=p$ are in $M$. For a root $x$ of $P$ we have
$v(x)\ge1/p$, since otherwise $x^p$ alone in $P(x)$ would have
valuation below one. Choose a unit lift $r$ of $\rho$ in the
unramified field. Then $Z=x/(\pi r)$ has $v_\pi(Z)\ge-1/p$ and
\begin{equation}\label{eq:AS}
 Z^p-Z+\frac{a_0^*/(pr^p)}{\pi}
 \quad\text{has nonnegative }v_\pi .
\end{equation}
Indeed divide $P(\pi r Z)$ by $\pi^p r^p$. The linear coefficient
is $-1$ modulo $\pi$, and the coefficients of $Z^i$ for
$2\le i<p$ have $v_\pi\ge i-1$, so each such term has positive
valuation. The same calculation for $Q$ uses $b_0^*$.

Choose one root for each factor of each residue with $n=p$.
Index the corresponding variables by $Z_i$, and write $C_i$ for
the residue of the numerator above $\pi$ in \eqref{eq:AS}, namely
one of $A/\rho^p,B/\rho^p$. For $\sigma$ in the absolute Galois
group of $M$, define
\[
 \chi_i(\sigma)=\overline{\sigma Z_i-Z_i}.
\]
This difference is integral by \eqref{eq:scale}. Its residue lies
in $\Fp$ since scaling the nonzero differences in \eqref{eq:scale}
by $1/\rho$ gives the nonzero roots of $Y^p-Y$. As the residue
action is trivial these are additive characters. The character is
zero at $\sigma$ exactly when that root is fixed: distinct internal
differences have $v_\pi=1$ before dividing by $\pi r$. A single
root suffices to split each factor over $M$ by \eqref{eq:scale}.
At the singular residue, \eqref{eq:descent} and $D\subset M$
show that the lifted and projected splitting fields coincide over
$M$.

We claim that the $\Fp$-linear relations among the $\chi_i$ are
precisely those among the $C_i$. For representatives
$k_i\in\{0,\ldots,p-1\}$ let $Z=\sum k_iZ_i$, and lift
$\sum k_i C_i$ to an integral $C\in M$, taking $C=0$ for zero
residue. We have $v_\pi(Z)\ge-1/p$ and
$Z^p-Z+C/\pi$ is integral. In expanding the $p$th power, mixed
coefficients and the differences $k_i^p-k_i$ are divisible by
$p$, giving valuation at least $(p-1)-1>0$. Changing a numerator
by a multiple of $\pi$ contributes an integral error.
The polynomial
\[
 (Z+Y)^p-(Z+Y)+C/\pi
\]
is integral in $Y$ with reduction $Y^p-Y+\mathrm{constant}$.
Indeed the mixed terms have valuation at least
$p-1-(p-1)/p>0$. Its simple residual roots lift to integral $Y$
in $M(Z)$. Set $Z'=Z+Y$. The character obtained by taking residues
of Galois differences is unchanged, since $Y$ is integral.

If $C=0$, the equation $Z'^p-Z'=0$ gives $Z'\in M$ and the
character vanishes. If $C$ is a unit then $v_\pi(Z')=-1/p$
by the equation, so $Z'\notin M$. A conjugate distinct from $Z'$
cannot differ from it by positive valuation: the polynomial
translated by $Z'$ has simple root zero after reduction, with
unique lift of that residue. Thus the character is nonzero.
This proves the claim.

The joint character image is therefore an $\Fp$-vector space of
dimension $h$ by taking its annihilator. Its order $p^h$ equals
the degree over $M$ of the compositum of the factors with $n=p$.
All other factors are tame. Passing to maximal unramified base
retains the ramification index as the degree, and adjoining $\pi$
changes it only by a factor prime to $p$. This proves the wild
part of the formula.

For the inertia structure compare \cite[Lemmas 15.115.2 and 15.115.5]{Stacks}.
Over the maximal unramified base a finite Galois
extension has a cyclic quotient of order prime to $p$ with kernel
a $p$-group. To see this, the extension is totally ramified.
A uniformizer $t$ generates it since the denominator of its
valuation is the degree. The residue of $\sigma(t)/t$ defines a
multiplicative character with finite cyclic image. Its kernel is
filtered by $\sigma(t)-t\in(t^{j+1})$, $j\ge1$. On each successive
quotient the residue of $(\sigma(t)-t)/t^{j+1}$ is additive and
injective by composition. The filtration terminates because the
group is finite and $t$ generates. These valuation facts also
follow by descending the extension to a finite local field and
removing its residue extension by unramified base change.
Now the global group maps onto each local group and embeds into
their product. Its prime-to-$p$ quotient order is divisible by
every local prime-to-$p$ part. A lift of a generator of the cyclic
quotient, raised to the $p$-part of its order, has order exactly
that of the quotient. The projection of this element into each local group has
order prime to $p$, hence dividing the local prime-to-$p$ part.
Since the global action is faithful, its order in the product
divides $N_0$.
This proves the tame part and Theorem~\ref{th:E}.
\end{proof}

\begin{corollary}[Rational wild residues]\label{cor:Frob}
Suppose all residues giving $n=p$ belong to $\Fp$, and take
lifts in $\Z_p$. Write $\Delta=u^2-4w$. Form a set of nonzero
residues by the two rules
\[
 \begin{array}{c|c}
 \text{condition}&\text{element to include}\\\hline
 u\ne0&-1/\beta\\
 \Delta\ne0&-\Delta^{(p-1)/2}/\beta .
 \end{array}
\]
Then $h$ in Theorem~\ref{th:E} is the cardinality of this set,
counting each element only once.
\end{corollary}
\begin{proof}
As $2$ is invertible, the two generators from one residue span
the same space as $u/\rho^p$ and $(A-B)/\rho^p$.
Since $\rho^p=-\beta\rho$ and $(A-B)^2=\Delta$, every nonzero
one of these is an eigenvector of $x\mapsto x^p$ with the indicated
eigenvalue. Vectors with distinct eigenvalues are independent
by applying successively the operator minus one eigenvalue.
Two nonzero vectors with the same eigenvalue have quotient fixed
by Frobenius, hence belong to the same $\Fp$-line.
\end{proof}

\section{Vanishing boundary and examples}\label{sec:zero}
\begin{proposition}\label{prop:zero}
If $b=0$, every zero of $F$ different from $1$ has multiplicity
exactly two in characteristic zero. If $1$ is a zero, it is simple.
In either coordinate of \eqref{coords} each local factor is the
square of a separable monic polynomial of degree $n$ over $K$.
\end{proposition}
\begin{proof}
Now \eqref{eq:J} gives $J(F)=0$. The leading coefficient tests
in the proof of Lemma~\ref{lem:boundary}, over characteristic zero,
force multiplicities two and one respectively, without any degree
restriction on the test. Each zero above $1$ other than $1$ has
two distinct preimages of multiplicity two. The simple zero $1$
itself, if present, becomes double. The product over the distinct
local roots is Galois-stable and the degree follows from the digit
calculation, which never required a nonzero boundary.
\end{proof}
For instance $s=-2$, $p>3$ gives $F=(1-3z/2)^2$. In this case
the signed factorization into simple roots is impossible.

\begin{theorem}[Index at a vanishing boundary]\label{th:zeroindex}
Suppose $b=0$. At every height the following rules apply whenever
$n\in\{1,p,p+1\}$, using $V$ for the monic square root of $W$
in Proposition~\ref{prop:zero}. The index $E_X$ is that of the
splitting field of $V$.
\begin{enumerate}[label=(\roman*)]
\item If $n=1$, both indices are one.
\item If $n=p+1$, then $E_X=p+1$.
\item If $n=p$, the residues $u,w,\beta$ of
Theorem~\ref{th:C} and \eqref{eq:beta} are defined, $\beta\ne0$
and $A=B=u/2$. We have $E_X=p-1$ if $u=0$ and $E_X=p(p-1)$
otherwise.
\end{enumerate}
At a regular residue $E_z=E_X$. Above $1$ with $n>1$ in this
list, $E_z=E_X/2$, and $u=0$ if $n=p$.

At $q=p^2$ the list is exhaustive. The formula $N_0p^h$ of
Theorem~\ref{th:E} still holds, using the indices $E_z$ just given
for $N_0$ and the same residue rule for $h$.
\end{theorem}

\begin{proof}
Fix the height. As a function of the parameter $s$, the polynomial
$b$ has distinct simple zeros $0,-1,\ldots,1-q$ and $1,\ldots,q$.
For $s_j=s+p^j$ and all large $j$ we have
$v(b(s_j))=j+v(b'(s))$. Take a subsequence with this valuation
even and tending to infinity. By continuity of the finitely many
coefficients the reductions of $F$ and the multiplicities in both
coordinates are unchanged for large $j$. Choose a common finite
unramified base containing lifts of all residual zeros and enlarge
it by an unramified quadratic extension. It now contains every
$\eta_j$ in \eqref{coords}, since the valuations of the radicands
are even and $p$ is odd. These unramified enlargements preserve
ramification indices.

At each residue write $G_j=P_{j,+}P_{j,-}U_j$ as in
Theorem~\ref{th:A}. All these polynomials have bounded degrees
and integral coefficients over the common finite base. By
compactness take a further subsequence along which all of them
converge coefficientwise, simultaneously at every residue.
By \eqref{coeff} the two signed limits coincide. Their common
limit is monic of degree $n$, reduces to $X^n$, and its square
times the limit of $U_j$ equals $G$. That last factor has unit
constant coefficient. Hence the common limit is precisely $V$.

For clarity, the splitting fields stabilize for each sign over
this base. For every root $x$ of $V$, simplicity gives
$v(P_{j,\pm}'(x))=v(V'(x))<\infty$ eventually, whereas
$v(P_{j,\pm}(x))$ tends to infinity. Hensel's lemma gives a root
$x_j$ in the field generated by $x$, with $x_j\to x$. Conversely
apply the same lemma to $V$ at $x_j$ in the field generated by
$x_j$. The resulting root must be $x$ for large $j$, since the
distinct roots of $V$ have disjoint sufficiently small discs.
Here the version used is $v(f(a))>2v(f'(a))$, obtained by
applying simple lifting to $f(a+f'(a)Y)/f'(a)^2$ at zero.
The disjoint discs account for all roots of each sign. Thus even
the compositum of all the lifted splitting fields is unchanged
along the subsequence for large $j$.

This proves (i) and (ii) by Theorems~\ref{th:A} and \ref{th:B}.
For (iii) the coefficients defining $u,w,\beta$ stabilize modulo
$p^3$, enough to retain their indicated residues because $g_{2p}$
is a unit. By the proof of Theorem~\ref{th:C}, $A=B$ for all large
$j$ since $d_j>2$. Also $\beta\ne0$ by the coefficient calculation
at the start of Section~\ref{sec:global}, which uses only $n=p$.
This proves (iii). In particular the nonleading coefficients of
$V$ have valuation at least one. For $n=p+1$ its constant has
valuation one by Section~\ref{sec:tame}. For $n=p$ its linear
coefficient has valuation one by Section~\ref{sec:wild}.

At a regular residue projection is translation. At the singular
residue the root set is stable under negation, so
$V(-X)=(-1)^nV(X)$. For $n=p$ we have $V(0)=0$ and $g_p=0$
by evenness of $G$, hence $u=0$. Let $N=p+1$ for $n=p+1$ and
$N=p-1$ for $n=p$. In either case $E_X=N$. For $\pi^N=p$ the
polynomial $V(\pi Y)/\pi^n$ is integral with separable reduction
$Y^{p+1}+c$ or $Y^p+cY$, respectively, with $c\ne0$.
After unramified enlargement to include the residual roots and
the $N$th roots of unity, the lifted splitting field is therefore
the cyclic extension generated by $\pi$, of degree $N$. Its
involution $\pi\mapsto-\pi$ sends every root $x$ to $-x$ by
uniqueness of the lift with a given residue after division by
$\pi$. It fixes every projection. Conversely, fixing the projection
of any root with $v(x)=1/N$ forces the multiplier of $\pi$ to
reduce to $1$ or $-1$ by considering $x/\pi$. Such a root exists
by the nonzero residual roots, and these are the only two possible
multipliers since $p\nmid N$. This proves the descent.

Finally at height two the digit formula leaves only the listed
multiplicities. The compositum of the lifted fields has the same
wild index as that of the projections, since adjoining all the
square roots over the singular residue costs a power of two.
By stabilization, this wild index equals that of the approximating
family, namely $p^h$ by Theorem~\ref{th:E}, with unchanged residue
data. The cyclic tame quotient argument at the end of
Section~\ref{sec:global} applies to the projected fields themselves
and gives exactly $N_0$. This proves the assertion.
\end{proof}

For example at $p=3$, $q=9$, direct expansion gives
\[
 F(1-X^2)=
 \begin{cases}
 ((35X^4-30X^2+3)/8)^2 & s=-4,\\
 ((5X^3-3X)/2)^2 & s=-3 .
 \end{cases}
\]
The first quartic is Eisenstein at three, and the quadratic in
$X^2$ has discriminant $480$ before dividing by eight. In the second
example the nonzero roots have $X^2=3/5$. The pairs $(E_X,E_z)$
are $(4,2)$ and $(2,1)$ as predicted by Theorem~\ref{th:zeroindex}.

\subsection{Examples at seven}
The wild factor in Theorem~\ref{th:C} can have order $p^2$, even
above a rational residue. For $p=7$, $q=49$ the following
instances all have $n=p$. The column $r$ is the original residue.
\[
\begin{array}{r|r|r|rr|r|r}
 s&r&m&u&w&E_X&E_z\\\hline
 84&3&0&5&3&294&294\\
 83&3&0&0&2&42&42\\
 321&6&1&0&0&6&6\\
 336&1&1&0&0&6&3
\end{array}
\]
For the first row the discriminant of $Y^2-5Y+3$ is $6$ modulo
seven. Its roots are exchanged by Frobenius and are neither equal
nor opposite. A Frobenius-fixed ratio would equal its inverse,
which is impossible. In the second row the ratio is $-1$.
For direct reproduction at $r\ne1$ use
\[
 g_j=\sum_{k=j}^{48}\binom{k}{j} r^{k-j}a_k .
\]
At $r=1$ place $(-1)^jg_j$ from that formula in degree $2j$
and zero in odd degrees. The recurrence
$k^3 a_k=(k-1/2)(k-1+s)(k-s)a_{k-1}$ starts at $a_0=1$.
The four rows show why one cannot deduce a universal tame index
from the valuation of a derivative alone.

\subsection{Two wild fields at one prime}
Take $p=7$ and $s=77$. The first digit has residual degree zero.
The second parameter is $11$, and direct reduction gives
\[
 \bar F_{11,7}=(1-z)(1+z)^2 .
\]
The two residues $1,6$ therefore exhaust the degree $21$ of
the second truncation after reduction. The same Taylor rule gives
\[
 \begin{array}{c|ccc|cc}
 r&u&w&\beta&\Delta&\text{eigenvalue}\\\hline
 1&0&1&1&3&1\\
 6&4&0&1&2&6
 \end{array}
\]
Both local indices are $42$, as $m=0$ and each ratio test has
rank one. The distinct eigenvalues give $h=2$. Theorem~\ref{th:E}
gives the global index $6\cdot7^2=294$. Taking only the least
common multiple of the local indices would miss a factor of seven.

\subsection{Independent index check by a difference of two centres}
We verify $294$ without the character-rank theorem. For the two
residues, direct binomial expansion of
$a_k=\binom{2k}k\binom{76+k}k\binom{76}k(-4)^{-k}$
gives
\[
\begin{array}{c|rrrrr}
 r&g_0/49&g_7/7&g_8/7&g_{14}&g_{15}\\\hline
 1&4&0&1&4&0\\
 6&0&1&4&2&0
\end{array}\qquad\bmod7.
\]
After unramified enlargement choose a signed factor $P$ at $1$
with $\overline{P(0)/7}=\alpha$, $\alpha^2=-1$, and a factor
$Q$ at $6$ with $\overline{Q(0)/7}=4$. For both factors the
linear coefficient divided by seven reduces to one. Each has
degree seven and all intermediate coefficients are divisible by
seven by the calculation in Section~\ref{sec:wild}.
Let $x,y$ be roots, each of valuation $1/7$. Choose an unramified
unit $t$ with $\bar t^7=4/\alpha$. Then
$v(Q(tx)-t^7P(x))=1+1/7$, since only the linear difference has
this valuation and $\bar t^7\ne\bar t$. In the expansion about
$tx$ the intermediate coefficients have valuation at least one,
so $v(y-tx)=8/49$ by the same minimum-term argument as in
Section~\ref{sec:wild}. This forces the wild factor $49$.
Projection preserves the lifted index at $1$ because $m=0$.
The internal distances force the factor six, and both signs
of each residue split over a common tame field of index six
after adjoining just one root per residue by
Section~\ref{sec:wild}. The upper bound $6\cdot7^2$ agrees.

\section{A descent through all residual digits}\label{sec:continued}
The following argument gives more than the signed coefficient
bound. The positions of the vanishing digits prescribe all the
powers of $p$ in a continued fraction. Use a fixed residual zero
and write its vanishing positions in decreasing order
\[
 j_1>\dots>j_l\ge0,\qquad D_i=p^{j_i},\qquad
 n_i=\sum_{k=i}^l D_k,\qquad n_{l+1}=0.
\]
Thus $n_1=n$. We first prove the result for $b\ne0$.

\begin{theorem}[Continued fraction]\label{th:continued}
Put
\[
 A_1=(P_++P_-)/2,\qquad A_2=p^{j_1}(P_--P_+)/\eta .
\]
There are integral power series $A_i$ over $K$ through $i=l+1$
and series $B_i\in\OO_K[[X]]$ through $i=l-1$ such that
\[
 A_i=B_i A_{i+1}+p^{j_i-j_{i+1}}A_{i+2}\qquad (1\le i<l).
\]
Each $A_i$ reduces to a nonzero multiple of $X^{n_i}$ and
each $B_i$ to a nonzero multiple of $X^{D_i}$. Moreover
$B_i'\in p^{j_i}\OO_K[[X]]$. In particular, for $l>1$ the
two signed factors have this same first division with
$B_1$ changed by $\mp\eta/(2p^{j_1})$.
\end{theorem}

\subsection{A coefficient extraction}
Write $B=H/U$ from Lemma~\ref{lem:boundary}, regarded as an
integral series. We need
\begin{equation}\label{eq:cart}
 [X^{2n_i-D_i-1}]\bar B\ne0 \qquad(1\le i\le l).
\end{equation}
The Cartier coefficient rule is classical. Li and Sun
\cite[Section~11.1]{LS} use it on differentials of curves to
compare finite sums. Here the step particular to the local
problem is the exact differential after division by a digit
polynomial and the resulting nonvanishing at each descent.
We give the details of the calculation in characteristic
$p$. Use an algebraic closure of the residue field. In either
coordinate $z$ of \eqref{coords} introduce $t$ by $z=1-t^2$.
At $1$ take $t=X$ and elsewhere take a local square root with
$t(0)\ne0$. Up to a constant unit the differential
$\bar B\,dX$ equals
\[
 X^{2n} V(X)^q
 \frac{\omega}{\prod_{k<e} f_k(t)^{p^k}},
 \qquad
 \omega=\frac{dt}{1-t^2},\quad
 f_k(t)=\bar F_{s_k,p}(1-t^2),
\]
where $V$ is a unit. Indeed the factor $z^{q/2}$ after normalization
at the centre is a $q$th power of a local square root. The other
factors follow from $\bar T=1$, the formula for $H^2$, and
$\bar W=X^{2n}$.

For any one digit the differential $\omega/f_k$ differs from
$\omega$ by an exact differential. To check this claim, every
finite zero of $f_k$ is double. The other finite poles of
$\omega/f_k$ are the simple poles at $\pm1$ with exactly the
residues of $\omega$. At a double zero $t_0$, write
$f_k=a(t-t_0)^2+c_3(t-t_0)^3+\cdots$. For $t_0=0$ evenness
gives zero residue. Otherwise, changing variables in $J(f)=0$
modulo $p$ gives
\[
 (1-t^2)(2 f_k f_k''-(f_k')^2)-4t f_k f_k'
                 -4s_k(1-s_k) f_k^2=0 .
\]
Here the parameters in the last term are reduced. The cubic
coefficient gives $(1-t_0^2)c_3=2t_0a$, exactly the zero-residue
condition. This works also at $p=3$ since the coefficient before
cancelling $a$ is $4a$. Both rational differential coefficients
are proper fractions, so only double-pole terms remain in the
difference and each is a derivative.

For a Laurent differential in $X$, extract the coefficients in
degrees $ph-1$, taking their $p$th roots and moving them to
degree $h-1$. This additive operation kills exact differentials
and takes $g^p\omega_1$ to $g$ times the extraction of $\omega_1$
for Laurent series $g$. It fixes $\omega$ because
$\omega=\frac12 d\log((1+t)/(1-t))$. To see the logarithmic
rule locally, a unit series is a constant times a convergent
formal product of factors $1-aX^r$, obtained by removing the first
remaining term. Expand their logarithmic derivatives geometrically,
noting that the terms with $p\mid r$ vanish. Thus extraction
removes the lowest digit factor $f_k$ in the displayed quotient.

Apply it $j_i$ times to $X^{-2n_i}\bar B\,dX$.
The exponent $2(n-n_i)$ and $q$ are divisible by $D_i$.
The new differential, up to an invertible scalar, is
\[
 X^{2(n-n_i)/D_i}V(X)^{q/D_i}
 \frac{\omega}{\prod_{k=j_i}^{e-1} f_k(t)^{p^{k-j_i}}}.
\]
Its pole has order exactly two. The coefficient in degree $-2$
is thus nonzero, proving \eqref{eq:cart} after undoing extraction.

\subsection{Division and induction}
\begin{proof}[Proof of Theorem~\ref{th:continued}]
The two initial polynomials belong to $K$ by Galois symmetry.
By \eqref{coeff}, $A_2$ is integral and its reduction has no
terms below degree $n_2$. More precisely, the reversed quotient
$R_+/R_-=1+\sum r_kY^k$ in Section~\ref{sec:signs} satisfies
$v(kr_k)\ge d$ by logarithmic differentiation and \eqref{power}.
When multiplying back by $R_-$, the only coefficient of the
difference that can survive normalization and reduction is the
one with $k=D_1$, since $n_1<2D_1$ and all nonleading
coefficients have valuation at least one. At $k=D_1$ the
logarithmic derivative identity gives
\[
 \overline{D_1r_{D_1}/\eta}
    =-[X^{2n-D_1-1}]\bar B .
\]
In fact every product of a positive-degree $r_k$ and a signed
power sum vanishes after division by $\eta$ and reduction, and
the remaining sum is evaluated by Lemma~\ref{lem:trace}.
This proves the assertion for $A_2$, including $l=1$.

Let $[A,C]=A'C-AC'$. We have
\[
 [A_1,A_2]=p^{j_1}V_1,\qquad V_1\equiv B\pmod{W}
\]
with $V_1$ integral. Indeed the polynomial on dividing the
Wronskian by $p^{j_1}$ has degree below $2n$ and at every
root $x$ of $W$ equals $H(x)/U(x)$ by the signed derivative.
It is the integral remainder of this series. Remainders of series
converge since $X^{2n}$ belongs to $p\OO_K[X]$ modulo $W$.

Inductively suppose
$[A_i,A_{i+1}]=p^{j_i}V_i$ with $V_i$ integral and
$\bar V_i\equiv(-1)^{i-1}\bar B\bmod X^{2n_i}$.
Divide $A_i$ by $A_{i+1}$ as a formal series with polynomial
remainder $R$ of degree less than $n_{i+1}$. This division is
unique since modulo $p$ the divisor is a monomial times a scalar.
Lift each division through successive powers of $p$.
Call the quotient $B_i^*$. It reduces to a nonzero multiple of
$X^{D_i}$. Work in the inverse limit of Laurent series rings
modulo successive powers of $p$, so negative tails tend to zero
$p$-adically. The divisor is invertible there because its
reduction is a monomial. The formal series quotient and the
nonnegative part of the Laurent ratio need not agree.

The derivative of $A_i/A_{i+1}$ is $p^{j_i}V_i/A_{i+1}^2$.
In degrees $-k$, $1\le k\le n_{i+1}$, the coefficients of
$R/A_{i+1}$ are therefore divisible by $p^{j_i-j_{i+1}}$,
since $v(k)\le j_{i+1}$. The map from the coefficients of $R$
to these coefficients is an integral linear isomorphism,
being invertible modulo $p$ by the monomial reduction.
Consequently $R/p^{j_i-j_{i+1}}$ is integral. After this
division only the coefficient $k=D_{i+1}$ can survive reduction,
as $n_{i+1}<2D_{i+1}$. It is nonzero by
\eqref{eq:cart} applied to
$[X^{-D_{i+1}-1}]\bar V_i/\bar A_{i+1}^2$.
Consequently $R/p^{j_i-j_{i+1}}$ reduces to a single term
of degree $n_{i+2}$.

Now let $B_i$ be the nonnegative Laurent part of
$A_i/A_{i+1}$. Its derivative is in $p^{j_i}\OO_K[[X]]$ by
the derivative formula. Since the nonnegative part of
$(R/p^{j_i-j_{i+1}})/A_{i+1}$ vanishes modulo $p$, we have
$B_i-B_i^*\in p^{j_i-j_{i+1}+1}\OO_K[[X]]$. Hence
$A_{i+2}=(A_i-B_iA_{i+1})/p^{j_i-j_{i+1}}$ is integral and
has the prescribed reduction. Taking the bracket gives
\[
 [A_{i+1},A_{i+2}]=p^{j_{i+1}}V_{i+1},\qquad
 V_{i+1}=p^{-j_i}B_i'A_{i+1}^2-V_i.
\]
This is integral with the required reduction through degree
$2n_{i+1}-1$. The induction is complete.
\end{proof}

\section{Newton polygons and a growing wild divisor}\label{sec:polygon}
The following statements allow $b=0$, counting roots with
multiplicity. At a vanishing boundary each mention of a signed
factor is interpreted as the monic separable square root of $W$.

\begin{maintheorem}[Successive pairs of digits]\label{th:F}
For each odd $i<l$ such that $j_1,\dots,j_{i+1}$ are consecutive
in descending order, put
$N_i=p^{j_i}+p^{j_{i+1}}$. Each signed factor has exactly $N_i$
roots of valuation $1/N_i$. When this list is nonempty, all remaining roots
have strictly larger valuation than the last listed valuation.
If all $l$ positions are consecutive and $l$ is odd, the final singleton
group has $p^{j_l}$ roots of valuation at least $1/p^{j_l}$.
\end{maintheorem}

\begin{proof}
First take $b\ne0$. For $\alpha>0$ write
$w_\alpha(\sum h_kX^k)=\min_k(v(h_k)+k\alpha)$. This function
is additive on products by the lowest minimizing index. In a sum
with distinct weights it selects the smaller weight. The same
rules hold for series with bounded integral coefficients.
By the reductions in Theorem~\ref{th:continued}, if
$\alpha n_i<1$ then $w_\alpha(A_i)=\alpha n_i$. Likewise
$w_\alpha(B_i)\ge\min(1,\alpha D_i)$, with equality below one.
This remains true for the signed modification of $B_1$.

For any listed pair and $\alpha$ sufficiently close to $1/N_i$,
both $w_\alpha(A_{i+1})$ and $w_\alpha(A_{i+2})$ are known by
these inequalities. The two terms in the division at $i$ have
weights $\alpha n_i$ and $1+\alpha n_{i+2}$. They cross precisely
at $1/N_i$. We check that the previous divisions preserve this
corner. At the crossing set
$w_k=w_\alpha(A_k)$, $\delta_k=w_k-w_{k+1}$.
Here $w_i=1+\alpha n_{i+2}$, by continuity from the two sides,
so $0<\delta_i=1-\alpha D_{i+1}<1$.
For $k<i$, $D_k\alpha>1$ at this crossing. Since the preceding positions
are consecutive, descending induction gives
$w_k=1+w_{k+2}$ and $\delta_k=1-\delta_{k+1}\in(0,1)$.
At this crossing $w_i$ is continuous, including when evaluated
on a signed modification at the first step.
The strict inequalities persist on a neighbourhood of the crossing,
so the change of slope is $N_i$ in the original signed polynomial.
The slope of the weight of a monic polynomial drops by one at
the valuation of each root, counted with multiplicity, as follows
by factoring into linear factors. Thus the slopes also count all
remaining roots. Suppose the final group is a singleton and $l\ge3$. Take $\alpha<1/D_l$ sufficiently close to $1/D_l$ that $\alpha D_{l-1}>1$. Then $w_l=\alpha D_l$, $w_{l+1}=0$, and $0<\delta_l<1$. For each $k<l$ the bound $w_\alpha(B_k)\ge1$ gives $w_k=1+w_{k+2}$ and $\delta_k=1-\delta_{k+1}\in(0,1)$ by descending induction, including the signed first step. Since $l$ is odd, each signed weight is $(l-1)/2+\alpha D_l$ throughout this left neighbourhood. Its slope $D_l$ accounts for all the remaining roots, so all of them have valuation at least $1/D_l$. For $l=1$ the same conclusion follows from the nonleading coefficient bound.
At $b=0$ specialize as in Theorem~\ref{th:zeroindex}. The
coefficientwise convergence of the signed factors holds for all
degrees, and the weights at every fixed $\alpha$ stabilize. This
proves the assertion.
\end{proof}

\begin{corollary}\label{cor:half}
For $s=1/2$, $e\ge2$, let $L_e$ be generated by all integral
roots over $\Q_p$. Then
\[
 \boxed{\quad p^{e-2}(p+1)\mid e(L_e/\Q_p).\quad}
\]
In particular the wild part grows at least as $p^{e-2}$.
\end{corollary}
\begin{proof}
All shifted parameters are $1/2$ and there is at least one zero
of the first digit. The positions over each residue are
$e-1,\dots,0$. The first pair gives a lifted root of valuation
$1/(p^{e-2}(p+1))$. Even at the singular residue the index agrees
after projection, by \eqref{eq:descent} since $m=0$.
\end{proof}

This sharpens the growth assertion of Li and Sun
\cite[Corollary~6.5]{LS} by forcing a divisor, including its
$p$-primary part. It also gives all outer slopes of the signed
factors. For example at $e=3$ and $s=1/2$ each signed factor
has $p(p+1)$ outer roots and one root of valuation at least one.

\section{The third height and cyclic wild factors}\label{sec:third}
We give a further exact index formula. It uses Kummer classes,
which are more expensive to obtain than the residue classes of
Theorem~\ref{th:E}. We work over $\Q_p^{\rm nr}$, the maximal
unramified extension in a fixed algebraic closure. Unramified
enlargements in the constructions can all be taken finite.
Set
\[
 N=p(p+1),\qquad a=1/N,\qquad
 T_1=p+1,\qquad T_0=\operatorname{lcm}(p+1,p-1).
\]
Allow a vanishing boundary, replacing the two signed factors
then by their common limit $V$.

\begin{maintheorem}[Third-height sectors]\label{th:G}
At any residue with $n=N+\epsilon$, $\epsilon\in\{0,1\}$,
each sign has $N$ roots of valuation $a$. Fix $\pi^{p+1}=p$.
These roots form $p+1$ sets of $p$ roots, called sectors,
according to $\overline{x^p/\pi}$. Distances within one sector
of one sign have valuation
\[
 r_\epsilon=
 \begin{cases}
 1/(p-1)&\epsilon=0,\\
 (p+2)/N&\epsilon=1 .
 \end{cases}
\]
Over $\Q_p^{\rm nr}(p^{1/T_\epsilon})$ each sector generates a
cyclic extension of degree $p$. The prime-to-$p$ part of $E_X$
is $T_\epsilon$. The prime-to-$p$ part of $E_z$ is the same,
except above $1$ for $\epsilon=1$, when it is halved precisely
in the following cases:
\[
 b=0,\qquad\text{or}\qquad b\ne0,\ m\text{ odd},\
 p+1\equiv2\pmod4 .
\]
\end{maintheorem}

\begin{proof}
First let $b\ne0$. By Theorem~\ref{th:F} all the asserted
valuations at the origin hold. For $\epsilon=1$ the single
remaining root of each sign has valuation at least one and is
fixed over the coefficient field by uniqueness. Fix one sign $P$
and a root $x$ of valuation $a$. The proof of
Theorem~\ref{th:continued} gives
\[
 [P,A_2]=p^2 V_1,\qquad V_1(0)\in\OO_K^\times,\qquad
 v(A_2(x))=(p+\epsilon)a,
\]
since $j_1=2$ and $\bar A_2$ is a nonzero multiple of
$X^{p+\epsilon}$. In particular
$v(P'(x))=2-(p+\epsilon)a$. For $P_i=[Y^i]P(x+Y)$ we claim
\[
 v(P_i)\ge 2-(p+\epsilon)a-(i-1)a\quad(1\le i<p),\qquad
 v(P_p)=(N+\epsilon-p)a .
\]
Indeed $A_2(x+xY)/A_2(x)$ is integral with constant coefficient
one. Differentiate $P(x+xY)/A_2(x+xY)$ in $Y$. By the
bracket formula its coefficients after differentiation have
valuation at least $2+a-2(p+\epsilon)a$. The original constant
is zero, and integration through degree $p-1$ involves only
units. Multiplication by $A_2(x+xY)$ gives the bounds.
For $P_p$ the leading monomial gives the asserted valuation,
as $\binom{N+\epsilon}p\equiv1\bmod p$ by the binomial theorem.
All other terms have valuation at least one.

Take $\tau_\epsilon$ to be $p^{1/(p-1)}$ if $\epsilon=0$
and $x^{p+2}$ if $\epsilon=1$. Translating by $x$ and scaling by
$\tau_\epsilon$ gives
\[
 \frac{P(x+\tau_\epsilon Y)}{P_p\tau_\epsilon^p}
     \ \equiv\ Y^p+cY,\qquad c\ne0
\]
over the residue field. The two displayed estimates give equality
of the linear and degree-$p$ valuations and strict inequalities
for $1<i<p$ since $r_\epsilon>a$. For $i>p$ use
$v(P_i)\ge(N+\epsilon-i)a$. To count all roots in a sector,
scale the original polynomial by any $\varpi$ with $\varpi^p=\pi$.
The reduction of $P(\varpi Y)/\varpi^{N+\epsilon}$ is
$Y^\epsilon(Y^N+c_0)$ with $c_0\ne0$, by the root valuations
and the coefficient bounds on $P$ (the constant has valuation
at least two for $\epsilon=1$). The nonzero residual roots
split into $p+1$ choices of $Y^p$, each of multiplicity $p$.
Within any one such set the first scaling gives $p$ distinct
lifts by its separable reduction. This proves both the sector
counts and the distance assertion.

Put $M_\epsilon=\Q_p^{\rm nr}(p^{1/T_\epsilon})$. The sign
coefficients lie in $M_\epsilon$. Its absolute Galois group fixes
the sectors since it fixes $\pi$ and acts trivially on residues.
Every root generates an extension of degree at least $p$ by
its valuation, and of degree at most $p$ by its sector size.
The scaling about this root splits its sector over that same
extension by simple lifting. Thus each is cyclic of degree $p$
and the joint group over $M_\epsilon$ is elementary abelian.
The individual valuations force the tame factor $p+1$.
For $\epsilon=0$ the internal differences force $p-1$ as well.
For clarity, a compositum over $M_\epsilon$ of cyclic
degree-$p$ extensions has degree a power of $p$ by restriction
to the factors. Its index over the maximal unramified base
therefore has prime-to-$p$ part $T_\epsilon$. The lower bounds
just obtained force the entire tame part in the lifted splitting
field before adjoining $M_\epsilon$. These statements also hold for $b=0$,
since the two-way simple-root approximation in the proof of
Theorem~\ref{th:zeroindex} preserves the valuation of each nonzero
root, the sector labels and every separation within one sign.
The root-field calculation then applies over $M_\epsilon$ by
choosing the approximations of even boundary valuation.

It remains to check projection at the singular residue. Write
$L_X$ for the lifted splitting field over the maximal unramified
base. Its Galois group has an elementary abelian wild kernel and
a cyclic tame quotient of order $T_\epsilon$. Its fixed field
under the wild kernel is $M_\epsilon$: indeed $L_XM_\epsilon$
has $p$-power degree over $M_\epsilon$, and the tame degree in
$L_X$ has already been forced. A lift of a generator of the tame
quotient, raised to its $p$-part as in Section~\ref{sec:global},
yields a tame complement. In particular there is an involution
$\iota$ lifting the unique involution of the quotient.
The kernel of projection embeds in a product of groups of order
two, by the independent choices of signs of square roots.
As the wild subgroup has odd order, this kernel injects into
the cyclic tame quotient. Its exponent divides two, so it has
order at most two. For necessity one must consider any possible
involution in the kernel. Each such element restricts to the
same involution on the tame field, which is all the necessity
arguments below will use.

For $\epsilon=0$ no such involution can fix the projections.
If it did, on each pair $x,y$ in a sector the signs in
$\iota(x)=\pm x$ and $\iota(y)=\pm y$ would agree, since
$v(x-y)>a$ and $p$ is odd. The sign forced by $x^p/\pi$
would be $(-1)^{T_0/(p+1)}$. That forced by
$(x-y)/p^{1/(p-1)}$ would be $(-1)^{T_0/(p-1)}$.
These signs are opposite.

For $\epsilon=1$ the sector forces $\iota(x)=-x$ if it fixes the
projection. At $b\ne0$ this requires $\iota(\eta)=-\eta$ by
the evenness of $G,H$ and the signed derivative. The condition
is exactly $m$ odd and $(p+1)/2$ odd. Conversely assume it holds,
or take $b=0$. The map $x\mapsto-\iota(x)$ preserves each sector
within each sign. Indeed it preserves the sign by hypothesis
and preserves the sector by $\iota(\pi)=-\pi$.
For $x,y$ in that sector the residue of
$(x-y)/x^{p+2}$ is left unchanged under simultaneous application
of the map, because $p+2$ is odd. Thus on the $p$ distinct
residues of $(y-x)/x^{p+2}$ for fixed $x$ the map acts by
translation. More explicitly, put $s(y)=-\iota(y)$ and
$\psi(y)=\overline{(y-x)/x^{p+2}}$. The sector condition gives
$\overline{s(x)/x}=1$, whence
\[
 \psi(s(y))=\overline{\frac{s(y)-s(x)}{s(x)^{p+2}}}
             \overline{\left(\frac{s(x)}x\right)^{p+2}}
             +\psi(s(x))=\psi(y)+\psi(s(x)).
\]
Distinct roots have distinct coordinates by the distance formula. An involution acting by translation in odd characteristic
is trivial. The map $s$ also fixes the unique central root of each sign
because it preserves both the sign and the valuation. Thus
$\iota(x)=-x$ even for the central roots. This
proves the asserted drop.
\end{proof}

\subsection{A rank for the joint index}
Let $M=\Q_p^{\rm nr}(p^{1/T_0})$. This field contains the $p$th
roots of unity: dividing the cyclotomic polynomial at
$1+p^{1/(p-1)}Y$ by $p$ gives separable reduction $1+Y^{p-1}$.
Fix a primitive root $\zeta$. Use every sector of every sign
in Theorem~\ref{th:G}. Also use each degree-$p$ signed factor
in Theorem~\ref{th:C}, or its limit at $b=0$. For each such
set $\mathcal S$ of $p$ roots, choose one as $x_0$. Index the
others by $j\in\Fp$ according to the differences from $x_0$
divided by $\tau_\epsilon$ or, in Theorem~\ref{th:C}, by
$p^{1/(p-1)}$, reducing and dividing by any fixed nonzero
difference residue. Thus the $p$ distinct residues become $\Fp$.
For each set form
\[
 R_k=\sum_{j\in\Fp}\zeta^{-j}x_j^k\quad(1\le k<p).
\]
Take the first nonzero $R_k$ and use the class of $R_k^p$
in $M^\times/M^{\times p}$.

\begin{corollary}\label{cor:joint}
Suppose that all the residual multiplicities $n$ are in
$\{1,p,p+1,N,N+1\}$. Let $h_3$ be the $\Fp$-rank of these classes
and $T$ the least common multiple of all projected prime-to-$p$
parts from the preceding tests. Empty lists give $h_3=0$ or
$T=1$ respectively. Then the ramification index for all integral
roots is $T p^{h_3}$. In particular at $q=p^3$, $s=1/2$ this
gives $(p+1)p^{h_3}$ with $h_3\ge1$.
\end{corollary}
\begin{proof}
The scalings show that every Galois element over $M$ acts on the
labels by translation. If the scaling involves $x_0$, its quotient
by the conjugate scale reduces to one since the sector is fixed.
The Vandermonde determinant guarantees a nonzero $R_k$ because
$R_0=0$. Each translation by $j$ multiplies $R_k$ by $\zeta^j$,
so the $p$th power lies in $M$. A product of powers of the resolvents
is fixed if and only if its $p$th power is a $p$th power in $M$,
since $M$ contains $\zeta$. This is the elementary Kummer argument
of \cite[Section~9.24]{Kummer}. As in Theorem~\ref{th:E}, annihilators
give joint degree $p^{h_3}$. The remaining degree-$1$ and
degree-$(p+1)$ factors are already split over $M$, and projection
can change degrees only by powers of two. The tame quotient
calculation of Section~\ref{sec:global} proves the formula.
\end{proof}

The rank description can use one degree-$p$ field at a time.
For a sector take the monic product over that sector, defined
over $M$ since the sector is stable. For a nontrivial sector
extension its root algebra is a field of degree $p$, and the
scaled simple-root lifts in that algebra recover the remaining
roots. The resolvent power is independent of the starting root
for a fixed orientation. This gives a description by individual
fields without first forming their compositum. Unlike
Theorem~\ref{th:E}, this is not a three-coefficient test.
The $p$th-power test itself can be performed at fixed precision
once an element of $M$ is known. Its valuation must be divisible
by $p$ in the normalized value group. After removing that
uniformizer power, test the resulting unit for a $p$th root
modulo $p^3$. Such an approximation lifts by the inequality
$v(f(y))>2v(f'(y))$.

\section{A residue formula for the three consecutive digits}\label{sec:additive}
The rank in Corollary~\ref{cor:joint} can be computed without
constructing any sector field in the case $n=p^2+p+1$. This
includes every disc for $q=p^3$ and $s=1/2$. We first give the
local algebra, independently of the source of the polynomial.
Artin--Schreier presentations in mixed characteristic for
suitable degree-$p$ extensions are classical, as recalled by
Elder \cite[\S1]{Elder}. The calculation below extracts
simultaneous character coordinates from a single truncated
polynomial ring. We prove the needed congruences directly.

\subsection{The finite data}
Set $T=p+1$, $N=pT$, $k=N-T=p^2-1$, $\pi^T=p$,
$M=\Q_p^{\rm nr}(\pi)$ and $\kappa=\overline{\Fp}$.
Consider a monic polynomial
\[
 J=X^N-pD(X),\qquad D\in\OO_M[X],\quad D(0)\in\OO_M^\times ,
\]
with $T$ sectors as in Theorem~\ref{th:G} for $\epsilon=1$.
Precisely, all roots have valuation $1/N$, each residue
$\overline{x^p/\pi}$ labels a set of $p$ roots and distinct
members of such a set have distance of valuation $(T+1)/N$.
These conditions alone suffice. For our application, divide the
signed polynomial (or $V$) by its one central linear factor.
The central root belongs to $M$ by uniqueness, has valuation
at least one, and monic division preserves the bound one on
the valuations of all lower coefficients. The constant term
of the quotient has valuation one by the product of the roots.

Reduce $D$ modulo $p$, recording $\pi$ by an indeterminate $U$.
The result is $D_*(X,U)$ over $\kappa[U]/(U^T)$, since
$\pi$ is Eisenstein over the unramified base. For each choice
of a $T$th root $\delta_0$ of $D_*(0,0)$, solve
\begin{equation}\label{eq:implicitres}
 \delta(0)=\delta_0,\qquad
 d(X):=\delta(X)^T=D_*(X,X^p/\delta(X))
 \qquad\bmod X^N.
\end{equation}
The coefficients are determined successively, as the derivative
in $\delta$ at $X=0$ is $T\delta_0^{T-1}\ne0$. In the unramified
case $d$ is simply the reduction of $D$, common to the sectors.
Put $d_i=[X^i]d$ and choose
\begin{equation}\label{eq:ff}
 a^{p-1}=-d_0/d_k,\qquad c=a^p/d_0,\qquad
 f=a-c\sum_{i=2}^p d_{k+i}X^i .
\end{equation}
Determine $c_0,\ldots,c_p$ by the equation
\begin{equation}\label{eq:triang}
 f^p-X^k f=\sum_{i=0}^p c_i X^{pi}\delta^{T-i}\qquad\bmod X^N,
\end{equation}
and attach to this sector the vector
\[
 {\bf v}=(c_0,c_2,\ldots,c_{p-1},c_p+c_1^{1/p})\in\kappa^p .
\]

\begin{maintheorem}[Additive rank]\label{th:H}
These operations are defined and unique up to rescaling the
vector by $\Fp^\times$. For any finite list of the polynomials
$J$ above, their joint splitting field over $M$ has degree $p^h$,
where $h$ is the $\Fp$-dimension of the span of all their vectors.
Consequently at $s=1/2$, $q=p^3$ the exact index is $(p+1)p^h$.
\end{maintheorem}

\begin{proof}
Fix a sector and a root $x$ in it. Since the sector is stable
over $M$, its size bounds $[M(x):M]$ above by $p$ and $v(x)$
bounds the degree below by $p$. The powers $1,x,\ldots,x^{p-1}$
form a basis over $M$, with distinct valuations modulo $1/T$.
As $0\le i/N<1/T$ for these powers, integrality is equivalent
to integrality of all the coefficients. Thus the integral ring
modulo $p$ has dimension $pT$ over $\kappa$. The powers of $x$
through degree $N-1$ are independent over $\kappa$ modulo $p$ by
their distinct valuations below one. Consequently
\[
 \OO_{M(x)}/p=\kappa[X]/(X^N),\qquad x\longleftrightarrow X .
\]
The unit $x^p/\pi$ has $T$th power $D(x)$, so its image is
$\delta$ by \eqref{eq:implicitres} and the image of $\pi$ is
$X^p/\delta$.

Outside the sector, differences from $x$ have valuation $1/N$,
since larger valuation would give the same label. Hence
\[
 v(J'(x))=\frac{N-p+(p-1)(T+1)}N=2-\frac{p+2}{N}.
\]
The leading monomial contributes valuation $2-1/N$ to the
derivative, whence $v(D'(x))=(k-1)/N$. Thus
$(\partial_XD_*)(X,X^p/\delta)$ has order $k-1$.
Differentiating \eqref{eq:implicitres} modulo $X^{N-1}$ gives
\[
 \big(T\delta^{T-1}+(\partial_UD_*)(X,X^p/\delta)X^p/\delta^2\big)
 \delta'=(\partial_XD_*)(X,X^p/\delta).
\]
The multiplier is a unit. Both $\delta'$ and $d'$ have order
$k-1$. In particular $d_k\ne0$ and neither $\delta$ nor $d$
has terms of degree prime to $p$ below $k$.

Now $a^p=cd_0$ and $-a=cd_k$. In $f^p-X^kf-cd$ the constant
and every term of degree prime to $p$ vanish modulo $X^N$,
by \eqref{eq:ff} and $k+1=p^2$. For $i=1$ the power
$\delta^{T-i}$ is a $p$th power. For $i\ge2$ the first possible
term of degree prime to $p$ in $X^{pi}\delta^{T-i}$ has degree
at least $2p+k\ge N$. The $p$ resulting columns have distinct
initial degrees $p,2p,\ldots,p^2$ and nonzero leading coefficients.
They therefore give a triangular basis for the remaining terms.
This proves existence and uniqueness in \eqref{eq:triang},
with $c_0=c$. Changing $a$ rescales the vector as asserted.

Lift coefficients of $\kappa$ arbitrarily to unramified integers,
denoting lifts by tildes. Put $Z=\widetilde f(x)/x^T$. Its
valuation is $-1/p$. Multiplication by $x^N$ and reduction
modulo $p$ identify \eqref{eq:triang} with
\[
 Z^p-Z\equiv\sum_{i=0}^p \widetilde c_i/\pi^{T-i}
                 \pmod{\OO_{\overline{\Q}_p}} .
\]
Here $x^N/\pi^{T-i}=x^{pi}(x^p/\pi)^{T-i}$.
On elements of valuation at least $-1/p$, the operation
$z\mapsto z^p-z$ is additive modulo integral elements, since
every mixed term has a factor $p$. Replace $Z$ by
$Z-\widetilde{c_1^{1/p}}/\pi$. This removes the denominator
$\pi^p$ and adds $c_1^{1/p}$ to the coefficient of $1/\pi$.
Changing unramified lifts costs only integral terms.
The remaining denominators have exponents $T,p-1,\ldots,1$.

For $\sigma$ fixing $M$, $\sigma Z-Z$ is integral. Indeed,
if $\sigma x\ne x$, write $\sigma x=x(1+u)$, $v(u)=T/N$.
The unique term of valuation zero in the difference comes from
$-T\widetilde a x^{-T}u$, by expanding each power of $1+u$.
The correction in $M$ has no effect. Thus
$\chi(\sigma)=\overline{\sigma Z-Z}$ is nonzero precisely
when $\sigma x\ne x$. It belongs to $\Fp$ by the displayed
congruence and is additive since the residue action is trivial.
In particular its kernel fixes the sector field.

Take an $\Fp$-linear combination of these characters and form
the same combination of the corrected variables, with integer
lifts of scalars. Denote the sum by $W_0$. We have
$W_0^p-W_0\equiv A$ modulo integral elements, with $A\in M$
given by lifts of the combined vector over the indicated
denominators. If the vector vanishes, $W_0$ is integral and the
character vanishes. Otherwise $v(A)=-j/T$ with $p\nmid j$,
so $v(W_0)=-j/N\notin v(M^\times)$. To see that this forces
a nonzero character, correct $W_0$ by an integral element to
a root $W$ of $W^p-W=A$. In the translated polynomial in the
correction all coefficients are integral, the linear term is a
unit and the reduction is $Y^p-Y+\mathrm{constant}$. A simple
root lifts over the finite extension of $M$ containing $W_0$,
which is henselian with algebraically closed residue field.
Some conjugate of $W$ differs from it, and that difference is
a unit by uniqueness of the lift of zero for the polynomial
translated at $W$. The integral correction leaves the character
unchanged. This proves equality of all linear relations.

The common kernel of the characters fixes the splitting field,
as the calculation applies to every sector and each conjugate.
The image has order $p^h$ by linear algebra. For $s=1/2$
the tame factor is $p+1$ by Theorem~\ref{th:G}, and projection
does not alter the wild part.
\end{proof}

\begin{corollary}\label{cor:onerank}
For a nonempty list with unramified coefficients the rank is one
if and only if, for one sector of each polynomial, every entry
after the first is zero and the values $c_0^{p-1}$ agree across
the list.
\end{corollary}
\begin{proof}
Fix $a$ within each polynomial. Replacing $\delta$ by
$\xi\delta$ for $\xi^T=1$ multiplies $c_i$ by $\xi^i$.
Since $\xi^{1/p}=\xi^p$, the final entry scales by $\xi^p$.
The first entry stays nonzero and fixed. In a one-dimensional
span all vectors of the same polynomial must now coincide,
forcing the remaining entries to vanish by taking $\xi$
primitive. The intersection condition between polynomials is
exactly that the ratios of first entries belong to $\Fp^\times$.
\end{proof}

\begin{corollary}[A single polynomial identity]\label{cor:pure}
In the unramified case the rank is one with prescribed common
$c_0^{p-1}=\ell\ne0$ if and only if for each $J$ there exists
a polynomial $g$ of degree at most $p$ such that
\[
 d=\ell g^p-X^k g\pmod {X^N}.
\]
In particular the test for $\ell=-1$ has no sector labels or
extension-field root choices beyond those for $d$ itself.
\end{corollary}
\begin{proof}
If the vector is supported at its first entry, subtract
$h=c_1^{1/p}X\delta$ from $f$. Indeed
\[
 h^p-X^kh=c_1X^p\delta^p-c_1^{1/p}X^{p^2}\delta .
\]
By \eqref{eq:triang} the remaining right side is $c_0d$.
Divide $f-h$ by $c_0$ and truncate after degree $p$. Higher
terms have no effect since $p(p+1)=k+p+1=N$.
Conversely take $c^{p-1}=\ell$ and $f_*=cg$. Then
$f_*^p-X^k f_*=cd$. Its constant $a$ satisfies
$a^p=cd_0$, $-a=cd_k$ by comparison in degrees zero and $k$.
Comparison in degrees $k+2$ through $k+p$ forces the coefficients
of $f_*$ in degrees $2$ through $p$ to equal those in
\eqref{eq:ff}. Only a linear term can differ. Since
$\delta-\delta_0$ has order at least $p$, this linear term
is $bX\delta$ modulo $X^{p+1}$ for some $b\in\kappa$.
Its contribution cancels in the last entry of the vector
by the displayed identity. Apply Corollary~\ref{cor:onerank}.
\end{proof}

\subsection{Taylor input without factoring}
Suppose $n=N+1$ in the original family. We supply the input
$D_*$ directly, including nonunit and zero boundaries. Define
\[
 \bar U=\bar G/X^{2n},\qquad
 C=\left[\frac{1}{2\bar U}\sum_{i=0}^{n-1}
               \overline{g_{n+i}/p}X^i\right]_{<n},\qquad
 L=[X^{2n-p^2-1}](\bar H/\bar U),
\]
where $g_i=[X^i]G$, the brackets with subscript mean truncation,
and $\bar H$ is the square root in Lemma~\ref{lem:boundary},
using $\bar T(z)=1$ there. This reduced square root is defined
also when $b=0$. Write $u=\bar U(0)$, $b_1=[X]C$ and let
$\gamma$ denote the image of $\eta/p^3$ in $\OO_M/p$ for the
chosen sign, changing $\eta$ to $-\eta$ for the other sign
and taking $\gamma=0$ for $b=0$. Here $e\ge3$ and
$\eta\in M$ after the unramified enlargement.
\begin{proposition}\label{prop:taylor3}
We have $C(0)=0$, $b_1\ne0$ and $v(g_1)\ge3$. In
$(\OO_M/p)[X]$ the input to \eqref{eq:implicitres} is
\[
 \boxed{D_*=-C/X+\frac{\gamma L}{2}X^p+
 \frac{\overline{g_1/p^3}-\gamma}{2b_1^2u}X^{N-1}.}
\]
In particular, when $e=3$, $s=1/2$, $\gamma^2=1$ at
the singular residue and
$\gamma^2=\bar\lambda^{p^3-2}/(4(1-\bar\lambda))$ otherwise.
\end{proposition}
\begin{proof}
Take first $b\ne0$. In the notation of the continued fraction
$P=P_+=A_1-\eta A_2/(2p^2)$, and
\[
 G=U\left(A_1^2-\eta^2 A_2^2/(4p^4)\right),
 \qquad \bar A_2=LX^{p+1}.
\]
The sign of $L$ follows from the negative sign in
$\log(R_+/R_-)$ and the reversed order $P_--P_+$ in $A_2$.
Reducing $G-UX^{2n}$ modulo $p^2$ leaves
$2UX^n(A_1-X^n)$. Hence $C$ is the reduction of
$(A_1-X^n)/p$. Each signed constant has valuation at least
two by the central root and the outer product. Its coefficient
of $X$ has valuation one by that same product, since a product
omitting an outer root instead of the central one has strictly
larger valuation. The signed perturbation of the coefficient
of $X$ has valuation at least two by the reduction of $A_2$.
This gives the assertions about $C$.

The bracket at zero gives
$\overline{A_2(0)/p}=1/(ub_1)$ since $A_2'(0)\in p\OO_K$,
$A_1(0)\in p^2\OO_K$ and $\bar V_1(0)=1/u$.
Differentiating the formula for $G$ at zero yields
\[
 g_1\equiv 2U(0)A_1'(0)A_1(0)\pmod{p^4}.
\]
Indeed the term with $U'$ has valuation at least four and
the remaining error contains $(\eta^2/p^4)A_2(0)A_2'(0)$.
Thus $P(0)/p^2$ modulo $p$ equals
$t=(\overline{g_1/p^3}-\gamma)/(2ub_1)$.
In the factorization $P=(X-x_0)(X^N-pD)$ we have
$D(0)\equiv-b_1\bmod p$ by the linear coefficient and
$v(x_0)\ge1$. The constant then gives $x_0/p\equiv-t/b_1$.
Comparing the rest of $(P-X^n)/p$ gives the stated formula.
All congruences involving $\gamma$ are modulo $p$, retaining
nilpotents for a ramified sign field. At $b=0$ use $A_1=V$,
$G=UV^2$. The same calculation omits the bracket and the terms
in $A_2$, since $\gamma=0$. Finally use \eqref{coords} and
$\bar b=1/4$ for $s=1/2$.
\end{proof}

\subsection{The common wild extension at the half parameter}
\begin{maintheorem}\label{th:uniform13}
Let $p$ be any odd prime, $s=1/2$ and $q=p^3$. The joint rank
$h_3$ in Theorem~\ref{th:H} is one and
\[
                     e(L_3/\Q_p)=p(p+1).
\]
More precisely, put $K_0=\Q_p^{\rm nr}$. Fix $c\in\kappa$ with
$c^{p-1}=-1$ and lift it to any $\widetilde c\in\OO_{K_0}$.
For $\pi^{p+1}=p$ and $w^p-w=\widetilde c/p$ we have
\[
              L_3 K_0=K_0(\pi,w).
\]
This extension is cyclic. Its positive lower and upper ramification
breaks are $p+1$ and $1$, respectively.
\end{maintheorem}

We keep the notation of Proposition~\ref{prop:taylor3}. Write $F_j$
for the length-$p^j$ truncation at $s=1/2$ and use $G_j,H_j,U_j$
in the same coordinate for all $j$. Set $r=\bar\lambda$,
$n(j)=1+p+\cdots+p^{j-1}$, $A(X)=\bar G_1/X^2$ and $A=A(0)$.
Every residual digit is the same. Thus $A\ne0$ and
$\bar G_j=\bar G_1^{n(j)}$ by the digit formula, whence
$\bar U_j=A(X)^{n(j)}$. Also $\bar b=1/4$ at each height.
All coefficients of both signs are therefore unramified.
Use the polynomials of degree less than $n(j)$
\[
 C_j=\overline{\frac{(P_{j,+}+P_{j,-})/2-X^{n(j)}}p},
 \qquad \nu=C_1,\quad Q=C_2,\quad C=C_3 .
\]
Here $\nu$ is a scalar. By Theorem~\ref{th:A} the nonleading
coefficients of each sign lie in $p\OO_D$. Hence
\begin{equation}\label{eq:center13}
 G_j\equiv U_j X^{2n(j)}
       \left(1+2p\,\frac{\widetilde C_j}{X^{n(j)}}\right)
                  \pmod {p^2}
\end{equation}
for arbitrary unramified lifts. In particular
$\overline{G_1'(0)/p}=2A\nu$ and the two definitions of $C$
agree.

\begin{lemma}[Overlap of the first three truncations]\label{lem:overlap13}
In the residue polynomial ring one has
\[
              C/X=X^k Q+Q^p-\nu^p X^{p^2}.
\]
\end{lemma}
\begin{proof}
First we prove the digit congruence
\begin{equation}\label{eq:digit13}
             F_3(z)F_1(z^p)\equiv F_2(z)F_2(z^p)\pmod {p^2}.
\end{equation}
Let $m_0=(p-1)/2$. In $(1/2)_{pa}/(pa)!$ the multiples of $p$
give exactly $(1/2)_a/a!$. The remaining product consists of
$a$ blocks
\[
 B(v)=\frac{\prod_{0\le h<p,\,h\ne m_0}(pv+h+1/2)}
              {\prod_{1\le h<p}(pv+h)}\qquad (0\le v<a).
\]
Both sets of unit factors at $v=0$ reduce to $\Fp^\times$.
Therefore $B(0)\equiv1\bmod p$ and $B(v)/B(0)\equiv1\bmod p^2$
by expanding the factors to first order and cancelling the two
sums of inverses. For $0\le i\le m_0$ the final $i$ factors are
units. Their ratio to the factors at $a=0$ is congruent to
\[
     1+pa\sum_{h=0}^{i-1}\big((h+1/2)^{-1}-(h+1)^{-1}\big)
                  \pmod {p^2}.
\]
For $m_0<i<p$ the numerator acquires another multiple of $p$
and the denominator stays a unit in this last block. Cubing, we
obtain $a_{pa+i}\equiv a_a(a_i+pa d_i)\bmod p^2$ for integral
$d_i$ independent of $a$, taking $d_i=0$ in the latter case.
Consequently with $\theta=z\,d/dz$ and $D(z)=\sum_{i<p}d_i z^i$,
\[
 F_{j+1}(z)\equiv F_1(z)F_j(z^p)+pD(z)(\theta F_j)(z^p)
                        \pmod {p^2}.
\]
Apply this at $j=2,1$ and subtract after multiplication by
$F_1(z^p),F_2(z^p)$, respectively. The error vanishes because
$\theta\bar F_2(z)=(\theta\bar F_1)(z)\bar F_1(z^p)$.
This proves \eqref{eq:digit13}.

Work in $(\OO_K/p^2)((X))$ after unramified enlargement.
Let $\sigma$ lift the $p$-power map on residues. For $r\ne1$
put $Y=(\lambda+X)^p-\sigma\lambda$. At $r=1$ use
\[
           Y=X^p+\frac{1-(1-X^2)^p-X^{2p}}{2X^p}.
\]
The second summand is a multiple of $p$, so $1-Y^2=(1-X^2)^p$
in this ring. In both coordinates $Y\equiv X^p\bmod p$,
$Y^p=X^{p^2}\bmod p^2$, and $F_j(z^p)=G_j^\sigma(Y)$.
The polynomials $U_j^\sigma(Y)$ are units in the power series
ring. Indeed at $r=1$ both $G_j$ and $W_j$ are even by reflection
of the roots, so $U_j$ is a polynomial in $X^2$. Thus the negative
powers in $Y$ introduce no poles into the units.

The leading monomials in
$G_2 G_2^\sigma(Y)/G_1^\sigma(Y)$ give
$X^{2(p+1)}Y^{2p}=X^{2n(3)}$.
Now apply \eqref{eq:center13} to \eqref{eq:digit13}.
In a term already multiplied by $p$ it suffices to substitute
$Y=X^p$, and the residue Frobenius gives
$C_j^\sigma(X^p)=C_j(X)^p$. After cancelling the leading
monomials and units, the negative powers in
\[
 \frac{C}{X^{n(3)}}\quad\text{and}\quad
 \frac{Q}{X^{p+1}}+\frac{Q^p}{X^{p^2+p}}-\frac{\nu^p}{X^p}
\]
agree. Indeed the ratio of the units is $1$ modulo $p$ and its
difference from $1$ divided by $p$ reduces to a power series.
Both displays have only negative powers. Multiplication by
$X^{n(3)-1}$ proves the claim.
\end{proof}

\begin{lemma}[Two scalar tests]\label{lem:scalars13}
Put $R=b_1^2u$ and $\alpha=\overline{G_3'(0)/p^3}$.
For a pair of unramified signs of the form in
Proposition~\ref{prop:taylor3} satisfying the overlap identity,
the two polynomials have rank one with $c_0^{p-1}=-1$ precisely
when
\begin{equation}\label{eq:scalars13}
          \alpha=2R\nu,\qquad (\gamma/R)^{p^2}=\gamma L .
\end{equation}
\end{lemma}
\begin{proof}
With $d=D_*$, the test of Corollary~\ref{cor:pure} requires
$d=-g^p-X^k g\bmod X^N$. Subtract the contributions of $Q$ by
Lemma~\ref{lem:overlap13}. The new right side to be matched is
\[
       d+Q^p+X^kQ=\nu^p X^{p^2}
                 +\frac{\gamma L}2 X^p
                 +\frac{\alpha-\gamma}{2R}X^{N-1}.
\]
Comparing degrees $0$ and $pi$ for $2\le i<p$ gives
$g-Q=E X+D X^p$ since $p(p-1)<k$. The remaining three degrees
$p,N-1,p^2$ give
\[
 E^p=-\gamma L/2,\qquad D=(\gamma-\alpha)/(2R),\qquad
 D^p+E=-\nu^p.
\]
These are soluble exactly when
$(\nu+(\gamma-\alpha)/(2R))^{p^2}=\gamma L/2$.
Adding and subtracting this equality for the two signs gives
\eqref{eq:scalars13}, and the steps reverse.
\end{proof}

\subsection{The residual field and the level-four parameter}
\begin{lemma}\label{lem:legendre13}
If $r\ne1$, then $p\ge5$ and $r/64$ is a regular supersingular
residue at level four in the sense of \cite[Theorem~6.1]{Return}.
Moreover $r$ and $1-r$ are nonzero squares in $\mathbb F_{p^2}$.
\end{lemma}
\begin{proof}
At $p=3$ one has $\bar F_1=1-z$. For $p\ge5$ take $t$ with
$r=4t(1-t)$. We first verify the finite Clausen identity
\begin{equation}\label{eq:clausen13}
 \bar F_1(4t(1-t))=
       \left(\sum_{i=0}^{m_0}\binom{m_0}i^2 t^i\right)^2,
       \qquad m_0=(p-1)/2 .
\end{equation}
Over $\Q$ put $Y=\sum_{i\ge0}((1/2)_i/i!)^2t^i$. The coefficient
recurrence gives $t(1-t)Y''+(1-2t)Y'-Y/4=0$.
For $z=4t(1-t)$, $\theta=t(1-t)(1-2t)^{-1}d/dt$. Substitution
gives $\theta^2Y=a\theta Y+bY$ with
$a=z/(2(1-z))$, $b=z/(16(1-z))$. Thus for $S=Y^2$,
\[
 \theta^3S=3a\theta^2S+(\theta a+4b-2a^2)\theta S
                      +(2\theta b-4ab)S
 \quad\Longrightarrow\quad \theta^3S=z(\theta+1/2)^3S .
\]
Since $z$ is a parameter at $t=0$ and $S(0)=1$, this gives
the characteristic-zero series with coefficients $a_i$.
Reduce through degree $p-1$ in $t$ using
$(1/2)_i/i!\equiv(-1)^i\binom{m_0}i\bmod p$ for $i<p$.
Both resulting polynomials have degree at most $2m_0$, proving
\eqref{eq:clausen13}.

Write $f(x)=x(x-1)(x-t)$ and $E_t:y^2=f(x)$. Its three roots
are distinct as $r\ne0$. The coefficient of $x^{p-1}$ in
$f^{m_0}$ is $(-1)^{m_0}$ times the sum in
\eqref{eq:clausen13}, by binomial expansion. Hence it vanishes.
For clarity we give the implication for supersingularity.
The invariant differential $\Omega=dx/(2y)=f^{m_0}dx/(2y^p)$
is exact in characteristic $p$. Indeed $\deg f^{m_0}<2p-1$
and the only possible nonintegrable monomial has just vanished.
In $T=-x/y$ at infinity the coefficient of $T^{p-1}dT$ is
therefore zero. Lift $t$ to an unramified ring, write
$\Omega=\sum_{i\ge0}a_i^*T^i\,dT$ with $a_0^*=1$, and integrate
termwise with constant zero to obtain $\mathcal L$.
Since $[p]^*\Omega=p\Omega$ by invariance,
$\mathcal L([p](T))=p\mathcal L(T)$.
The terms of $[p](T)$ below degree $p$ vanish modulo $p$ by
differentiation. In degree $p$ the nonlinear terms on the left
are multiples of $p$ as well, including the term with denominator
$p$ whose numerator contains $p^p$. Thus
$[T^p][p](T)\equiv a_{p-1}^*\equiv0\bmod p$.
The reduction of $[p]$ factors through relative Frobenius
because its differential vanishes. The remaining degree-$p$
isogeny has zero differential by this coefficient calculation,
so is purely inseparable too. Here vanishing differential means
the pulled-back functions are $p$th powers over the perfect base.
This proves supersingularity.

In particular $[p]$ is the second relative Frobenius followed
by an isomorphism $E_t^{(p^2)}\longrightarrow E_t$. On the
quotients by negation the isomorphism takes $\infty,0,1,t^{p^2}$
to $\infty,0,1,t$, respectively, since $[p]$ fixes the labelled
two-torsion. A fractional linear map fixing the first three is
the identity. Hence $t\in\mathbb F_{p^2}$. Since $p\equiv\pm1
\bmod4$, the abscissas of all points of order four are fixed by
the second Frobenius as well. For $2P=(0,0)$, the tangent formula
\[
            x(2P)=\frac{(x(P)^2-t)^2}{4f(x(P))}
\]
gives $x(P)^2=t$. Replacing $x$ by $1-x$ and rescaling $y$ over
the algebraic closure gives the same assertion for $1-t$.
Thus $r=4t(1-t)$ and $1-r=(1-2t)^2$ are the required squares.

We spell out the normalization on the modular curve. Conjugating
$\Gamma_0(4)$ by $\tau\mapsto2\tau$ gives $\Gamma(2)$, since
the upper-right entry doubles and the lower-left one halves.
The corresponding elliptic curve at $2\tau$ is the quotient of
the one at $\tau$ by the order-two part of its cyclic marking,
as seen by enlarging the lattice by $1/2$. For the Legendre
coordinate with expansion $16q_\tau+O(q_\tau^2)$ at this cusp,
$q_\tau=\exp(2\pi i\tau)$, one has
\[
 \lambda_L(2\tau)=\frac{16}{t_4+16},\qquad
 t_4=\left(\frac{\eta_{\rm Ded}(\tau)}
                    {\eta_{\rm Ded}(4\tau)}\right)^8 .
\]
Indeed both coordinates generate the genus-zero function field
as in \cite[\S3]{Return}. The Legendre formula
$j=256(1-t+t^2)^3/(t^2(1-t)^2)$ and
$j(2\tau)=q_\tau^{-2}+O(1)$ give the next coefficient $-128$.
Since $t_4=q_\tau^{-1}-8+O(q_\tau)$ by the eta product, these
terms determine the fractional linear transformation. It
extends on the good model at $p\ge5$, since $t_4$ is a coordinate
there and the transformation has unit determinant. The identity
for the quotient $j$ therefore specializes as well. Its three
cusps are $t=0,1,\infty$ by the poles of this $j$-function.
Consequently our $t$ gives a smooth marking, and the source
is supersingular since an isogeny of degree two preserves the
geometric $p$-torsion. Finally the coordinate of \cite{Return} is
\[
                x_4=\frac{t_4}{(t_4+16)^2}
                    =\frac{t(1-t)}{16}=\frac r{64}
\]
at the residue in question. Its regularity follows from
$r(1-r)\ne0$.
\end{proof}

\subsection{Calculation of the two scalars}
\begin{lemma}\label{lem:values13}
For the half parameter,
\[
             L=A^{-1},\quad \gamma^{p^2}=\gamma,\quad
             b_1^2u=A,\quad \alpha=2A\nu .
\]
\end{lemma}
\begin{proof}
We first normalize Cartier extraction in both coordinates. Write
$z=1-t'^2$, where $t'=X$ at $1$ and $t'$ is a local square root
elsewhere. Put $\omega=dt'/(1-t'^2)$, $\omega_0=[X^0]\omega/dX$.
Then $\omega_0=1$ at $1$ and
$\omega_0=-1/(2r\sqrt{1-r})$ elsewhere, with the chosen root.
By Lemma~\ref{lem:legendre13} both $\omega_0$ and $A$ belong
to $\mathbb F_{p^2}^\times$. The same holds for either $\gamma$
by Proposition~\ref{prop:taylor3}, since $r$ and $1-r$ are squares
at every regular residue.

Let $V$ be the square root of $z/r$ reducing to one at $X=0$,
in the residue power series ring. Lemma~\ref{lem:boundary}
gives $\bar H_j\,dX=V^{p^j}\omega/\omega_0$ by comparison of
squares and constant terms. Define
\[
 \ell_j=[X^{2n(j)-p^{j-1}-1}](\bar H_j/\bar U_j)
     =[X^{-p^{j-1}-1}](\bar H_j/\bar G_j).
\]
Apply the extraction of Section~\ref{sec:continued} exactly
$j-1$ times to $\bar H_j\,dX/\bar G_j$. At each step
$\bar G_i=\bar G_1\bar G_{i-1}^p$ and
$\omega/\bar G_1-\omega$ is exact by the calculation there.
Thus the resulting differential is
$V^p\omega/(\omega_0^{1/p^{j-1}}\bar G_1)$.
Its coefficient of $X^{-2}dX$ is
$\ell_j^{1/p^{j-1}}=\omega_0^{1-1/p^{j-1}}/A$. We obtain
\[
               \ell_j=\omega_0^{p^{j-1}-1}A^{-p^{j-1}},
                  \qquad L=\ell_3=A^{-1}.
\]

Suppose first $r=1$. Both $\alpha$ and $\nu$ vanish by evenness.
At height two take $A_1,A_2$ of Theorem~\ref{th:continued}.
Its proof gives $\bar A_2=\ell_2X$ and
$[A_1,A_2]=pV_1$ with $\bar V_1(0)=1/A^{p+1}$.
The sign is positive in $\bar A_2$ because the defining
difference is $P_- - P_+$. Since $A_1'(0),A_2(0)\in p\OO_K$,
evaluation at zero after division by $p$ gives
\[
               -Q(0)\ell_2=1/A^{p+1}.
\]
Here $\ell_2=A^{-p}$, so $Q(0)=-1/A$. Lemma~\ref{lem:overlap13}
gives $b_1=Q(0)^p$. Consequently
$b_1^2u=A^{p^2-p+1}=A$ since $A\in\Fp^\times$. This case includes
$p=3$.

Now let $r\ne1$. We give the exact dependency on the companion
manuscript. The two-step estimate of \cite[Theorem~6.1]{Return}
uses factorial division, modular correspondences and the
commutant of the supersingular endomorphisms. Its proof does
not use our local factors or any ramification index. At level
four put $x=\lambda/64$ and $y=\sigma x$ in that theorem.
These are unramified lifts of the prescribed residues by
Lemma~\ref{lem:legendre13}. Its sign
$(1-r)^{(p^2-1)/2}$ is $+1$. For truncation length $p^j$ the
$i$th moment in that theorem is
\[
        \sum_{h<p^j}h^i\binom{2h}h^3 x^h
             =(\theta^i F_j)(\lambda).
\]
Taking $n=p$ there and writing $D_i$ for its integral
error series gives, for $i=1,2$,
\[
 (\theta^i F_3)(\lambda)-p^2(\theta^i F_1)(\lambda)
       =p^{8-i}\binom{2p}p^3x^p D_i(p).
\]
In particular
\begin{align*}
 \theta F_3(\lambda)&\equiv p^2\theta F_1(\lambda)\pmod{p^4},\\
 \theta^2 F_3(\lambda)&\equiv p^2\theta^2 F_1(\lambda)\pmod{p^3}.
\end{align*}
The first congruence divided by the unit $\lambda$ gives
$\alpha=\overline{G_1'(0)/p}=2A\nu$. Subtracting the first from
the second and dividing by $2\lambda^2$ gives
$\overline{([X^2]G_3)/p^2}=[X^2]\bar G_1=A$.
On the other hand each signed constant of height three belongs
to $p^2\OO_K$, each quadratic coefficient to $p\OO_K$, and
each linear coefficient divided by $p$ reduces to $b_1$ by
Proposition~\ref{prop:taylor3}. In $G_3=U_3P_{3,+}P_{3,-}$
only the product of the two linear terms times $U_3(0)$ can
therefore contribute to this reduction. This gives $b_1^2u=A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:uniform13}]
By Lemma~\ref{lem:values13}, \eqref{eq:scalars13} holds at every
residual zero. Explicitly put $B=\gamma/(2A)$. A certificate
for either sign in Corollary~\ref{cor:pure} is
\[
             g=Q-B^pX+(B-\nu)X^p .
\]
Indeed $B^{p^2}=B$, so the terms of degree $p^2$ from the last
two summands in $g^p+X^kg$ add to $-\nu^p X^{p^2}$.
All signs and all discs give the same $c_0^{p-1}=-1$.
The list is nonempty since $\deg\bar F_1=(p-1)/2$.
Theorem~\ref{th:H} gives the rank and the stated index.

To identify the field, take any outer root $x$ of a sign and
a sector over $M=K_0(\pi)$. Lift the coefficients of $cg$ to
unramified integers and put $Z=\widetilde{cg}(x)/x^T$. Since
$(cg)^p-X^k(cg)=cd$ modulo $X^N$, the reduction calculation
of Theorem~\ref{th:H} gives
$Z^p-Z-\widetilde c/p\in\OO_{M(x)}$ and $v(Z)=-1/p$.
The equation for an integral correction $Y$ making $Z+Y$
a root of $W^p-W=\widetilde c/p$ reduces to
$Y^p-Y+\mathrm{constant}=0$. Indeed the mixed coefficients
have valuation at least $1-(p-1)/p>0$. All $p$ simple roots
lift in $M(x)$ by Hensel's lemma. Each resulting $w$ has
valuation $-1/p$, forcing degree $p$ over $K_0$ and also over
$M$. Translating the same equation at $w$ gives all roots
already in $K_0(w)$, so this degree-$p$ extension is Galois.
The tame field $M$ is cyclic of degree $p+1$ over $K_0$ since
all $(p+1)$st roots of unity lie there. By coprimality the
compositum is cyclic of degree $N$ and equals each $M(x)$.
The lifted splitting field contains $M$ by Theorem~\ref{th:G}
and its proof, and the central roots are unramified by
uniqueness. Projection retains its full degree since $m=0$.
This proves the asserted equality over $K_0$.

Finally $x$ is a uniformizer for the extension of degree $N$.
Each nonidentity wild automorphism takes $x$ to a distinct
member of its sector, so the integral valuation of the
difference is $N r_1=p+2$ by Theorem~\ref{th:G}. Thus the
last lower group of order $p$ occurs at $p+1$. The index
of this group in inertia is $p+1$ throughout the positive
lower interval, so the Herbrand integral gives upper break one.
\end{proof}

\subsection{The four signatures and their parameter discs}\label{sec:four14}
We now put the half parameter in a larger class. The sign in
the two-step congruence may be negative. There is also a different
source of wild characters when the last parameter moves. We distinguish
the two phenomena.

Fix $p\ge5$, $d_*\in\{2,3,4,6\}$ and $s_*=1/d_*$. Set
$T=p+1$, $N=pT$, $k=p^2-1$ as above and $K_0=\Q_p^{\rm nr}$.
Write $s_i$ for the successive shifts in
Lemma~\ref{lem:boundary}. Consider the following condition:
\begin{equation}\label{eq:three14}
 s_i\equiv s_*\ \text{or}\ 1-s_*\pmod p\qquad (0\le i\le2).
\end{equation}
The choices may vary with $i$. The map $s\mapsto 1-s$ leaves
the entire truncation unchanged. The shifts of $s_*$ belong to
$\{s_*,1-s_*\}$ in characteristic zero because $p\equiv\pm1\bmod d_*$.
In particular \eqref{eq:three14} includes $s\equiv s_*\bmod p^3$.

Use the same unramified lift $\lambda$ at each comparison of
parameters, taking the Teichm\"uller lift of $r$ for definiteness.
At a common residual zero let $G_{t,j}$ denote the polynomial in
\eqref{coords} for parameter $t$ at length $p^j$. Put
\[
 A=[X^2]\bar G_{s_*,1},\quad
 \nu_i=\overline{G_{s_i,1}'(0)/p}/(2A),\qquad
 \nu_*=\overline{G_{s_*,1}'(0)/p}/(2A),\qquad z_i=\nu_i-\nu_* .
\]
These $z_i$ are independent of the lift, since translation by $pa$
adds the same $\bar a$ to all centres at a regular residue. At
the singular residue they vanish by evenness.

\begin{maintheorem}[Rank on reflected parameter discs]\label{th:four14}
Let $q=p^3$ and assume \eqref{eq:three14}. Write $m=v(b)$,
including $m=\infty$ for $b=0$. If $\lfloor p/d_*\rfloor=0$,
there are no integral roots. Otherwise let $\tau=1$ if $z_1\ne0$
at some residual zero, and $\tau=0$ otherwise. The joint wild rank
and the index of the field of all integral roots are
\[
 \boxed{\quad h_3=1+2\tau+2[\,m=1\,],\qquad
 e(L_3/\Q_p)=T_z p^{h_3}.\quad}
\]
Here $T_z=T$ unless the only residual zero is $1$ and the
halving rule of Theorem~\ref{th:G} applies, in which case
$T_z=T/2$. In particular, for $s\equiv s_*$ or $1-s_*\bmod p^3$
we have $\tau=0$.

For the four exact signatures in the nonempty case, $L_3K_0$
is the very same cyclic field $K_0(\pi,w)$ of
Theorem~\ref{th:uniform13}, with the same breaks. This also holds
when $\tau=0$, $m\ne1$ and $T_z=T$. In the rank-one case with
$T_z=T/2$ the projected field is its subfield of index two.
\end{maintheorem}
For example, the empty case occurs at $p=5$, $d_*=6$.
For $p=3$ the exact half parameter is covered by
Theorem~\ref{th:uniform13}. The quarter parameter has no integral
roots there, and the other two parameters are outside $\Z_3$.

\subsection{From a finite zero to a marked supersingular point}
Use a modular level $a\in\{1,2,3,4\}$ and put
\[
 (s_*,C_a)=(1/6,1728),\ (1/4,256),\ (1/3,108),\ (1/2,64)
\]
respectively. The subscript $a$ in this subsection denotes a level.
Write $H_a(z)=\bar F_{s_*,p}(z)$ in the length-$p$ notation of
Lemma~\ref{lem:boundary}.

\begin{lemma}\label{lem:mark14}
For every zero $r\ne1$ of $H_a$, the coordinate $r/C_a$ is
a regular supersingular residue in \cite[Theorem~6.1]{Return}.
In particular $r\in\mathbb F_{p^2}$, and
\[
                 \big(r(1-r)\big)^{(p^2-1)/2}=1 .
\]
\end{lemma}
\begin{proof}
\emph{Step 1. Cusp identities.}
For the four signatures every digit polynomial is the same
by the shift rule. Hence the reduction $Y_a(z)$ of the full
series satisfies $Y_a(z)=H_a(z)Y_a(z)^p$ by grouping the
coefficients in blocks of $p$. In the notation of
\cite[\S3]{Return}, write $G^{(a)}$ for the weight-two series
with $x_a$-expansion $\sum g_n x_a^n$. The factorial coefficient
table gives $g_n=C_a^n a_n$. At the cusp,
$H_a(C_ax_a)=(\bar G^{(a)})^{1-p}$. The formal series involved
are $p$-integral by the product for the modular parameter and
the integrality of $a_n$. We use the frame
$G^{(a)}=\partial\log x_a/\sqrt{1-C_ax_a}$ as in that paper,
following Sun's modular calculation \cite[\S\S2--8]{Sun14}.

Put $D=1-u+u^2$ with $u=16/(t_4+16)$ as in
Lemma~\ref{lem:legendre13}. The quotient has invariant
$J=j(2\tau)=256D^3/(u^2(1-u)^2)$. We have
$G^{(4)}=(\partial u)/(u(1-u))$. Since differentiation at
$2\tau$ introduces a factor two, the square of
$G^{(1)}(2\tau)/G^{(4)}(\tau)$ equals
\[
 \frac{(u(1-u)J'/J)^2}{4(1-1728/J)}=D,
 \qquad J-1728=\frac{64(2u-1)^2(u-2)^2(u+1)^2}{u^2(1-u)^2}.
\]
Here $J'=dJ/du$. Consequently
\begin{equation}\label{eq:mark14}
 H_1(1728/J)=D^{-(p-1)/2}
       \left(\sum_{i=0}^{(p-1)/2}\binom{(p-1)/2}i^2u^i\right)^2
\end{equation}
by \eqref{eq:clausen13}. The cusp expansion proves an identity
of rational functions since $u$ has a simple zero there.

For $a=2,3$ put $t=t_a$ and let $J=j(\tau)$ be the invariant of
the marked source. The following identities use the column for
our cusp convention in \cite[Table~7]{Maier}:
\[
\begin{array}{c|c|c|c}
 a&J&J-1728&W=(tJ'/J)^2/(1-1728/J)\\\hline
 2&(t+256)^3/t^2&(t+64)(t-512)^2/t^2&(t+256)/(t+64)\\
 3&(t+27)(t+243)^3/t^3&(t^2-486t-19683)^2/t^3&(t+243)/(t+27)
\end{array}
\]
The last two columns follow by subtraction and differentiation.
As $G^{(a)}=-\partial\log t$, $W=(G^{(1)}/G^{(a)})^2$.
The cusp identity is therefore
\[
 H_a\big(C_a t/(t+c_a)^2\big)=W^{(p-1)/2}H_1(1728/J),
             \qquad c_2=64,\quad c_3=27.
\]
The parameter $1/t$ has a simple zero, so the same rational
identity argument applies here as well.

\emph{Step 2. Supersingularity.}
At level one take a Legendre parameter $u$ with $J=1728/r$.
Such a parameter exists by the displayed rational map over the
algebraic closure, and $u(1-u)D\ne0$. Equation~\eqref{eq:mark14}
and the Hasse calculation of Lemma~\ref{lem:legendre13} show that
the curve is supersingular. This reasoning also applies to a zero
at $r=1$ when testing the right side of the level-two or level-three
identity. At these levels take $t$ above $r/C_a$, so
$t\ne0,\pm c_a,\infty$. It gives a smooth marked source by
\cite[\S3]{Return}. If $J\ne0$, then $W$ is finite and nonzero
and the level-one argument applies. If $J=0$, the relevant
value is $t=-256$ or $-243$. There $W$ has a simple zero
and $J$ a triple zero. The order on the right is exactly
$(p-1)/2-3\lfloor p/6\rfloor$ by the degree of $H_1$.
It is positive only for $p\equiv5\bmod6$. In this case the
coefficient of $x^{p-1}$ in $(x^3+1)^{(p-1)/2}$ vanishes.
The same differential argument as in Lemma~\ref{lem:legendre13}
shows supersingularity at $J=0$. Level four is already proved
there. The argument with $[p]$ in \cite[\S6]{Return} fixes each
prime-to-$p$ cyclic marking under the second Frobenius, giving
$t,r\in\mathbb F_{p^2}$ whenever defined.

\emph{Step 3. The product of the two square classes.}
At any supersingular invariant $J$, choose a Legendre model.
Its parameter belongs to $\mathbb F_{p^2}$ by the argument with
two-torsion in Lemma~\ref{lem:legendre13}. That proof gives
square roots of $u$ and $1-u$ in the same field. The formula for
$J-1728$ now exhibits a square. Hence $r(1-r)=1728(J-1728)/J^2$
is a square at level one. For levels two and three $1-r$ is a
square by the formula for $t$, and it suffices to show that $t$
is a square. At level two choose $u$ with $t=256(1-u)/u^2$.
Substitution gives precisely the Legendre invariant of the
marked source, so the preceding argument applies. At level
three the formula for $J-1728$ gives the conclusion unless
$J=1728$. In that case $t$ satisfies $t^2-486t-19683=0$.
If it is rational over $\Fp$ the assertion follows. Otherwise
its norm is $-3^9$ and $3$ is a nonsquare since the discriminant
is $3\cdot324^2$. A zero of $H_1$ at $1$ has multiplicity one
and the other zeros have multiplicity two. Thus $\lfloor p/6\rfloor$
is odd and $p\equiv3\bmod4$. The norm is a square in $\Fp$,
so $t$ is a square in $\mathbb F_{p^2}$. This proves the lemma.
\end{proof}
\subsection{A three-digit perturbation calculation}
All notation in the rest of this section is local at a fixed
residual zero $r$. Write $f=\bar G_{s_*,1}$, $A(X)=f/X^2$,
$A=A(0)$ and set $\epsilon=1$ at $1$, and
$\epsilon=(1-r)^{(p^2-1)/2}$ elsewhere. Use $C$ from
Proposition~\ref{prop:taylor3} at height three. For parameter
$s_i$ at height two take $Q_i$ from the same centre formula
\eqref{eq:center13}, i.e. the reduction of the nonleading part of
the signed mean divided by $p$. Use the monic square root when the
boundary is zero. Write $Q$ for its value at $s_*$ and $q_0=Q(0)$.
The signed mean is integral over the unramified ring by symmetry.
The square of the signed difference vanishes modulo $p^2$ by
Theorem~\ref{th:A}, so the centre formula still applies. At
height one it gives $\nu_i$ as defined above.

\begin{lemma}[Variation of the centres]\label{lem:centres14}
Under \eqref{eq:three14},
\[
 Q_i=Q+z_iX^p+z_{i+1}^pX\quad(i=0,1),\qquad
 C/X=X^kQ_0+Q_1^p-\nu_1^p X^{p^2}.
\]
\end{lemma}
\begin{proof}
For a parameter $t$ write $F_{t,j}^{*}$ for the length-$p^j$
polynomial in $z$, and $a_h(t)$ for its coefficient sequence.
For $0\le l<p$ and $a\ge0$ there is an expansion
\begin{equation}\label{eq:block14}
 a_{pa+l}(t)\equiv a_a(t^\dagger)
 \big(a_l(t)+pa\,d_l+p^2a^2 e_l+p^3a^3 h_l\big)\pmod{p^4}
\end{equation}
with integral coefficients. Importantly $\bar d_l$ depends only
on $\bar t$ up to reflection. To prove this, remove the multiples
of $p$ in each complete block for each upper parameter
$u=1/2,t,1-t$. Their ratios to the multiples downstairs give the
shifted factors. The remaining unit product per block indexed
by $v$ is
\[
 B(v)=\prod_{u}
 \frac{\prod_{0\le j<p,\ p\nmid u+j}(pv+u+j)}
      {\prod_{1\le j<p}(pv+j)},
\]
counting the parameters with multiplicity.
Here $B(0)\equiv1\bmod p$. On dividing by $B(0)$, the first
three coefficients in the formal variable $pv$ vanish modulo
$p$ because the numerator and denominator unit multisets agree
modulo $p$. Thus $B(v)/B(0)\equiv1+p^2c v+p^3c'v^2\bmod p^4$.
Multiplication for $0\le v<a$ uses $\sum v=a(a-1)/2$ and
$\sum v^2=a(a-1)(2a-1)/6$. The denominators are units.
Expand $B(0)^a$ through degree three in $B(0)-1$.
The partial block is an integral series in $pa$ since every
denominator is a unit. These expansions give \eqref{eq:block14}.
Changing $t$ by a multiple of $p$ preserves $B(0)$ modulo $p^2$:
the first-order change is a multiple of the sum of the inverses
of all nonzero residues, which is zero modulo $p$. The partial
block's linear coefficient modulo $p$ depends only on $\bar t$.
This verifies the asserted independence, including reflection
by symmetry. In particular $D(z)=\sum_{l<p}\bar d_l z^l$ is common
to the first two steps and the reference signature.

Write $\theta=z\,d/dz$. Summing \eqref{eq:block14} modulo $p^2$
at $t=s_i$ gives
\[
 F_{s_i,j+1}^{*}(z)\equiv
 F_{s_i,1}^{*}(z) F_{s_{i+1},j}^{*}(z^p)
 +p\widetilde D(z)(\theta F_{s_{i+1},j}^{*})(z^p).
\]
At $j=1$ subtract the reference formula. For first-height
polynomials the difference divided by $p$ and reduced has the
form $2z_i f/X$ plus a multiple of $f$, by
\eqref{eq:center13}. At the target the corresponding expression
is $2z_{i+1}^p f^p/X^p$ plus a multiple of $f^p$, because the
quotient before coordinate change is a polynomial over $\Fp$.
The last terms cancel as the underlying reductions agree.
Divide the result by $2 f^{p+1}$, remembering the factor two
in \eqref{eq:center13}. Comparing the strictly negative powers
gives the first identity. More explicitly, the polar parts of
the differences of the first-height polynomials divided by
$p f$ are $2z_i/X$.

For $j=2,1$ cross-multiply the two congruences at $i=0$.
The terms with $p\widetilde D$ cancel since
$\theta(\bar F_{s_1,2}^{*})=
(\theta\bar F_{s_1,1}^{*})(\bar F_{s_2,1}^{*})^p$.
Thus
\[
 F_{s,3}^{*}(z)F_{s_1,1}^{*}(z^p)
 \equiv F_{s,2}^{*}(z)F_{s_1,2}^{*}(z^p)\pmod {p^2}.
\]
Use the Laurent coordinate $Y$ from Lemma~\ref{lem:overlap13},
including its even-unit argument at $1$. The three polar parts
on the right after moving $F_{s_1,1}^{*}$ to the denominator
are $Q_0/X^{p+1}$, $Q_1^p/X^{p^2+p}$ and $-\nu_1^p/X^p$.
Multiplication by $X^N$ gives the second formula.
\end{proof}

\begin{lemma}[The shifted scalar]\label{lem:values14}
With $R=b_1^2u$ and $\alpha=\overline{G_{s,3}'(0)/p^3}$,
\[
 q_0\in\Fp^\times,\qquad R=\epsilon A,\qquad L=\epsilon/A,
 \qquad \alpha=2R(\nu_0+z_2).
\]
\end{lemma}
\begin{proof}
The normalized Cartier calculation of Lemma~\ref{lem:values13}
uses only identical residual digits and gives
$\ell_j=\omega_0^{p^{j-1}-1}A^{-p^{j-1}}$.
Here $\omega_0^{p^2-1}=\epsilon$ even when $\epsilon=-1$.
Thus $L=\ell_3=\epsilon/A$. At the reference signature,
the height-two bracket at zero gives
$-q_0\ell_2=A^{-1-p}$ exactly as at the singular point in
Lemma~\ref{lem:values13}. Indeed the mean derivative is divisible
by $p$, and the other factor reduces to $\ell_2 X$.
It follows that $q_0=-\omega_0^{1-p}/A$ and
$q_0^{p+1}A^{p+1}=\epsilon$.

At a regular residue apply \cite[Theorem~6.1]{Return} with
$x=\lambda/C_a$, $y=\sigma x$ and cutoff $1$, justified by
Lemma~\ref{lem:mark14}. Its first two rows give
\[
 F_{s_*,2}^{*}(\lambda)\equiv\epsilon p^2\bmod p^5,\qquad
 (\theta F_{s_*,2}^{*})(\lambda)\equiv0\bmod p^4 .
\]
The signed half-difference at zero is divisible by $p^2$ by
the reduction $\ell_2 X$ above. The constant term of the
first congruence after division by $p^2$ is therefore
$q_0^2A^{p+1}=\epsilon$. Comparison gives $q_0^{p-1}=1$.
At $r=1$ we have $\omega_0=1$ and $A\in\Fp^\times$, giving
both equalities directly. By Lemma~\ref{lem:centres14},
$b_1=q_0^p$, so $R=q_0^{2p}A^{1+p+p^2}=\epsilon A$.
At $1$ the remaining scalar equality follows by evenness.

Assume now $r\ne1$. In the height-two formula of the preceding
proof at the reference parameter the coefficient of $X^p$ modulo
$p^2$ vanishes on the left. The first product has no contribution:
its target reduction starts at $2p$, and the first-order target
correction starts at least at $p$, by the double zero and
\eqref{eq:center13}. Thus $D(r)=0$, since the reduced target
moment has initial term $2r^p A^p X^p$. Comparing degree $p+1$
after division by $p$ gives $2A^{p+1}q_0=2r^p A^p D'(r)$, or
\[
                   D'(r)=Aq_0/r^p .
\]

Put $V=F_{s_1,2}^{*}$. At $\lambda^p$ its first three moments
have valuations at least two and its third derivative vanishes
modulo $p$. Indeed the reduction has order $2p+2$ and both
height-two factors have coefficients of degrees zero through
two divisible by $p$. More precisely, for the constant and
first derivative only, reduction after division by $p^2$
reads off the corresponding terms of $A(X)^{p+1}Q_1(X)^2$
at the conjugate centre. The square of the half-difference
has no contribution there, as it is divisible by $p^2$ and
after this division reduces to a multiple of $X^2$.
For a vanishing boundary the same calculation uses the square
root. The constant remains $\epsilon$ since $Q_1(0)=q_0$.
The first moment differs from the reference by
\[
 \overline{(\theta V)(\lambda^p)/p^2}
   =\big(2r A^{p+1}q_0 z_2^p\big)^p,
\]
using the reference congruence, Teichm\"uller conjugation and
$Q_1'(0)-Q'(0)=z_2^p$.

Finally differentiate the sum of \eqref{eq:block14} for $t=s$,
$j=2$ at $\lambda$. Differentiating a target contributes a
factor $p/\lambda$. The first-height source has value divisible
by $p^2$ by its factorization. The terms with the second and
third moments disappear modulo $p^4$ by the bounds just proved.
We obtain
\[
 \alpha=2A\nu_0\epsilon+
          D'(r)\big(2r A^{p+1}q_0 z_2^p\big)^p
       =2R(\nu_0+z_2),
\]
since $z_2\in\mathbb F_{p^2}$ and $q_0^p=q_0$.
\end{proof}

\subsection{The rank from three character coordinates}
\begin{proof}[Proof of Theorem~\ref{th:four14}]
The reduced polynomial is the $(1+p+p^2)$th power of $H_a$
by the digit formula. The degree of $H_a$ is
$\lfloor p/d_*\rfloor$ by its first vanishing numerator.
The multiplicity statement of Lemma~\ref{lem:boundary} gives
$n=N+1$ at every residue, in the indicated coordinate. If there
are no residues the assertion is immediate.

\emph{Step 1. The ramified sign.}
Use $M,\pi,U,\delta$ from \eqref{eq:implicitres}. In
$\OO_M/p$ write $\gamma=\gamma_0+\gamma_1 U^{T/2}$.
Both coefficients vanish if $m\ge2$. For $m=0,1$ only
$\gamma_m$ is nonzero and, by \eqref{coords},
\[
 \gamma_m^2=\overline{b/p^m}
 \begin{cases}
  4 & r=1,\\
  r^{p^3-2}/(1-r)&r\ne1.
 \end{cases}
\]
Indeed $\pi^{T/2}$ is a square root of $p$ and the unit part
has an unramified square root. These coefficients lie in
$\mathbb F_{p^2}$ by Lemma~\ref{lem:mark14}: the second factor
at a regular residue differs from $r(1-r)$ by a square, and
every element of $\Fp^\times$ is a square in $\mathbb F_{p^2}$.

\emph{Step 2. The reduced equation.}
By Lemma~\ref{lem:centres14} and $z_2^{p^2}=z_2$ we have
\[
 C/X=X^k Q+Q^p-\nu_*^pX^{p^2}
       +z_0X^{N-1}+z_1^p X^{p^2}+z_2X^p.
\]
Put
\[
 i=1+T/2,\qquad B=\gamma_0/(2R),\qquad
 g=Q-(B-z_2)^p X+(B-z_2-\nu_*)X^p.
\]
Since $B^{p^2}=B$ and $L=1/R$, substitution into
Proposition~\ref{prop:taylor3} gives, modulo $X^N$,
\begin{equation}\label{eq:defect14}
 d=-g^p-X^kg-z_1^p X^{p^2}
        +(\gamma_1 L/2)X^{pi}\delta^{-T/2}.
\end{equation}
In detail, the terms added to $-Q^p-X^k Q$ by the change
from $Q$ to $g$ have coefficients $B-z_2,\nu_*^p,\nu_*+z_2-B$
in degrees $p,p^2,N-1$. In the last degree we used
$\alpha/(2R)-z_0=\nu_*+z_2$ from Lemma~\ref{lem:values14}.
The nilpotent part of $\gamma$ contributes only at the
$X^p$ term before substitution, since it adds order $pT/2$.

\emph{Step 3. Character coordinates.}
By \eqref{eq:defect14}, $d_0=-q_0^p=-q_0$ and
$\delta-\delta_0$ has order at least $p$. Thus
$\delta^p-\delta_0^p$ has order at least $p^2$, so
\[
 X^{pi}\delta^{-T/2}=\delta_0^{-p}X^{pi}\delta^{T-i},\qquad
 X^{p^2}=\delta_0^{-1}X^{p^2}\delta\pmod {X^N}.
\]
Moreover $\delta_0^{p+1}=-q_0\in\Fp^\times$, so
$\delta_0\in\mathbb F_{p^2}$. Take $c^{p-1}=-1$ as in
Theorem~\ref{th:uniform13}, also in this field. Then
\[
 (cg)^p-X^k(cg)=cd+
 c z_1^p\delta_0^{-1} X^{p^2}\delta
 -\tfrac12 c\gamma_1 L\delta_0^{-p} X^{pi}\delta^{T-i}.
\]
This is a solution of \eqref{eq:triang} with possibly a linear
term on the left in the chosen polynomial $cg$. Indeed the
last two columns have only degrees divisible by $p$ below $N$,
by the derivative calculation of Theorem~\ref{th:H}. Comparing
degrees $0,k,k+2,\ldots,k+p$ fixes all other coefficients
of $cg$ as in \eqref{eq:ff}. A linear term is a multiple of
$X\delta$ modulo $X^{p+1}$, and contributes zero to the corrected
vector as in Corollary~\ref{cor:pure}. Thus its only possible
nonzero entries, indexed by the corresponding columns, are
\[
        v_0=c,\quad v_p=c z_1^p\delta_0^{-1},\quad
        v_i=-c\gamma_1 L\delta_0^{-p}/2 .
\]
The indices $p$ and $i$ are distinct because $p\ge5$.

\emph{Step 4. Simultaneous span.}
Changing $\delta_0$ to $-\delta_0$ negates both later entries,
so averaging leaves the first entry alone. When $m=1$, the
two signs at the same $\delta_0$ independently negate $v_i$.
Thus the span is the direct sum of its coordinate projections.
The first projection is $c\Fp$. Each later projection, if
nonzero, is the whole of $\mathbb F_{p^2}$: varying $\delta_0$
multiplies a nonzero value by all $(p+1)$st roots of unity, and
a primitive one does not belong to $\Fp$. This proves the rank
formula by Theorem~\ref{th:H}. Projection to the original
coordinate loses at most a quadratic extension per singular
root, hence preserves the wild part. Its tame factor follows
from Theorem~\ref{th:G}, since the tame extensions over $K_0$
of a given degree are unique.

\emph{Step 5. Rank one.}
For $s\equiv s_*$ or $1-s_*\bmod p^3$, reflecting the entire
parameter if needed, $s_1$ agrees with a reference shift modulo
$p^2$. This suffices to determine the length-$p$ polynomial
modulo $p^2$, giving $z_1=0$. At the exact signatures the
boundary is a unit by the digit formula. Whenever the rank
is one, \eqref{eq:defect14} becomes $d=-g^p-X^kg$ in every
sector. The lifting proof of Theorem~\ref{th:uniform13} applies
verbatim: $Z=\widetilde{cg}(x)/x^T$ satisfies the equation for
$w$ modulo integral elements, whose correction has $p$ simple
residual roots. Thus every sector generates $M(w)$ over $M$.
The central roots already lie in $M$ by uniqueness over the
sign field. The lifted field contains $M$ by the tame degree
and is cyclic of degree $N$. Its projection has the asserted
degree, which determines the subfield uniquely. In the full
case the sector distances give the same two breaks as before.
\end{proof}

\begin{corollary}\label{cor:all14}
Let $e\ge2$ and suppose the first $e$ shifted residues satisfy
the alternatives of \eqref{eq:three14}, with
$\lfloor p/d_*\rfloor>0$ and unit boundary at height $e$.
Then
\[
 p^{e-2}(p+1)\mid e(L_e/\Q_p),
\]
with equality at height two. In particular this applies at
every height to the four exact signatures in the nonempty case.
\end{corollary}
\begin{proof}
Every residual zero has the full consecutive list of positions
$e-1,\ldots,0$. Apply Theorem~\ref{th:F} to the first pair.
A lifted root has valuation $1/(p^{e-2}(p+1))$, forcing the
divisor in the lifted index. At a singular residue the two signs
are defined over the unramified base and opposite roots have
opposite signs, since $G$ is even and $B$ in the derivative
identity is even. Thus an automorphism fixing the projected
root cannot interchange these two lifts. This proves the same
divisibility after projection. For $e=2$ each residue gives
$n=p+1$ and index $p+1$ by Corollary~\ref{th:D}. Their tame
extensions coincide over the unramified base.
\end{proof}

\subsection{Two distinct causes of a rank increase}
Take $p=7$, $d_*=3$. The reduced polynomial is
$4(z-3)^2$ modulo seven. In the table, $m$ follows from
$s_3(1-s_3)$ by Lemma~\ref{lem:boundary}. Compute $z_1$ at the
lift $\lambda=3$ by summing
$\sum_{j=1}^6 j(a_j(s_1)-a_j(1/3))3^{j-1}$ modulo $49$ and
dividing by $7\cdot2A$ before reduction. Here $2A=1$ in
$\mathbb F_7$. The two possible sums are $0,14$ modulo $49$.
\[
\begin{array}{r|rr|rr|r}
s&s_1&s_3&z_1&m&h_3\\\hline
572 &82 &2 &0&0&1\\
474 &68 &2 &2&0&3\\
2287&327&7 &0&1&3\\
2189&313&7 &2&1&5
\end{array}
\]
Thus the same three reduced digits of the series need not give
the same field. In particular a unit boundary alone does not
force rank one. The extra information used in the table is a
single derivative at length $p$ and one boundary valuation.

\begin{proposition}[A base-field test]\label{prop:base14}
Reflect $s_1$ if necessary to arrange $s_1\equiv s_*\bmod p$
and put $u=\overline{(s_1-s_*)/p}$. In $\Fp[z]$ define
$J_*(z)=\overline{\partial_t F_{t,1}^{*}(z)|_{t=s_*}}$.
Then $\tau=0$ if and only if $H_a\mid uJ_*$. For $d_*=3$
and $p\equiv1\bmod3$, this is equivalent to $u=0$.
\end{proposition}
\begin{proof}
The length-$p$ coefficients are integral polynomials in $t$,
so $uJ_*$ is the difference from the reference divided by $p$
and reduced. In a regular coordinate it has constant term zero
and linear term $2A z_1X$ by \eqref{eq:center13}. At the
singular point its value is zero, which suffices for the simple
factor in $z$. This proves the test by the multiplicities.

For the last assertion put $p=6j+1$ and suppose $H_a\mid J_*$.
The degree of $H_a$ is $2j$ and that of $J_*$ is at most $3j$
since $(1/2)_l$ is divisible by $p$ for $3j<l<p$. Thus
$D=J_*/H_a$ has degree at most $j$ and constant term zero.
Since all the $j$ distinct roots are regular, the first-order
identity \eqref{eq:J} gives
\[
 2(1-z)\big(\theta^2D+(\theta H_a/H_a)\theta D\big)
                    -z\theta D=(1-2s_*)z .
\]
Indeed substitute $t=s_*+p$ in that identity at height one,
subtract the reference, divide by $p$ and reduce: the right-hand
sides before division are both multiples of $p^2$. On the left
the variation of the polynomial is $J_*=H_aD$ and terms
proportional to $2D$ times the original identity vanish after
reduction. Divide by $H_a^2$. Each root of $H_a$ gives a simple
pole of $\theta H_a/H_a$ with nonzero residue, so $\theta D$
vanishes at all $j$ roots. It also vanishes at zero. Its degree
forces $\theta D=0$, contrary to $1-2s_*=1/3\ne0$.
\end{proof}

\begin{corollary}\label{cor:three14}
At $p=3$, $s\equiv 1/2\bmod27$, the rank and field formulas
of Theorem~\ref{th:four14} hold with $\tau=0$.
\end{corollary}
\begin{proof}
There is just the singular residue, so each $\nu_i=0$, and
$\alpha=0$. The block calculation of Lemma~\ref{lem:centres14}
is needed only modulo $p^2$. At this precision
$B(v)\equiv B(0)$ follows from the equality of the two residue
multisets. The power $B(0)^a$ needs only its linear term, with
no division by three. All the remaining centre arguments and the
singular bracket therefore apply. In the vector calculation
$i=p$ now, but the term with $z_1$ is zero. The first coordinate
and, exactly for $m=1$, the last coordinate give respective
dimensions one and two by the same averaging argument.
\end{proof}

\subsection{Independent finite checks}
For $q=p^3$, $s=1/2$ the finite calculations below give
$h=1$ and hence the indicated indices. All residues in these
first four examples are rational.
\begin{center}
\begin{tabular}{rllr}
\toprule
$p$ & residues & $c_0^{p-1}$ on both signs & $e(L_3/\Q_p)$\\
\midrule
3 & 1 & $-1$ & 12\\
5 & 4 & $-1$ & 30\\
7 & 1, 6 & $-1$ & 56\\
11 & 1, 3, 4 & $-1$ & 132\\
13 & 3 discs, 2 nonrational & $-1$ & 182\\
17 & 4 discs, 2 nonrational & $-1$ & 306\\
19 & 5 discs, 2 nonrational & $-1$ & 380\\
23 & 6 rational discs & $-1$ & 552\\
29 & 7 discs, 4 nonrational & $-1$ & 870\\
31 & 8 discs, 2 nonrational & $-1$ & 992\\
37 & 9 discs, 8 nonrational & $-1$ & 1406\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, compute $a_i=\binom{2i}{i}^3/64^i$
modulo $p^5$ and use Horner translation through degree $4n-1$
in the chosen coordinate. The multiplicity count from
Lemma~\ref{lem:boundary} exhausts degree $(p-1)/2$ in the
first digit, counting $1$ once and the others twice. For the
coefficient $L$ we need only $\bar H$ through degree $2n-1<p^3$.
At $1$ this is $(1-X^2)^{-1}$. Elsewhere it is
$(1+X/\bar\lambda)^{-1}(1-X/(1-\bar\lambda))^{-1/2}$.
The script \texttt{rank12.py} computes the displayed powers
and checks that all later entries of every vector are zero.
For the first four primes the simple roots needed in the computation
are found in $\mathbb F_{p^{2(p-1)}}$. It also forms the full
matrix over $\Fp$ in a polynomial basis and computes its rank.

For all eleven primes the separate script \texttt{quadratic12.py}
verifies Corollary~\ref{cor:pure} with $\ell=-1$ for both signs.
It generates the coefficients by the successive ratios
$((2i-1)/(2i))^3$, retaining the powers of $p$ separately.
Each residue $r$ is checked to satisfy $r^{p^2}=r$. Write
$r=c+y$ with $c=(r+r^p)/2$ and lift $y$ by the equation
$Y^2=[y^2]$ with the least nonnegative representative on the
right, taking zero for $y=0$. Horner translation works with
pairs of integers modulo $p^5$. All reductions including the
square roots of the sign constants are computed in
$\mathbb F_{p^4}$. The coefficients $g_i$ of the trial polynomial
are $(-d_{pi})^{1/p}$ for $0\le i<p$ and $g_p=-d_{N-1}$.
The full polynomial identity is then checked. The separate script \texttt{uniform13.py} uses these shifts
to check the overlap, both normalized Cartier coefficients,
the two scalar tests and the explicit formula for $g$ in
Theorem~\ref{th:uniform13}. These checks use all $49$ discs
including $20$ nonrational and $6$ singular discs. The uniform
proof precedes the table and uses no numerical input.

\section{A finite index test at every height}\label{sec:allheights}
One can treat the remaining patterns, including $n=p^2,p^2+1$
at the third height, by a larger finite calculation. The lifting
argument is classical. We supply a height-dependent precision
bound also for the separable factor at $b=0$.

Take $R=F$ if $b\ne0$, and otherwise take the squarefree part
of $F$ normalized to have constant coefficient one. In the latter
case $s$ is an integer by the proof of Theorem~\ref{th:zeroindex},
so $R$ can be computed over $\Q$. Write
\[
 D_*=\begin{cases} d & b\ne0,\\ e-1& b=0,\end{cases}
 \qquad B_*=2D_*+1,\qquad k=\deg\bar R .
\]
\begin{theorem}\label{th:finite}
Use the unramified base of degree $k!$ over $\Q_p$.
For $1\le t\le k!$ test every monic Eisenstein polynomial
of degree $t$ modulo $p^{B_*+1}$ over this base. In its quotient
ring modulo $p^{B_*}$ ask for $k$ elements $z_j$ with
\[
 R(z_j)=0,\qquad
 v(R'(z_j))\le D_*,\qquad v(z_j-z_i)\le D_*\quad(i\ne j).
\]
Valuations are truncated at $B_*$, with the Eisenstein variable
assigned valuation $1/t$ before truncation. The least successful
$t$ equals the ramification index of the field generated by all
integral roots. This includes the empty case with $0!=1$.
\end{theorem}
\begin{proof}
By constant term factorization $R$ is integral and has exactly
$k$ integral roots. At every such root $x$, $v(R'(x))$ is the
sum of valuations of differences from the other integral roots.
For $b\ne0$ the derivative identity gives the upper bound $d$.
For $b=0$ the derivative bound on a single signed factor in
Section~\ref{sec:signs} passes to $V$ by the two-way approximation
in Section~\ref{sec:zero}, valid for every multiplicity. Hence
$v(V'(y))\le\lfloor\log_p n\rfloor\le e-1$.
In a regular disc this proves the bound. At $1$
each pair $\pm y'$ distinct from $\pm y$ contributes
$v(y-y')+v(y+y')=v(y^2-y'^2)$.
For $y\ne0$ the distance to $-y$ contributes $v(y)$ in the
lifted sum. If zero is present this compensates for its doubled
contribution after projection. For $y=0$ the sums agree directly.
Thus each projected derivative has valuation at most $D_*$.
All pairwise distances in valuation satisfy this bound too.

The splitting extension of the integral roots is Galois of
degree dividing $k!$ by the faithful action on them.
The stated unramified enlargement removes its residue extension
and preserves its index. A uniformizer of the remaining totally
ramified extension generates it, has Eisenstein minimal polynomial
and gives the full integral ring over the base. Indeed its powers
below the degree have distinct valuations modulo one, proving
generation and the integrality assertion by expansion.
Reduction of its polynomial and roots gives a successful test.
Conversely a tested polynomial lifts to an Eisenstein polynomial
over the unramified base. In the associated field, lift the
elements arbitrarily. Then $v(R(z_j))\ge B_*>2v(R'(z_j))$.
Hensel correction gives roots within valuation at least
$B_*-D_*>D_*$, so they are distinct. The field contains every
integral root, forcing the desired index to divide $t$.
\end{proof}

This is a finite criterion with factorial cost even before
the Eisenstein search. It requires the zero or nonzero status
of $b$ and its valuation when nonzero. Input given only to bounded
precision need not decide which case applies.

\section{Repeated zeros at arbitrary height}\label{sec:tower15}
Write $K_0=\Q_p^{\rm nr}$, $n(r)=(p^r-1)/(p-1)$.
For this section put $T_*=p+1$. Assume $e\ge2$, $v(b)=0$,
and fix any nonempty collection of residual zeros at which
\emph{every} digit vanishes. Neither the parameter nor the
zeros need be rational over $\Q$.
Let $E$ denote the extension of $K_0$ generated by the original
roots in these discs and put $h_e=v_p([E:K_0])$. Taking all
discs gives the global exponent when all have this property.
In particular this includes the repeated patterns of
Corollary~\ref{cor:all14} with unit boundary.

\begin{maintheorem}[Distances and successive ranks]\label{th:tower15}
Put $k=e-2-2l$ for $l\ge0$ with $k\ge0$, and $N=T_*p^k$.
In each sign, the $N$ roots of valuation $1/N$ form one
orbit. From any one such root $x$, the other roots $y$ of this
orbit have the following distribution.
\[
\begin{array}{c|c}
 Nv(y-x)&\text{number}\\\hline
 1&N-p^k\\
 1+B_t,\quad B_t=T_* n(t),\quad 1\le t\le k&
                     (p-1)p^{k-t}
\end{array}
\]
Over $M=K_0(p^{1/T_*})$ the extension $E$ has a tower of
$e-2$ elementary abelian steps. If $r_t$ denotes the joint
rank at step $t$ described below, then
\[
 [E:K_0]=T_*p^{h_e},\qquad h_e=\sum_{t=1}^{e-2}r_t,
 \qquad h_e\ge e-2 .
\]
Equality $h_e=e-2$ forces $E/K_0$ to be cyclic.
For $s=1/2$ and $p=3$, the global exponents satisfy
\[
 h_4=2,\quad h_5=3,\quad h_6\ge5,\quad h_7\ge6 .
\]
\end{maintheorem}
These preliminary bounds use the finite calculations below.
For exact values at six, seven and eight see
Corollaries~\ref{cor:67exact16} and~\ref{cor:eight16}.
The successive ranks take intersections into account over changing
base fields. They need not be ranks over the initial residue field
of a single matrix at height three.

\subsection{A normalized quotient}
Fix a sign $P$. Its coefficients are unramified by the unit
boundary. Theorem~\ref{th:F} gives precisely the indicated
groups of roots and possibly one further root, fixed over $K_0$.
The valuation denominator forces the degree of $x$ to be at
least $N$, so its orbit exhausts its group. For $k=0$ the
degree is tame and the distances follow by taking the $N$ distinct
residue ratios of conjugate uniformizers in the tame extension.
We give the wild calculation for $k\ge1$.

Write $a=1/N$, $i=2l+1$, $u=n(k+1)$ and $w=n(k+2)$.
Use the division of Theorem~\ref{th:continued}, changing $A_1$
to $P$ and $B_1$ as indicated there. For the substitution
$X=x(1+Y)$ one has, for an unramified unit $c$,
\begin{equation}\label{eq:den15}
 A_2(X)=p^l c x^u(1+Y)^u(1+D(Y)),
 \qquad \inf_j v([Y^j]D)>1/2 .
\end{equation}
Indeed $A_{i+1}$ reduces to $cX^u$ and
$1-au>1/2$ since $au<p/(p^2-1)$. At the crossing of
Theorem~\ref{th:F} the consecutive weight differences are
$p/T_*$ at odd indices up to $i$ and $1/T_*$ at even indices
before $i$. In each earlier division at even $h$,
$B_h A_{h+1}$ has excess weight at least $p/T_*$
over $pA_{h+2}$, since $w_a(B_h)\ge1$.
Substitution takes weight bounds to coefficientwise bounds.
Iterating over these even indices gives \eqref{eq:den15}.

At the crossing in division $i$ the initial terms have degrees
$w$ and $n(k)$ with nonzero coefficients, by the monomial
reductions. The preceding odd divisions preserve both after
multiplication by $p^l$, as their other terms have strictly
higher weight. Thus $P(X)/(p^l x^w)$ is integral in $Y$
and reduces, since $P(x)=0$, to a nonzero multiple of
\[
 (1+Y)^{n(k)}((1+Y)^N-1).
\]
Consequently $R(Y)=c x^{u-w}P(X)/A_2(X)$ is integral,
$R(0)=0$, and its first unit coefficient is at $p^k$.

By the bracket in Section~\ref{sec:continued},
$[P,A_2]=p^{e-1}V$, where $V$ is unramified integral and
$\bar V\equiv\bar H/\bar U\bmod X^{2n(e)}$. Hence
\[
 R'(Y)=\frac{p^{k+1}x^{1-u-w}}c
       (1+Y)^{-2u}V(x(1+Y))(1+D(Y))^{-2}.
\]
The leading scalar has valuation
$C=k+1-(u+w-1)a=k-\sum_{h=1}^k p^{-h}$.

\subsection{The two coefficients at each extraction}
For $1\le j<k$ set $b_j=2n(j)-1$.
We need both a vanishing and a nonvanishing.
\[
 [X^{b_j}]\bar V=0,\qquad
 [X^{b_j+p^j}]\bar V\ne0.
\]
Both degrees are below $2n(e)$. Apply the extraction of
Section~\ref{sec:continued} $j$ times to
$X^{-2n(e)}\bar H\,dX/\bar U$. Up to units the resulting
differential is $\omega$ divided by the remaining shifted
digit product, with pole order precisely $2n(e-j)$.
Since $n(e)=n(j)+p^j n(e-j)$, the two original degrees
after subtracting $2n(e)$ correspond to degrees
$-2n(e-j)-1$ and $-2n(e-j)$ respectively. This proves both
claims, including at the singular centre.

Set $\beta_j=T_*n(j)$ for $0\le j\le k$. For $1\le d<p^k$
let $j=v_p(d)$. We claim
\[
 v([Y^d]R)\ge C-j+a\beta_j,
 \qquad\text{with equality if }d=p^j.
\]
In the derivative, a term of degree $h$ of $V$ contributes
a factor $x^h\binom{h-2u}{d-1}$ before the error in
\eqref{eq:den15}. For $j>0$ this binomial coefficient vanishes
modulo $p$ unless $h\equiv 2n(j)-1\bmod p^j$.
Indeed the bottom $j$ digits of $d-1$ are all $p-1$, and
the lower digits of an integral exponent govern these
coefficients by factoring off a power of $(1+Y)^{p^j}$
in characteristic $p$. The first representative
$0\le b_j<p^j$ gives zero by extraction. The next is
$b_j+p^j=\beta_j$ and its binomial coefficient is one
modulo $p$ for $d=p^j$. When $j=0$ the constant term of
$V$ is a unit. Since $a\beta_j<1/2$ in the range considered,
neither the error nor a term divisible by $p$ interferes.
Division by $d$ proves the claim.

At $j=k$ the displayed ordinate is zero, as already proved.
These ordinates decrease, and joining them at $d=p^j$ gives
the increasing negative slopes
\[
 -\frac{1-p^{j-k}}{(p-1)p^j}\qquad(0\le j<k).
\]
Every intermediate point lies above its segment since
$v_p(d)\le j$ strictly between $p^j$ and $p^{j+1}$.
Integral coefficients beyond $p^k$ add no negative slopes.
The denominator after normalization is a unit with unit constant
term, so multiplication by it leaves every strictly positive
weight unchanged. Applying the weight argument of
Theorem~\ref{th:F} to the numerator proves the table, since
$Y=(y-x)/x$ and $t=k-j$.

\subsection{Construction of the successive ranks}
At the singular residue $x$ and $-x$ have opposite signs
by evenness. An automorphism over $K_0$ preserving $x^2$
must preserve the sign, so the lifted and projected fields
agree. Put $\pi=p^{1/T_*}$. Each root field contains $\pi$
by taking a $T_*$th root of the unit $p/x^N$ by Hensel lifting.
On a fixed orbit equality of $\overline{x^{p^k}/\pi}$ is
equivalent to $Nv(y-x)>1$. These $T_*$ sectors are fixed
as sets over $M$.

Starting with $E_0=M$, at step $t$ split each remaining
cluster of every orbit with $k\ge t$ into classes under
$Nv(y-y')>1+B_t$. The table gives $p$ classes each of
size $p^{k-t}$. Take $E_t$ to be the field generated over
$E_{t-1}$ by the coefficients of all monic class polynomials.
For a fixed parent cluster choose $x$ in it. Its classes
have distinct coordinates
$\overline{(y-x)/x^{1+B_t}}$. Each automorphism fixing
$E_{t-1}$ fixes the parent and acts on these coordinates
by translation, since $\overline{\sigma(x)/x}=1$ and it
acts trivially on residues. The translations form a finite
additive group acting freely on a set of size $p$, hence
of order at most $p$. Recording them simultaneously gives a map
whose kernel fixes precisely all the class polynomials.
Its image has $\Fp$-dimension $r_t$. The outer sector is
transitive over $M$ by the degree calculation. Its stabilizer
of any parent cluster acts transitively on the children.
This transitivity concerns one stabilizer at a time. Joint ranks
are taken after fixing all classes at the preceding step.

Equivalently one can calculate each rank by adjoining $\zeta_p$
to the current base, a degree prime to $p$ which preserves
the step degree. For each parent with nontrivial action, choose
a linear combination of the coefficients of a child polynomial
separating its conjugates. Such combinations exist because the
base is infinite. Its field over the enlarged base is cyclic
of degree $p$ by the free action. For a generator $\sigma$
and an element $a$ of that field form
$\sum_{j=0}^{p-1}\zeta_p^{-j}\sigma^j(a)$.
Choose $a$ from a basis so the sum is nonzero, possible by
linear independence of field embeddings. The sum has eigenvalue
$\zeta_p$ and generates the field. Its $p$th power belongs to
the enlarged base. The dimension of the joint span of these
classes modulo $p$th powers gives $r_t$ by Kummer theory
\cite{Kummer}. The construction ends at individual roots.
This proves the degree and sum formulas. The outer degree gives the lower bound.

\subsection{Rigidity in the equality case}
Assume $h_e=k=e-2>0$. Then $E=K_0(x)$ for any outer
root, so this is a Galois extension with uniformizer $x$.
All the arguments with finite local fields below are made over
a sufficiently large finite unramified $B/\Q_p$ in $K_0$.
Indeed the minimal polynomial, expressions for all conjugates
in the power basis, and the tame roots of unity descend to
such a field. The valuation of $x$ forces the same degree and
total ramification. Write $L=B(x)$ and $G_*=\operatorname{Gal}(L/B)$.

Its wild subgroup $P_*$ has order $p^k$ and the complement
has order $T_*$. For the latter take a lift of a generator
of the tame quotient and raise it to the $p$-part of its order.
In the filtration by $Nv(\sigma x-x)\ge1+b$, positive
jumps occur exactly at $b=B_t$, each with quotient of order $p$.
The complement acts trivially on each such quotient.
Indeed its conjugation scales the coordinate
$\overline{(\sigma x-x)/x^{1+b}}$ by a $b$th power of
a $T_*$th root of unity, hence by one. To check the scaling,
expand $\tau^{-1}x$ in the power basis. Its linear coefficient
reduces to $\overline{x/\tau x}$, and higher terms in
$\sigma(\tau^{-1}x)-\tau^{-1}x$ have strictly larger valuation.
Applying $\tau$ gives the factor $\overline{\tau x/x}^{\,b}$.
An automorphism of prime-to-$p$ order acting trivially on
all these quotients is trivial on $P_*$. Induct upwards from
the last subgroup. If it fixes the next subgroup pointwise
and sends $g$ to $gh$ with $h$ in that subgroup, its order
annihilates $h$. Thus $G_*$ is a direct product.

We give an elementary argument for cyclicity. Let $H_*$ be
a subgroup of index $p$ in $P_*$ and $H$ its product with the
complement. The subfield $D=L^H$ is cyclic of degree $p$
over $B$ since maximal subgroups of finite $p$-groups are
normal of index $p$. Write $d(A/C)$ for the exponent of
the different in $A$. We use
\[
 |H|d(D/B)=d(L/B)-d(L/D)
          =\sum_{\sigma\notin H}Nv(\sigma x-x).
\]
Indeed a uniformizer generates the integer ring in these
totally ramified extensions, by the distinct fractional
valuations of its power basis. For its minimal polynomial $f$
the trace dual is $f'(x)^{-1}\OO_L$ by the coefficient
identity of Lemma~\ref{lem:trace} and the antidiagonal unit
pairing on powers. Composing dual bases proves transitivity
and factoring the derivative gives the sum. The same reasoning
applies with a uniformizer of $D$.
An Eisenstein polynomial of degree $p$ has derivative of
valuation at most $2p-1$ in $D$ by its leading term and
distinct valuations modulo $p$. Also $d(D/B)$ is a multiple
of $p-1$ since all nonidentity automorphisms generate the
same group and have the same displacement. Thus
$d(D/B)\le2(p-1)$.

In the sum, the $(p-1)p^{k-1}$ wild elements outside $H$
contribute at least $1+T_*$ each, the others one each.
This already attains $2(p-1)|H|$. Hence $H_*$ contains
the subgroup with displacement strictly above $1+T_*$,
of index $p$ in $P_*$. There is only one maximal subgroup.
Any element outside it generates $P_*$, proving cyclicity.
The tame case $k=0$ is immediate. In particular equality forces
each of the $e-2$ elementary steps to have rank one since
a cyclic group has elementary quotients of rank at most one.

The break calculation also has a useful upper-numbering form,
observed by V.~Men\dj{}u\v{s}i\'c. Put $B_0=0$. Between the lower
breaks $B_{t-1}$ and $B_t$, the interval length is $T_*p^{t-1}$
and the index of the ramification group in inertia on its
interior is also $T_*p^{t-1}$. Integrating the reciprocal index
therefore gives upper breaks $1,\ldots,k$ for the wild layers
in the equality case. This records all successive jumps without
assuming that the displayed lower bound is always attained.

\subsection{A norm test for rigidity}
Now take $p=3$, $s=1/2$. The only residue is $1$,
since the first reduction is $1-z$, and the signs are
defined over $\Q_3$ since $4b\equiv1\bmod3$.
On a signed orbit of size $N=4\cdot3^k$ write
$S_i=\sum_y y^i\in\Z_3$. For $m\ge1$ set
\[
 A_m(Z)=\sum_{j\ge0}3^{-j}S_{m3^j} Z^j.
\]
These coefficients are always integral. In fact the following
estimate also applies to each of the actual inertia orbits of
Corollary~\ref{cor:strings15}, even if the signs are ramified.

\emph{Mixed trace estimate.}
Take any odd $p$, $T_*=p+1$, $N=T_*p^k$ and an orbit with
the displacement table of Theorem~\ref{th:tower15}. Work over
a finite unramified $B$ on which this is one orbit, and write
$L=B(x)$ for the field of a root of valuation $1/N$. By summing
the displacements, the different exponent is
$\delta=N-1+kN-T_*n(k)$. For $m\ge1$, $j\ge0$ and
$c\in\OO_L$ the trace dual gives
\[
 v\left(p^{-j}\operatorname{Tr}_{L/B}(c x^{mp^j})\right)
 \ge \left\lfloor\frac{\delta+mp^j}{N}\right\rfloor-j\ge0.
\]
Indeed the first bound follows by dividing $cx^{mp^j}$ by
$p^{\lfloor(\delta+mp^j)/N\rfloor}$, which puts it in the inverse
different. For the second, $\delta/N=k+1-1/(p-1)+2p^{-k}/(p^2-1)$.
This suffices for $j\le k$. For $j=k+1$ use
$p/(p+1)>1/(p-1)$. Thereafter $mp^{j-k}/(p+1)-(j-k)$ increases.
Thus the assertion includes the full series $A_m$ above. Its tail
converges at every integral argument. We now return to $p=3$.

Suppose the outer orbit gives equality, so $L/B$ is cyclic
as above. Local reciprocity \cite[Section~4.1]{CFT15}
gives a surjective character $B^\times\to\Z/3^k\Z$ killing
norms from $L$. Its restriction to units remains surjective
because the norm of a uniformizer has valuation one.
On principal units it has the form
\[
 u\longmapsto
 \operatorname{Tr}_{B/\Q_3}(c\log u)/3\bmod 3^k
\]
for some unit $c\in\OO_B$. Indeed the residue unit group has
order prime to three, logarithm identifies $1+3\OO_B$ with
$3\OO_B$ by its inverse exponential, and the trace pairing
is unimodular by reduction to finite fields.

Let $\phi$ be the arithmetic Frobenius of $B$. For a
Teichm\"uller representative $a$ in $B$ take the norm of
$\mathcal E(ax^m)$, where
\[
 \mathcal E(Z)=\exp\Big(\sum_{j\ge0} Z^{3^j}/3^j\Big)
   =\prod_{3\nmid d,\ d\ge1}(1-Z^d)^{-\mu(d)/d}.
\]
Formal logarithms prove the product by summing the M\"obius
function over divisors prime to three. The product proves
integrality, so evaluation and the logarithm identity are
valid throughout the open disc by convergent series.
Taking logarithms of the norm gives
$\sum_j \phi^j(a) S_{m3^j}/3^j$. Moving Frobenius across
the trace and varying $a$ over a spanning set gives
\begin{equation}\label{eq:norm15}
 A_m(\phi^{-1})c\equiv0\bmod 3^{k+1}.
\end{equation}

\subsection{Two obstructions from even powers}
Here are the coefficients of $A_m$ in increasing order,
modulo $3^{k+1}$, for $k=e-2$. The rows are independently
reproducible from the projected polynomial as specified below.
\[
\begin{array}{cc|rrrrrrrrr}
e&m&0&1&2&3&4&5&6&7&8\\\hline
6&2&81&189&225&129&147&54&0&0&0\\
6&4&81&108&36&66&174&117&0&0&0\\
7&2&243&567&675&468&615&633&54&243&0\\
7&4&243&324&108&36&552&660&117&0&0
\end{array}
\]
Terms with $j\ge e+2$ vanish at this precision by
$m3^j/N-j\ge k+1$. At either height $A_4(-1)=0$
modulo $3^{k+1}$ and $A_4(Z)/3$ reduces to
$Z^{k-1}(Z+1)$ modulo three. Dividing by $Z+1$ modulo
$3^k$ therefore leaves a quotient invertible at $\phi^{-1}$
since it reduces to a power of an automorphism. Equation
\eqref{eq:norm15} gives $\phi^{-1}c\equiv-c\bmod 3^k$.
Every coefficient of $A_2$ is divisible by three, so its
equation now forces $A_2(-1)c\equiv0\bmod3^{k+1}$.
The respective values are $81$ and $405$, a contradiction
in each case.

\subsection{A sufficient condition and two exact heights}
Conversely take $B/\Q_3$ unramified quadratic and choose
a unit $c$ with $\phi c=-c$ by taking the difference of
conjugates with distinct residues. Use the character above
on principal units, extended trivially on residue units.
For a signed orbit of size $N$ with $k>0$ it suffices to
test
\begin{equation}\label{eq:suf15}
 A_m(-1)\equiv0\bmod3^{k+1}\qquad(1\le m<N,\ 3\nmid m).
\end{equation}
We explain why this ensures that $B(x)$ contains the cyclic
degree-$3^k$ extension given by the character, up to an
unramified twist.

First the logarithms of norms of $1+x^N\OO_{B(x)}$ lie in
$3^{k+1}\OO_B$. In fact the logarithm before taking the
trace lies in $3\OO_{B(x)}$. The different exponent is at least
$kN$ by the distance table, since it is
\[
 N-1+\sum_{t=1}^k (p-1)p^{k-t} B_t
 =N-1+kN-T_* n(k)\ge kN .
\]
The trace dual calculation above therefore gives the claim.
Modulo $1+x^N\OO_{B(x)}$ the principal units are generated
by the tested Artin--Hasse units. In degree $m$ prime to
three their first coefficients cover the residue field, and
cubing takes a term of degree $i$ to its cubed coefficient
in degree $3i<N$ since $v(3)=1$. Successively cancelling
the lowest terms proves generation. Condition
\eqref{eq:suf15} now kills the character on all unit norms
by the previous logarithm calculation, valid also for a
non-Galois root field.

Extend the character to $B^\times$ by killing the norm of
$x$, which has valuation one. All norms are now in its kernel.
By local class field theory the cyclic extension cut out by
this character is contained in $B(x)$. Indeed functoriality
identifies the restricted character with composition with
the norm, and reciprocity has dense image. Two extensions
of the same unit character differ by an unramified character,
so they give the same cyclic field over $K_0$.
That field together with $M$ accounts for the entire degree
$N$. The characters for smaller $k$ are reductions of the
same unit character. Thus if all the orbits pass, the field
of the largest orbit suffices. Tame orbits and the remaining
singletons add nothing.
At $e=4$ both signs pass all $24$ tests at $k=2$.
At $e=5$ both signs pass $72$ tests at $k=3$ and $8$
at $k=1$. This proves the two exact assertions subject
to the finite computations detailed next.

\subsection{Verification of the finite calculations}
We give the precision argument to make the small certificates
independent of any decisions made during factor lifting.
For the two obstructions, \texttt{even15.py} uses only integer
arithmetic. Form
\[
 [Z^j]F(1-Z)=(-1)^j\sum_{i=j}^{3^e-1}
 \binom{2i}i^3 64^{-i}\binom ij\pmod{3^{18}} .
\]
Extract its monic factor reducing to $Z^{n(e)}$ by successive
division. The complementary quotient has unit constant
coefficient. This verifies the factor uniquely at that precision
by coprimality modulo three. The projected roots from either
sign are precisely $x^2$, once each. Write the extracted
factor as $J K$ for the outer and remaining projected roots,
of degrees $N$ and $d=n(e)-N<N/8$. The script checks a monic
factorization modulo $3^{18}$ with $K\equiv Z^d\bmod3$.
This determines both factors modulo $3^{16}$. Indeed reduce
the true outer polynomial modulo the computed $K$.
Its coefficients of index $i<N/2$ are divisible by nine
by the root valuation $2/N$, with its constant of valuation
exactly two. Higher powers of $Z$ are divisible by $3^4$
in the quotient because $Z^d\in3\OO$ there. Thus the
true outer polynomial reduces to nine times a unit, as is
seen after division by nine modulo $(3,Z)$. The true inner
polynomial must reduce to zero modulo $3^{16}$ in this
quotient, hence coincides with $K$ to that precision.
Monic division recovers $J$ to the same precision.

Put $J^*(Y)=Y^NJ(1/Y)$. The recurrence
\[
 \sum_{i\ge1} S_{2i}Y^i=-Y(J^*)'/J^*
\]
gives the table by ordinary coefficient division. The largest
loss from $3^j$ is eight digits, leaving at least eight,
where at most six are required.

For the positive certificates \texttt{norm15.py} uses the
lifted variable and computes both signs. Put $B_0=3e+8$,
$L_0=B_0+e$. Compute modulo $3^{L_0}$ by the coefficient
ratio, keeping powers of three separately. Extract $W$
by coprime lifting as above and compute $V=H/U\bmod W$
by unit inversion and the square root with constant residue
one. The signed reciprocal polynomial $P^*$ is reconstructed
from the expansion at infinity of
\[
 \frac{P'}P=\frac{W'\pm\eta V}{2W}.
\]
Indeed the residues are one on that sign and zero on the other,
and both sides vanish at infinity. Newton sums give the
coefficients successively. The script checks the logarithmic
derivative of each reconstructed reciprocal through degree
$n(e)$ after multiplication by $Y$, at full working precision.
Consequently the ratio with the true reciprocal has derivative
zero through degree $n(e)-1$ at that precision. Integration
loses at most $\lfloor\log_3 n(e)\rfloor<e$ digits and its
constant term is one. This certifies the signed coefficients
modulo $3^{B_0}$.

For each signed outer orbit monic division and the product check
now lose at most one digit, by the preceding argument with
root valuation $1/N$ and constant valuation one. Repeat on
the remaining signed factor, lowering the height index by two.
At each step the script checks the product at the incoming
precision and that the remaining polynomial is distinguished.
For the power sums use the same reciprocal recurrence without
doubling the index. If $D$ is the truncation bound and
$3^a$ the first power at least $D$, the program checks
$\lfloor D/N\rfloor-a\ge k+1$ and at least $k+1+a$
digits before division. For $m3^j\ge D$ with $j\le a$
this suffices by the root valuation, and for $j>a$ the bound
$3^j/N-j$ increases from $j=a$. Thus every congruence in
\eqref{eq:suf15} is decided at the stated precision.
This completes the proof of Theorem~\ref{th:tower15}.

\subsection{Shorter strings and ramified signs}
\begin{corollary}[Arbitrary boundary]\label{cor:strings15}
Allow any boundary, including zero. At each chosen zero assume
that the set of vanishing positions is $\{0,\ldots,f-1\}$,
where $1\le f\le e$ may depend on the zero. Let $f_*$ be the
largest such length and assume $f_*\ge2$. Write $E_X^*$ for
the joint lifted field over $K_0$.
The distance table holds within each sign with $e$ replaced
by $f$, using the separable square root when $b=0$.
The lifted index is $T_*p^{h_e}$, with the same simultaneous
rank construction through step $f_*-2$, and $h_e\ge f_*-2$.
Equality forces the lifted field to be cyclic.
Projection leaves $h_e$ unchanged. If any regular zero has
$f\ge2$, it leaves the whole index unchanged. With only
the singular zero, the index is halved exactly when
\[
 b=0\quad\text{or}\quad
 b\ne0,\quad v(b)\ \text{odd},\quad T_*/2\ \text{odd}.
\]
If there are additional regular zeros of length one, this
halving still occurs provided their lifted fields are trivial
over $K_0$ and otherwise does not occur.
\end{corollary}
\begin{proof}
First take $b\ne0$. For each zero with $f\ge2$ the bracket
has scalar $p^{f-1}$ and $n=n(f)$. The signed modification
has valuation $e-f+1+v(b)/2\ge1$. Thus the two initial terms
at every crossing are unchanged, including when the signs
are ramified. The denominator and bracket remainder are
unramified as before. In the extraction argument the digits
above $f-1$ contribute units, so the resulting pole order is
$2n(f-j)$, exactly as required. This proves the distance
calculation with $f$ in place of $e$, without using transitivity.
For $k=0$ the normalized numerator calculation still applies
and its first unit coefficient at $Y=0$ after the constant
is in degree one. This gives the tame row directly.
At $b=0$ use the simultaneous two-way approximation in the
proof of Theorem~\ref{th:zeroindex}, which preserves all
nonzero differences within a sign.

All signs are defined over $M$ because the quadratic extension,
if needed, is contained there. Singletons are fixed over $M$.
The sector counts and translation argument therefore hold
as stated over $M$. A root with denominator $N$ still contains
$M$, and its degree over $M$ is precisely $p^k$ by its
valuation and the sector size. Its $K_0$-conjugates in other
sectors have displacement one in the scaled valuation since
their labels change with $\pi$. Its conjugates over $M$ fill
its own sector. Consequently the full displacement table for
this root field is unchanged even if some conjugates change
sign, and the rigidity proof applies.

The kernel of projection embeds into a product of groups of
order two by the choices of signs above the singular residue.
Its intersection with the wild group is trivial, so it
injects into the cyclic tame quotient and has order at most
two. Every regular zero with $f\ge2$ already supplies $M$.
A regular singleton contributes at most the quadratic sign
field, which is nontrivial precisely for odd boundary valuation.
In that case a possible halving at the singular zero requires
$T_*/2$ odd, so the tame involution acts nontrivially on the
quadratic field.

It remains to check the singular involution. A lift $\iota$
of order two of the tame involution exists by removing the
odd part of the order of any lift of that involution.
If such an involution fixes the projections, it negates
each root in a sector since it negates $\pi$ and $p^k$ is
odd. For nonzero boundary this forces $\iota(\eta)=-\eta$
by evenness of $G,H$, equivalent to the stated two parity
conditions. Conversely, in those cases or at zero boundary,
$y\mapsto-\iota(y)$ preserves every sign and sector.
Starting at each sector it acts on the child coordinates
by translations. Indeed $\overline{-\iota(x)/x}=1$ and
$1+B_t$ is odd, so simultaneous negation preserves the
coordinate of a difference relative to the transformed
base point. Translation by an element of order dividing two
is trivial in odd characteristic. Induction through all
children fixes each root under this map. Any singleton is
fixed as well by uniqueness in its sign. Hence $\iota$ fixes
all projections, proving sufficiency.
\end{proof}

\subsection{One simultaneous norm criterion for the minimum}
The argument with norms gives an equivalence for all odd primes.
If a sign is ramified the relevant power sums must use actual
inertia orbits, which may contain roots of both signs. We first
specify the finite base on which to compute them.

Assume the hypotheses of Corollary~\ref{cor:strings15} and
$f_*\ge3$. Fix one finite unramified extension $K/\Q_p$
containing the chosen centres and use the lifted coordinates
of \eqref{coords}. Take $B_0/K$ unramified quadratic. Write
\[
 h_*=f_*-2,\qquad N_*=T_*p^{h_*},\qquad
 [B:B_0]=N_*\varphi(N_*),
\]
where $B/B_0$ is unramified and $\varphi$ is Euler's totient.
Write $\sigma$ for arithmetic Frobenius of $B/\Q_p$.
For each disc use the distinct roots of $W$, hence those of
its separable square root at zero boundary.

For each $k=f-2-2l\ge0$ as before, set $N=T_*p^k$.
The $K_0$-orbit of any root $x$ with $v(x)=1/N$ has size
$N$ by the proof of Corollary~\ref{cor:strings15}.
There are at most $2N$ such roots in this disc, hence at
most two orbits. The absolute Galois group of $K$ permutes
these orbits because inertia is normal and the centre is
fixed. Its permutation action factors through the unramified
quotient. Thus $B_0$ fixes each orbit as a set. Each orbit
polynomial is irreducible over $B_0$, since it remains
irreducible over $K_0$, and is Eisenstein by the root valuations
and its degree. Consequently these orbits can be taken from
the irreducible factors over $B_0$. The at most two remaining
roots in a disc have orbits of size one or two, again fixed
as sets over $B_0$. Over $K_0$ their fields are contained
in $M$ by Corollary~\ref{cor:strings15}.

\begin{proposition}[A simultaneous character]\label{prop:normgeneral15}
For each of the above orbits $\mathcal C$ of size
$N=T_*p^k$ with $k>0$, write $S_i(\mathcal C)=\sum_{x\in\mathcal C}x^i$.
Then $h_e=h_*$ if and only if there is a single unit
$c\in\OO_B^\times$ such that for every such $\mathcal C$ and
every $1\le m<N$ with $p\nmid m$ one has
\begin{equation}\label{eq:simult15}
 \sum_{j\ge0}\frac{\sigma^{-j}\big(c S_{mp^j}(\mathcal C)\big)}
                       {p^j}
           \in p^{k+1}\OO_B .
\end{equation}
For the indicated finite base these conditions need only
finitely many power sums to finite precision.
\end{proposition}

\begin{proof}
\emph{The base in the equality case.}
Let $L_0/B_0$ be the joint lifted splitting field. If $h_e=h_*$,
its inertia group $I$ is cyclic of order $N_*$ by
Corollary~\ref{cor:strings15}, since base change to $K_0$
identifies the resulting Galois group with $I$.
Conjugation by any $g\in\operatorname{Gal}(L_0/B_0)$ acts
on $I$ through its automorphism group, of order $\varphi(N_*)$.
Hence $g^{\varphi(N_*)}$ centralizes $I$ and preserves every
orbit. On an orbit of size $d$ a generator of $I$ acts as
a full cycle. A permutation commuting with that cycle is
a power of it, since the image of one point determines
the permutation. As $d\mid N_*$, raising once more to $N_*$
fixes the orbit pointwise. This includes the remaining roots.
The action on all roots is faithful, so
$g^{N_*\varphi(N_*)}=1$. The unramified quotient is cyclic,
and its order therefore divides $[B:B_0]$.
It follows that $B$ contains the maximal unramified subfield
of $L_0/B_0$. The compositum $L_0B/B$ is totally ramified
cyclic of degree $N_*$, and $B(x)$ for $x\in\mathcal C$
is its unique subfield of degree $N$ over $B$.

\emph{Unit characters.}
For a unit $c$ and $1\le k\le h_*$ use on principal units
the character
\[
 \chi_k(u)=\frac1p\operatorname{Tr}_{B/\Q_p}(c\log u)
                    \bmod p^k ,
\]
extended trivially on Teichm\"uller units. These are compatible
and surjective because $B$ is unramified, $p$ is odd and
the trace pairing is perfect. Conversely every surjective
unit character to $\Z/p^{h_*}\Z$ is obtained in this way,
by identifying the principal units with $p\OO_B$ by logarithm.
In the equality case local reciprocity
\cite[Section~4.1]{CFT15} supplies such a character by taking
the quotient of order $p^{h_*}$ of the cyclic extension just
constructed. The restriction to units is surjective since
the extension is totally ramified. The reduction modulo $p^k$
kills norms from $B(x)$ since its degree-$p^k$ subfield is
the one cut out by this reduction.

For either direction fix $x\in\mathcal C$. The field $B(x)/B$
is totally ramified of degree $N$, even without equality,
by its Eisenstein polynomial. For a Teichm\"uller lift $a$
use $\mathcal E_p(ax^m)$, with $\mathcal E_p$ defined by
the product in the norm test above with $p$ in place of three.
Its logarithmic norm is
\[
 \sum_{j\ge0}\sigma^j(a)S_{mp^j}(\mathcal C)/p^j .
\]
Applying $\chi_k$ to the norm and moving Frobenius across
the trace pairs $a$ with the entire left side of
\eqref{eq:simult15}, divided by $p$. The Teichm\"uller
lifts span $\OO_B$ over $\Z_p$ since they span after
reduction. Perfectness of the trace pairing therefore gives
exactly \eqref{eq:simult15} as the condition for vanishing
on all these norms. This proves necessity.

\emph{Recovering all root fields.}
Assume the congruences. Modulo $1+x^N\OO_{B(x)}$, the tested
units generate the principal units. Indeed the first nonconstant
coefficient of $\mathcal E_p(Z)$ is one, and a leading term
of degree $i$ with $pi<N$ goes to degree $pi$ under the
$p$th power, with coefficient raised to $p$ in the residue
field. All intermediate binomial terms have valuation at
least one. This generates each graded quotient by perfectness
of the residue field. The different exponent, computed from
the displacements of the conjugates in
Corollary~\ref{cor:strings15}, is
\[
 N-1+\sum_{t=1}^{k}(p-1)p^{k-t} B_t
   = N-1+kN-T_*n(k)\ge kN .
\]
Thus $\operatorname{Tr}_{B(x)/B}(\OO_{B(x)})\subset p^k\OO_B$
by the trace dual. Logarithms of $1+x^N\OO_{B(x)}$ lie in
$p\OO_{B(x)}$, so their norms are killed by $\chi_k$ as well.
The residue units have prime-to-$p$ order. We conclude that
$\chi_k$ kills all unit norms.

Extend $\chi_k$ to $B^\times$ by killing the norm of $x$,
a uniformizer of $B$. This kills the whole norm group.
Local reciprocity and norm limitation
\cite[Theorems~4.1.2 and~4.1.7]{CFT15} place the corresponding
cyclic field of degree $p^k$ inside $B(x)$, including when
the latter is not Galois. Two extensions of $\chi_k$ differ
by an unramified character, so after adjoining $K_0$ the
cyclic field depends only on $\chi_k$. Call it $C_k/K_0$.
The reductions of $\chi_{h_*}$ show that these fields are
nested, simultaneously for all the orbits. Since $K_0(x)$
also contains $M$, the coprime degrees give
$K_0(x)=M C_k$ by equality of degrees. The tame orbits and
the remaining roots already lie in $M$. There is an orbit
at $k=h_*$, so $E_X^*=M C_{h_*}$ as desired.

\emph{Finiteness.}
The mixed trace estimate gives an explicit cutoff even when
some signs are ramified. Let $t$ be the least nonnegative integer
with $mp^t\ge(p+1)(2k+4)$ and set $J=k+t$. Then $t\le k+3$,
since $p^{k+3}/(p+1)\ge3^{k+3}/4\ge2k+4$ by induction.
At $j=J$ the valuation bound for a summand is at least
$2k+4-t\ge k+1$, and it increases thereafter by the defining
inequality for $t$. Thus one can stop before $J$. Multiplying the truncated congruence
by $p^{J-1}$ for $J\ge1$ gives an additive congruence modulo
$p^{k+J}$. Thus the sums and $c$ modulo that power suffice.
Take the maximum precision over the finite list and impose
$c\not\equiv0\bmod p$. This proves finiteness without asserting
that the prescribed unramified degree is small.
\end{proof}

\section{From a failed norm test to the exact wild exponent}\label{sec:span16}
The simultaneous test in Proposition~\ref{prop:normgeneral15}
detects the smallest possible degree. The same power sums can
determine the full degree when the test fails. The idea is to
retain a common intermediate field, transfer the error in the
norm equations to a short quotient of its units, and count the
conjugates of the corrected character. We first give a version
independent of truncations.

\subsection{A character formula at arbitrary height}
For a local field $D$ use $w_D$ for its integer valuation,
$U_D^j=1+\mathfrak m_D^j$ for $j\ge1$, and write $N_{D/F}$
for a field norm. On an algebraic closure, $w_D$ still has
$w_D(D^\times)=\Z$. A character on principal units of $p$-power
order is extended by zero on residue units. We identify additive
characters modulo $q$ with characters into $\Q/\Z$ by division
by $q$ when comparing different moduli.

\begin{maintheorem}[Correction on a finite quotient of units]\label{th:correction16}
Let $A/B$ be totally ramified Galois over a finite extension
of $\Q_p$. Take finitely many totally ramified fields $L_i/A$
of degrees $q_i=p^{r_i}$, $r_i\ge1$. Write
$\Gamma=\operatorname{Gal}(A/B)$. For each $i$, temporarily
omit the index and choose a uniformizer $x$ of $L$, an integer
$1\le d<w_A(p)$ and a character $\psi$ of $U_A^1$ modulo $q$.
Assume
\[
 w_L(y-x)\ge q(d+1)\quad
 (y\text{ an } A\text{-conjugate of }x,\ y\ne x),
 \qquad (\psi\circ N_{L/A})(U_L^{d+1})=0.
\]
Then $N_{L/A}$ induces an isomorphism $\nu$ between
$U_L^1/U_L^{d+1}$ and $U_A^1/U_A^{d+1}$. Put
\[
 \delta=(\psi\circ N_{L/A})\circ\nu^{-1},\qquad
 f=\psi-\delta
\]
on $U_A^1$, inflating $\delta$ from the quotient.
If each $f_i$ has order $q_i$, then each $L_i/A$ is cyclic.
For the joint normal closure $E/B$ of the $L_i$ one has
\begin{equation}\label{eq:span16}
 v_p(e(E/B))=v_p([A:B])+
 \log_p\left|\left\langle f_i\circ\gamma:
                         i,\ \gamma\in\Gamma\right\rangle\right|.
\end{equation}
\end{maintheorem}
\begin{proof}
Let $t=N_{L/A}x$. Its valuation in $A$ is one.
The two truncated integer rings through degree $d$ are the
polynomial rings over the common residue field $\kappa$ in $x$
and $t$ respectively, modulo degree $d+1$. Indeed they have
characteristic $p$ and successive expansion in Teichm\"uller
digits gives the asserted unique expressions. Modulo
$\mathfrak m_L^{q(d+1)}$, every conjugate of $x$ equals $x$,
and $t$ equals $x^q$. For the latter assertion, replacing one
factor at a time even gives an extra $q-1$ powers of $x$.
This larger truncated ring still has characteristic $p$ since
$w_L(p)=q w_A(p)$. Thus the norm on units sends
\[
 1+\sum_{j=1}^d a_j x^j+O(x^{d+1})
 \longmapsto 1+\sum_{j=1}^d a_j^q t^j+O(t^{d+1}).
\]
This proves the isomorphism by perfectness. By construction
$f$ kills the norms of all units of $L$. Extend it to
$A^\times$ by killing $t$. This kills the whole norm group.
Local reciprocity and norm limitation
\cite[Section~4.1]{CFT15} give a cyclic subfield of $L/A$
of degree $q$, hence the entire field. The conjugate fields
correspond to the translates of the extended character by
functoriality. Their compositum is abelian over $A$. On its
inertia subgroup, the translates separate points, since an
element fixing every conjugate field fixes the compositum.
For a finite abelian group, the order of a subgroup of its
dual equals the index of its common kernel, by character
duality. Reciprocity maps units onto inertia. Consequently
the order on the right of \eqref{eq:span16} is the relative
ramification index. This argument allows an unramified part
in the compositum.
\end{proof}

For applications one can take $A$ to contain a tame field and
a common cyclic layer of degree $p^a$ over an unramified $B$.
If a character $\chi$ modulo $p^{a+r}$ cuts out that cyclic
layer after reduction modulo $p^a$, take
$\psi=(\chi\circ N_{A/B})/p^a$ modulo $p^r$. The data on
$L$ are then exactly the norm sums of Section~\ref{sec:tower15},
divided by the common power. The required small depth is a
condition on those sums, not a consequence of the height alone.
The distance hypothesis is sufficient and can be checked by
the different, as follows.

\subsection{Two nonminimal heights at three}
\begin{maincorollary}\label{cor:67exact16}
For $p=3$ and $s=1/2$, the wild exponents of the splitting
field of all integral roots are
\[
 \begin{array}{c|rrrrrr}
 e&2&3&4&5&6&7\\\hline
 h_e&0&1&2&3&7&12
 \end{array}
 \qquad
 E_z(6)=8748,\quad E_z(7)=2125764.
\]
Here $E_z(e)$ denotes the full ramification index at height $e$.
\end{maincorollary}
\noindent
The proof occupies the rest of the section. Only the last
two columns require further argument. We use $B=\Q_3(i)$
with $i^2=-1$, the unramified quadratic field. Put
$T(a)=\operatorname{Tr}_{B/\Q_3}(ia)$, using the same letter
for its reduction. For $j\ge1$ let $C_j/B$ correspond to
\[
 \chi_j(v)=T(\log v)/3\pmod{3^j}\qquad (v\in U_B^1),
\]
extended by zero on $3$ and the Teichm\"uller units.
These fields form a totally ramified cyclic tower by the
trace argument of Section~\ref{sec:tower15}. Define
\[
 A=B(3^{1/4})C_3,\qquad
 \Gamma=\operatorname{Gal}(A/B)=
 \langle\tau\rangle\times\langle g\rangle
       \simeq C_{4}^{\rm grp}\times C_{27}^{\rm grp},
\]
where the right hand factors denote cyclic groups. The two
degrees are coprime and $B$ contains the fourth roots of unity.
Their compositum has index divisible by both degrees and
hence is totally ramified.

\subsection{The outer field and its short norm equations}
Let $e=6,7$, $k=e-2$, $q_0=3^{k-3}$ and $N=108q_0$.
Choose an outer root $x$ of the first sign in the reconstruction
of Section~\ref{sec:tower15}, taking the square root of $4b$
congruent to $1$ modulo $3$. Write $J$ for its monic orbit
polynomial and $L=B(x)$. As $J$ is Eisenstein over $\Q_3$,
$[L:B]=N$ and $N_{L/B}x\in\Q_3$. The opposite sign has roots
$-y$ for the roots $y$ of $J$, by evenness, so its field adds
nothing.

Here are the additional finite data for the proof. For
$3\nmid m$, $1\le m<N$, all nonzero $A_m(-1)$ modulo
$3^{k+1}$ are displayed, using the power sums of $J$.
\begin{equation}\label{eq:bad16}
\begin{array}{c|rrrrr|r}
 e\backslash m&1&2&7&8&10&\text{number tested}\\\hline
6&81&81&0&0&0&216\\
7&405&405&243&243&243&648
\end{array}
\end{equation}
Put $a_0=N/12$. Modulo three, the nonzero coefficients of
$(J-X^N)/3$ are
\begin{equation}\label{eq:coeff16}
\begin{array}{c|rrrrrr}
 \text{degree}/a_0&0&3&6&8&10&11\\\hline
 \text{coefficient}&2&1&1&2&1&2 .
\end{array}
\end{equation}
At height seven we also use $[X^j]J=0\bmod 27$ for
$1\le j\le324$, $j+4\cdot3^{v_3(j)}\le324$.
These entries are obtained by the signed algorithm and
precision proof in Section~\ref{sec:tower15}. For clarity,
the following is a finite prescription for the extra checks.
Use $B_0=3e+8$, $L_0=B_0+e$ there, retain the first sign
and divide off the remaining inner factor. Reduce the
resulting $J$ modulo $27$ for the coefficient tests.
For \eqref{eq:bad16} expand $-Y(J^*)'/J^*$ modulo
$(3^{B_0-1},Y^{32N})$. For each indicated $m$ sum its
coefficients at $m3^j<32N$ divided by $(-3)^j$.
Beyond this range $m3^j/N-j\ge k+1$, first by $32-j$
for $j\le10$ and then by $3^j/N-j$ for $j>10$.
The precision $B_0-1$ suffices for all divisions. The same
test for the smaller orbits gives zero at their own precision
as recorded in Section~\ref{sec:tower15}.

For Teichm\"uller $a$, the calculation of \eqref{eq:norm15}
and the equality $i^3=-i$ give
\[
 \chi_k(N_{L/B}\mathcal E(a x^m))
       =T(a)A_m(-1)/3\pmod{3^k}.
\]
Consequently $\chi_3$ kills every unit norm by
\eqref{eq:bad16} and the unit generation argument there.
It also kills $N_{L/B}x$, since $T$ vanishes on $\Q_3$.
Thus $C_3\subset L$. The unit $3/x^N$ reduces to one
by \eqref{eq:coeff16}, so Hensel lifting gives
$3^{1/4}\in L$. We have proved $A\subset L$ and
$[L:A]=q_0$. At height five the zero norm tests give the
same inclusion for its degree-$108$ outer field, hence equality.
For the tame inclusion there, either nonzero residue in
$\mathbb F_3$ has a fourth root in $\mathbb F_9$.
The same reasoning places every inner orbit at heights six
and seven inside $A$ (the wild degrees there are at most
$27$). A singleton adds nothing. Thus the normal closure of
$L/B$ suffices for the whole computation.

The different exponent for an outer orbit of size
$N_j=4\cdot3^j$ is $d_j=N_j-1+jN_j-4n(j)$ by
Theorem~\ref{th:tower15}. In particular $d_3=379$.
Transitivity gives
\[
 d(L/A)=d_k-q_0d_3=
 \begin{cases}322=2\cdot161& (e=6),\\
 1936=6\cdot161+2\cdot485&(e=7).
 \end{cases}
\]
This is the sum of the largest $q_0-1$ displacements in
the distance table. Since the relative embeddings give a
subset of that table and $x$ is a uniformizer, all their
nonidentity displacements are at least $161$. In particular,
with $t=N_{L/A}x$ we have
\begin{equation}\label{eq:t16}
 t=x^{q_0}(1+O(x^{160})).
\end{equation}

Take $d=2$ for six and $d=10$ for seven. In both cases
$q_0(d+1)\le99$. The character
$\psi=(\chi_k\circ N_{A/B})/27$ on units has order $q_0$
since $AC_k/A$ is totally ramified of that degree.
It is invariant under $\Gamma$. Its pullback to $L$ vanishes
on $U_L^{d+1}$. To check this, the possible nonzero values
on the Artin--Hasse generators at $m=1,2$ have order dividing
$q_0$, the other entries have order dividing three, and raising
to the third power multiplies the leading degree by three
below $N$. Thus all generators starting above $d$, including
the powers needed for degrees divisible by three, give zero.
The trace argument handles $U_L^N$.
Theorem~\ref{th:correction16} now defines $\delta$.
For $a$ Teichm\"uller its values are
\begin{equation}\label{eq:delta16}
\begin{array}{c|ccccc}
 &\mathcal E(at)&\mathcal E(at^2)&\mathcal E(at^7)&
 \mathcal E(at^8)&\mathcal E(at^{10})\\\hline
 (e,q_0)=(6,3)&-T(a)&-T(a)&0&0&0\\
 (e,q_0)=(7,9)&5T(a)&5T(a)&3T(a)&3T(a)&3T(a)
\end{array}
\end{equation}
All unlisted prime-to-three degrees give zero. Indeed divide
\eqref{eq:bad16} by $81$, and apply inverse $q_0$-power
Frobenius to $a$, which changes the trace sign only at six.

\subsection{The tame action}
Choose $\tau$ so that $\tau(t)/t$ reduces to $i$ and put
$u=\frac14\sum_{j=0}^3 i^{-j}\tau^j(t)$. The choice is possible
since $t$ generates the integer ring, the kernel of the leading
coefficient action is a $3$-group, and the tame part has order
four. Then $\tau(u)=iu$ and $u/t$ reduces to one. We need
\begin{equation}\label{eq:u16}
 u=t+t^2+2t^3+O(t^4).
\end{equation}
In fact \eqref{eq:coeff16} and \eqref{eq:t16} give
$t^{108}/3=1-t^{27}-t^{54}+O(t^{55})$. To check the
precision, raising the error $1+O(x^{160})$ to the power
$108=4\cdot27$ gives an error of order at least
$\min(27\cdot160,N+160)>54q_0$ in $x$. Replacing
$x^{27q_0},x^{54q_0}$ by $t^{27},t^{54}$ is valid to the
same precision by the binomial theorem. If
$u/t=1+a t+b t^2+O(t^3)$, the coefficients of $t^{27},t^{54}$
in $u^{108}/3$ reduce to $a^{27}-1$ and
$b^{27}-a^{27}-1$. The quotient is tame invariant. Its expansion
in $u$ can therefore have only degrees divisible by four.
The first displayed coefficient must vanish, and then the
second must vanish as well. This proves \eqref{eq:u16}.

Set $f=\psi-\delta$ and split it under $\tau$ as
$f_0+f_2+f_{\rm odd}$ by the operators
\[
 \tfrac14(1+\tau+\tau^2+\tau^3),\qquad
 \tfrac14(1-\tau+\tau^2-\tau^3),\qquad
 \tfrac12(1-\tau^2)
\]
acting by precomposition. These are complementary idempotents
over $\Z/q_0\Z$. Modulo three, $\delta$ is supported on
degrees one and two, in the sense that it kills $U_A^3$.
Its values at $\mathcal E(au)$ and $\mathcal E(au^2)$
modulo three are, respectively, twice and once the common
nonzero functional in the first two columns of
\eqref{eq:delta16}. Indeed
$\mathcal E(au)=\mathcal E(at)\mathcal E(at^2)$ modulo
$t^3$, by \eqref{eq:u16} and the first two coefficients of
the exponential. The actions on the two graded groups are
multiplication by $i$ and by $-1$, with no invariants. Thus
$f_0$ reduces to $\psi$ modulo three and has order $q_0$.
The same order holds for $f_2$ and $f_{\rm odd}$ since each
has nonzero reduction. The reductions of $f_{\rm odd}$ and
$f_{\rm odd}\circ\tau$ are independent since $X^2+1$
is irreducible over $\mathbb F_3$. Since
$f_{\rm odd}\circ\tau^2=-f_{\rm odd}$, these two elements
generate its tame orbit. Independence modulo three implies
independence over $\Z/q_0\Z$ by reducing a relation after
removing the common power of three from its coefficients.
The entire tame span therefore has order $q_0^4$.
This proves in particular the order hypothesis of
Theorem~\ref{th:correction16}.

A generator $g$ of the order-$27$ subgroup has
$w_A(g(u)-u)=5$. Indeed the height-five distance table applies
to $A$, and the displacement does not depend on the choice
of uniformizer by expansion in powers with unramified
coefficients and a unit linear term. The subgroup of
displacement greater than five has order nine. For $e=6$
the action on the quotient through degree two is trivial,
so the full span has order $3^4$ and $h_6=3+4=7$.

\subsection{The first wild substitution at height seven}
At $e=7$ we compute just enough of $g$ to separate two
characters. With $b^2=-1$ in $\mathbb F_9$ we claim
\begin{equation}\label{eq:gu16}
 g(u)=u+b u^5+(-1-b)u^9+O(u^{11}).
\end{equation}
We give the calculation to account for the second coefficient,
which need not follow from the displacements.

Lift $g$ to an embedding of $L$ and denote the image of $x$
by $y$. By \eqref{eq:t16}, $w_L(g(t)/t-1)=36$ forces
$w_L(y/x-1)=4$. Indeed the residue ratio has ninth power one,
and below order $160$ the ninth power of $1+z$ equals
$1+z^9$. Write
\[
 y=x(1+x^4 H),\qquad W=x^{81},\qquad R=H^{81}.
\]
Use the equation $J(y)-J(x)=0$, divided by $3$. Below we
list all contributions of order at most $1296$ in $x$.
The entry $(j,l)$ comes from
$[X^j]J\binom jl x^{j+4l}H^l/3$.
\[
\begin{array}{c|c|c}
 j& l &\text{contribution after further division by }x^{972}\\\hline
972&243&(1-W^3)R^3\\
972&81&W^4 R\\
243&243&W^3R^3\\
648&81,162&R+2W^4R^2\\
810&81&W^2 R\\
891&81&W^3 R
\end{array}
\]
For the leading term use $x^{972}/3=1-W^3+O(x^{486})$
and the two binomial residues
$\binom{972}{243}=1\bmod3$,
$\binom{972}{81}=3\bmod9$.
For nonleading terms of valuation one in $J$ use
\eqref{eq:coeff16} and expand $(1+Z)^j$ in characteristic
three. Terms where the binomial coefficient contributes
another three must have $j+4l\le324$, which for $j=243$
excludes $l\ge81$, while $1\le l<81$ gives two factors of
three. For coefficients of valuation two, $l$ must be
divisible by $3^{v_3(j)}$, and the extra check following
\eqref{eq:coeff16} excludes them. These tests also follow by
looping over $1\le l\le j\le972$ and retaining
$j+4l+972(v_3([X^j]J\binom jl)-1)\le1296$.
Thus, with the error of valuation strictly greater than $324$,
\[
 R^3+R+W^2R+W^3R+W^4(R+2R^2)=0 .
\]
The residue $b$ of $R$ satisfies $b^2=-1$. Above that residue
the linear coefficient is a unit. Substitution gives
$R=b-bW^2-bW^3-W^4$ through order $324$.
Uniqueness to this precision follows by subtraction, since
the difference quotient reduces to one for two lifts of $b$.
Taking the $81$st root through order four in $x$ gives
$H=b-bx^2-bx^3-x^4$ to that order. Indeed $b^{81}=b$,
and the discarded mixed terms of an $81$st power have
order at least $972$.
Taking ninth powers in \eqref{eq:t16} for the ratio $y/x$
now yields
\[
 g(t)=t+b t^5-b t^7-b t^8-t^9+O(t^{10}).
\]
Since $g$ commutes with $\tau$, only exponents congruent to
one modulo four can occur in $g(u)$ below degree eleven.
To check its degree-nine term put
$u=t+t^2+2t^3+a_4t^4+a_5t^5+\cdots$. In characteristic
three the coefficients at degrees eight and nine in
$g(u)-u$ are $a_4 b$ and $-1-2b+2a_5 b$.
Those in $b u^5$ are $(2a_4+2)b$ and $(2a_5+2a_4)b$.
The first pair gives $a_4=1$ and the second gives
$-1-b$ for the difference. This proves \eqref{eq:gu16}.

\subsection{Counting the additional wild translates}
Write $\partial F=F\circ g-F$. For a character killing
$U_A^{j+1}$ this difference kills $U_A^{j-3}$ when $j\ge4$,
since substitution increases positive degrees by at least
four in the difference. All computations with $\delta$ now
take place in $\mathbb F_9[u]/(u^{11})$ on principal units.
We verify the contributions in each tame component.

First the invariant component of $\delta$ kills $U_A^5$.
Indeed the only possible graded degree from five through ten
for that component is eight. By \eqref{eq:u16},
$u^8=t^8+2t^9+2t^{10}$ through degree ten, so
\[
 \delta(\mathcal E(au^8))=
 3T(a)+0+3T(2a)=0\pmod9.
\]
Here and below on terms multiplied by three only the residue
of the argument of $T$ matters. Degree nine contributes zero
because ninth powers are killed. The displayed relation is
also valid after the tame projection since $\tau(u^8)=u^8$.
Hence $\partial f_0=0$ by invariance of $\psi$.

For the odd component, $\partial f_{\rm odd}$ kills $U_A^2$.
In fact it suffices to test odd degrees since $\tau^2(u)=-u$
and on successive even quotients its action is trivial.
Degrees at least seven give zero by the increase of four.
In degree five the change is in degrees nine and higher,
where the odd part vanishes by the ninth-power observation.
In degree three the change starts at degree fifteen by
cubing. These checks use the generators $\mathcal E(au^m)$
at each degree, including degrees divisible by three.
The functionals $3f_{\rm odd}$ and
$3f_{\rm odd}\circ\tau$ already span the dual of
$U_A^1/U_A^2$ by the independence proved above and
$[\mathbb F_9:\mathbb F_3]=2$. No new order results.

Finally $\partial f_2$ kills $U_A^3$. Indeed only degrees
two and six can contribute through degree six in this
component, and substitution in degree six raises it by at
least twelve. Thus $\partial^2 f_2=0$. To compute its value
in degree two put $z=a u^2$ and
\[
 h=a(g(u)^2-u^2)=2ab u^6+ab u^{10}\pmod{u^{11}},
\]
using \eqref{eq:gu16}. The logarithmic derivative
$\mathcal E'(z)/\mathcal E(z)=1+z^2+z^8+\cdots$ gives
\[
 \mathcal E(z+h)/\mathcal E(z)
   =1+2ab u^6+(ab+2a^3b)u^{10}\pmod{u^{11}} .
\]
The ratio is inverted by $\tau$ since $\mathcal E(-z)$
is the inverse of $\mathcal E(z)$. Thus only the sign
component contributes. For $c\in\mathbb F_9$ we have
\[
 \delta(\mathcal E(cu^6))=3\cdot5T(c^{1/3})=3T(c)\pmod9,
 \qquad
 \delta(\mathcal E(cu^{10}))=3T(c)\pmod9.
\]
The first equality uses cubing, reduction of the degree-two
functional modulo three and $T(c^{1/3})=-T(c)$ in the residue
field. Since $ib\in\mathbb F_3$, $T(a^3b)=T(ab)$ there.
It follows that
\[
 (\partial f_2)(\mathcal E(au^2))=-3\cdot2T(ab)\pmod9,
 \qquad
 (3f_2)(\mathcal E(au^2))=-3\cdot5T(a)\pmod9 .
\]
They are independent as functionals to $3\Z/9\Z$ since
$b\notin\mathbb F_3$ and the trace pairing is perfect.
The sign part of the tame span is generated by $f_2$
of order nine, so this adds precisely a factor three.
No further translate contributes since $\partial^2f_2=0$
and the other two tame spans are stable. The order in
\eqref{eq:span16} is therefore $9^4\cdot3=3^9$, yielding
$h_7=3+9=12$. This completes the proof of
Corollary~\ref{cor:67exact16}.

\subsection{A tower version and the eighth height}
The distance hypothesis of Theorem~\ref{th:correction16}
can be applied one step at a time. More precisely, suppose
\[
 A=D_0\subset D_1\subset\cdots\subset D_r=L
\]
is totally ramified with successive degrees $p$. If in each
step the displacement of distinct conjugates of a uniformizer
in the upper integer valuation is at least $p(d+1)$, then the
same norm isomorphism holds for $q=p^r$. Indeed choose the
uniformizers downwards by successive norms starting from $x$.
The norm proof applies at each step and composes the residue
Frobenius maps. It also gives
\begin{equation}\label{eq:approx16}
 w_L(N_{L/A}x-x^q)\ge q(d+1).
\end{equation}
In fact the successive approximations hold modulo degree $d+1$
in the lower field. Raising a previous approximation to the
$p$th power multiplies its precision by $p$ in the truncated
ring, which has characteristic $p$. The remaining conclusions
of Theorem~\ref{th:correction16} follow unchanged.

\begin{corollary}\label{cor:eight16}
For $p=3$, $s=1/2$ one has
\[
 h_8=18,\qquad E_z(8)=4\cdot3^{18}=1549681956 .
\]
\end{corollary}
\begin{proof}
Use the first sign as before, now with $N=2916$, $k=6$,
$q_0=27$ and $d=34$. We supply the finite calculation,
including the substitution and the matrix prescription.
The nonzero residues of $A_m(-1)/81$ modulo $27$ are
\[
\begin{array}{c|rrrrrrrrr}
 m&1&2&4&5&7&8&10&11&13\\\hline
 &22&13&9&18&24&24&24&18&9\\[2pt]
 m&20&22&23&25&26&28&32&34&\\\hline
 &9&9&9&9&9&9&9&9&
\end{array}
\]
Use exactly the prescription following \eqref{eq:coeff16}
with $e=8$, checking divisibility before dividing. Here all
$1944$ indices are tested. The bound $32-j$ works through
$j=11$, and $3^j/N-j$ suffices thereafter. The two smaller
wild orbits, with $k=4,2$, have zero residues at their own
precision before division by $81$. Hence $A\subset L$ as
before. The smaller fields lie in $B(3^{1/4})C_4$, whose
possible extra degree over $A$ will be accounted for below.
The tame inclusion uses the same fourth-root argument.
With $\psi=(\chi_6\circ N_{A/B})/27$, the pullback kills
$U_L^{35}$. Indeed degrees $1,2$ have orders dividing $27$,
degrees $7,8,10$ orders dividing nine, and remaining nonzero
entries orders dividing three. For each index $m$ the first
power $3^j$ with $3^jm\ge35$ kills its value. The same
generation and trace argument applies.

The conjugates over $A$ are the $27$ closest roots including
$x$. To see this, $d_6-27d_3$ equals the sum of the largest
$26$ displacements, namely $18\cdot161+6\cdot485+2\cdot1457$.
The closest nine and closest three within this set are
blocks for the embeddings over $A$, because equality of
the corresponding discs is an invariant equivalence relation.
The stabilizers of the blocks containing $x$ contain its
stabilizer, hence give intermediate fields by Galois
correspondence in the normal closure. Their degrees over
$A$ are three and nine. For a block of size $m$ the relative
different of $L$ over the associated field is the sum of
its $m-1$ displacements. Subtracting consecutive sums and
dividing by the smaller block size gives successive different
exponents $2\cdot161,2\cdot485,2\cdot1457$ in the degree-three
steps. The two displacements in each step coincide, since a
nontrivial proper distance partition of three transitively
permuted points is impossible. Thus the tower criterion applies,
as $3\cdot35\le161$.

We next specify the action of $\Gamma$ on the quotient in
the coordinate $t=N_{L/A}x$. Let $H$ be the first-sign outer
polynomial at height five. The following divisibility check
uses only the two signed polynomials, with absent coefficients
set to zero.
\[
 j+2916v_3([X^j](J(X)-H(X^{27})))\ge27\cdot414
               \qquad(0\le j\le2916).
\]
It is obtained by reducing the two coefficient lists from
the signed algorithm modulo $81$ and comparing $J_j$ with
$H_{j/27}$ when $27\mid j$ and zero otherwise, modulo
$3^{\max(0,\lceil(27\cdot414-j)/2916\rceil)}$.
It follows that $w_A(H(x^{27}))\ge414$. If the distance in
$w_A$ from an element to its closest root of $H$ is at most
$34$, the valuation of $H$ at that element is at most
\[
 34+81+18\cdot5+6\cdot17+2\cdot34=375 .
\]
Indeed the other distances are bounded by the minima of
the closest distance and the displacements from that root.
Therefore some root $z$ of $H$ satisfies $w_A(x^{27}-z)>34$.
By \eqref{eq:approx16} we may use $z$ instead of $t$ through
degree $34$.

Represent the digit $a+3b$ by $a+bi$ for $0\le a,b<3$.
Define $P(Z)$ by the following digits in increasing degrees
one through $34$, with constant zero:
\[
 \mathtt{3483601768012203378821281062425058}.
\]
In $(\Z/81\Z)[i][Z]/(i^2+1,H(Z))$, evaluate $H(P(Z))$
by Horner's rule. For the real and imaginary coefficient lists
the minima of $j+108v_3(c_j)$ are $381$ and $378$, respectively,
attained at $57$ and $54$ (a zero modulo $81$ contributes
at least $432$). Thus $P(z)$ agrees with a conjugate of
$z$ through degree $34$. Its substitution order over
$\mathbb F_9[Z]/Z^{35}$ is $36$, as checked by iteration
through the first return to $Z$. The full action of $\Gamma$
there has order $36$ since the kernel has size three by the
height-five distance table. The powers $P^{\circ j}$,
$0\le j<36$, therefore give every substitution.

For the matrix calculation write $v_m$ for the entries of
the table, zero at unlisted prime-to-three indices. For
$c\in\mathbb F_9$ let $[c]$ be its Teichm\"uller lift.
We evaluate $\delta$ on a unit $F$ in the truncated ring by
starting with sum zero and, for $l=1,\ldots,34$, putting
$c=[Z^l]F$, $l=3^a m$ with $3\nmid m$, and performing
\[
 S\longleftarrow S-3^a v_m T([c^{\,3^{-a}}])\pmod{27},
 \qquad F\longleftarrow F\,\mathcal E(-cZ^l)\pmod{Z^{35}} .
\]
The inverse Frobenius exponent means applying the inverse
$a$ times. Each step removes the current coefficient. The
formula follows from cubing in the truncated ring and the
inverse $27$-power Frobenius, which negates $T$. One may
compute $[c]\bmod27$ by raising its digit lift to $3^6$,
and the integral coefficients $b_j$ of $\mathcal E$ by
$b_0=1$, $jb_j=\sum_{3^a\le j}b_{j-3^a}$ over $\Q$ before
reduction.

The coefficient of $\psi$ can be recorded independently of
the short characters. Indeed its reduction modulo three has
order three even on $U_A^{35}$. Otherwise the corrected
character at height six would kill $U_A^{35}$ as well, yet
would vanish on all unit norms from that outer field. The
norm is surjective modulo $U_A^{35}$ there by the displacement
$161\ge3\cdot35$ and the norm calculation above. This would
contradict the order-three result. Thus $\psi$ has order
$27$ on $U_A^{35}$.

Form a matrix over $\Z/27\Z$ with one row for each of the
$36$ substitutions $V=P^{\circ j}$. Take first entry one
and remaining entries
\[
 -\delta(\mathcal E(cV^m)),\qquad
 1\le m\le34,\quad 3\nmid m,\quad c=1,i .
\]
These $46$ test units generate the short group by successive
leading terms and cubing, as $1,i$ span the residue field.
The rows therefore compute exactly the span of the corrected
characters, each of order $27$ by the preceding paragraph.
For reproducibility, pivot on an entry of least valuation
in the remaining matrix. Swap it into the first position,
scale its row by the inverse of the unit part, then subtract
multiples to clear its column and row, using integer division
of representatives by the pivot. Repeat on the remaining
rectangle. The nonzero pivots and multiplicities are
\[
 \begin{array}{c|ccc}
  \text{pivot}&1&3&9\\\hline
  \text{multiplicity}&4&1&1
 \end{array}
\]
so the order is $27^4\cdot9\cdot3=3^{15}$. Finally
$9\delta$ kills $U_A^3$ and its tame average vanishes
since neither of the first two graded groups has invariant
characters. Hence averaging $9f$ over the tame subgroup
gives $9\psi$, the character accounting for $AC_4/A$ on
units. The smaller fields consequently add no inertia. Their unit characters belong to this span, and unramified
twists do not change it. Equation~\eqref{eq:span16} gives
$h_8=3+15=18$.
\end{proof}

\subsection{An independent way to count the two smaller spans}
The substitution calculation can also replace the expansion
\eqref{eq:gu16} in the proof of Corollary~\ref{cor:67exact16}.
Here are the inputs to make the comparison reproducible.
Use $d=2,10$, respectively, and the same $H$ of degree $108$.
In the coefficient test with $H(X^{q_0})$ the two minima of
$j+Nv_3([X^j](J-H(X^{q_0})))$ are $1460$ at $164$
and $4380$ at $492$, respectively. Five digits in the
coefficient calculation suffice, since reducing modulo
$3^5$ suffices to check both minima.
They exceed $q_0$ times
$d+81+18\min(d,5)+6\min(d,17)+2\min(d,53)$.
Thus the same substitution works through the indicated
degrees by the closest-root argument. Its orders are four
and twelve, equal to the orders of the truncated actions by
the distance table.

For recording the first matrix column it suffices to know
that $\psi$ reduced modulo three is nonzero on $U_A^{35}$.
This follows without the span computation at six. Indeed
$\psi$ at six is invariant and nonzero, whereas
$\delta$ there is nonzero and has zero invariant projection.
Their difference therefore has order three. As in the proof
of Corollary~\ref{cor:eight16}, the norm is surjective
modulo $U_A^{35}$ at six, proving the assertion.

Take the first row of \eqref{eq:delta16} for the calculation
modulo three and the second for the calculation modulo nine.
Use the same generator elimination, including cubing for
indices divisible by three. The resulting matrix sizes and
nonzero pivots are
\[
 \begin{array}{c|c|l}
 e&\text{size}&\text{pivots}\\\hline
 6&4\times5&1,1,1,1\\
 7&12\times15&1,1,1,1,3\\
 8&36\times47&1,1,1,1,3,9
 \end{array}
\]
These give a second check of the two character counts,
with the same signed polynomial input. The three rows
do not imply an extrapolation rule for larger heights.

\section{Successive norm indices without a digit-pattern hypothesis}
\label{sec:normtower16}
The shallow correction in Theorem~\ref{th:correction16} is a way
of keeping the calculation over one small field. We give a second
formula which always works if the ground field is allowed to
change. It applies to the original roots, even when no description
of their mutual distances is available. We use classical local
reciprocity and norm limitation \cite[Theorems 4.1.2 and 4.1.7]{CFT15}.
The point here is the choice of fields at which to take the
intersections, and a depth bound in terms of the largest orbit.

Let $S$ be any finite Galois-stable set of distinct algebraic
elements over a finite extension $B/\Q_p$. Let $E=B(S)$ and
$h=v_p(e(E/B))$. Write $w_F$ for the integer valuation in a
finite local field $F$, $\mathfrak m_F$ for its maximal ideal
and $U_F^j=1+\mathfrak m_F^j$ for $j\ge1$. First take a finite
base $M$ for which $EM/M$ is totally ramified Galois of degree
$p^h$. We give a choice independent of $E$ below.

\begin{maintheorem}[An all-height norm formula]\label{th:normtower16}
Put $F_0=M$. Given $F=F_j$, take one representative $x$ per
orbit in $S$ over $F$, and put $L_x=F(x)$. Let $F_{j+1}$ be the
compositum of the maximal abelian subextensions of the $L_x/F$.
Define
\[
 a_j=\max_x\log_p[L_x:F],\qquad
 I_j=\left[\OO_F^\times:
           \bigcap_x N_{L_x/F}\OO_{L_x}^\times\right],
\]
taking the empty maximum as zero. Stop at the first $a_s=0$.
Then
\[
 \boxed{\quad h=\sum_{j=0}^{s-1}\log_p I_j,\qquad
 s\le a_0\le\lfloor\log_p\max(1,|S|)\rfloor .\quad}
\]
In the computation of $I_j$ one may reduce the target units
modulo $U_F^c$ and each source modulo $U_{L_x}^{c[L_x:F]}$,
where
\[
 c=a_jw_F(p)+\lfloor w_F(p)/(p-1)\rfloor+1 .
\]
No cyclicity of individual root fields, unit boundary, or
condition on the positions of the vanishing digits is required.
\end{maintheorem}

\begin{proof}
All fields used lie between $M$ and $EM$. Every $L_x/F$ thus has
$p$-power degree and residue degree one. Write $A_x$ for its
maximal abelian subextension. Conjugating $x$ over $F$ does
not change $A_x$, since $A_x/F$ is normal. Norm limitation gives
$N_{L_x/F}L_x^\times=N_{A_x/F}A_x^\times$. For each of the two
extensions, $w_F(Nz)$ is the residue degree times the normalized
valuation upstairs. Thus intersection with $\OO_F^\times$ gives
precisely the unit norm group. The compositum of the $A_x$ is
abelian over $F$. The kernel of its reciprocity map is the
intersection of the individual kernels, since fixing all the
$A_x$ fixes the compositum. Units map onto inertia, which is the
whole group by total ramification. This proves
$[F_{j+1}:F_j]=I_j$. In particular the intersection is essential
when the same abelian subextension occurs more than once.

Whenever $x\notin F$, its stabilizer in the finite $p$-group
$\operatorname{Gal}(EM/F)$ lies in a maximal proper subgroup.
Every such subgroup is normal of index $p$. Indeed a proper
subgroup of a finite $p$-group is strictly contained in its
normalizer, by induction using the centre if the centre is
contained in the subgroup, and directly otherwise. Maximality
then gives normality and the simple quotient has order $p$.
Consequently $L_x$ contains a cyclic degree-$p$ extension of
$F$, included in $A_x$. For all conjugates the same degree
drop holds over $F_{j+1}$, because
\[
 [F_{j+1}(x):F_{j+1}]\le [L_x:A_x]\le [L_x:F]/p .
\]
Thus $a_{j+1}\le a_j-1$ for $a_j>0$. When the process stops
every root is in $F_s$, so $F_s=EM$. Multiplication of degrees
gives the asserted formula.

For the precision bound put $r=\lfloor w_F(p)/(p-1)\rfloor+1$.
The power series for $\log$ and $\exp$ give inverse maps
$U_F^r\leftrightarrow\mathfrak m_F^r$. Indeed for $w_F(z)\ge r$
the terms after the linear term have strictly larger valuation
and tend to zero, by $v_p(n),v_p(n!)\le(n-1)/(p-1)$.
The formal inverse identities therefore converge. For $u\in U_F^c$
and $[L_x:F]=p^b$, $w_F(p^{-b}\log u)\ge r$. Hence
$u$ is the norm of the scalar $\exp(p^{-b}\log u)\in F$.
All the norm groups contain $U_F^c$. Further, an element of
$U_{L_x}^{c[L_x:F]}$ and all its conjugates are one modulo
valuation $c$ in the base normalization. Their product is in
$U_F^c$. The finite intersection therefore has exactly the
desired index, since every subgroup contains the reduction kernel.
\end{proof}

\subsection{A finite starting field from the size of the set}
For $n=|S|\ge1$ put $l=\operatorname{lcm}(1,\ldots,n)$ and
$D=l/p^{v_p(l)}$. Let $B'$ be unramified of degree $l$ over $B$,
and $B''$ unramified of degree $D\varphi(D)$ over $B'$.
For a uniformizer $\pi_B$ take
\[
                         M=B''(\pi_B^{1/D}).
\]
For the empty set take $M=B$. To verify the construction, the
Galois group of $E/B$ embeds in the permutations of $S$. Hence
its exponent divides $l$. The residue quotient is cyclic, so
$EB'/B'$ is totally ramified with unchanged ramification index.
Its tame quotient has order $t\mid D$ by cyclicity. The field
fixed by wild inertia has a uniformizer $v$ such that
$v^t/\pi_B$ is a unit. Choose a unit $a$ of $B'$ with the same
residue. Hensel extraction of the $t$th root of the resulting
principal unit shows that the tame field is
$B'((a\pi_B)^{1/t})$, by degree.

The residue field of $B''$ contains the $D$th roots of unity
and $D$th roots of all nonzero residue elements of $B'$.
Indeed for $Q$ the residue cardinality of $B'$ one has
$Q^{\varphi(D)}\equiv1\bmod D$. The sum of the first
$D\varphi(D)$ powers starting at exponent zero is divisible
by $D$, by grouping into $D$ equal blocks modulo $D$.
Use cyclicity of the finite field units and then Hensel lifting.
Thus the tame field after unramified enlargement lies in $M$.
The remaining extension of degree $p^h$ is totally ramified and
the additional tame degree $D/t$ is coprime to it. The ramification
index of their compositum is divisible by both degrees, hence
equals their product. This proves the required starting property.

\subsection{The exact excess and its use in the truncation problem}
Let $b_j=\log_p I_j$. For any root whose degree realizes
$a_j$, the degree formula for the two towers to $F_{j+1}(x)$
gives $a_{j+1}\ge a_j-b_j$. Consequently
\[
 h-a_0=\sum_{j<s}\big(b_j-a_j+a_{j+1}\big),
 \qquad b_j-a_j+a_{j+1}\ge0 .
\]
This locates each increase beyond the largest individual degree.
One can stop after any step with the rigorous bounds
\[
 \sum_{j<t} b_j+a_t\ \le\ h\ \le\
 \sum_{j<t} b_j+\sum_{O}\frac{|O|-1}{p-1},
\]
where the last sum runs over the orbits over $F_t$. Indeed the
remaining group acts faithfully in the product of the symmetric
groups of those orbits. For $|O|=p^b$ the factorial has valuation
$\sum_{i=1}^b p^{b-i}=(|O|-1)/(p-1)$.

For the integral roots in Section~\ref{sec:allheights}, take the
squarefree set as there. This gives $h_e$ at every height,
including the patterns $p^2,p^2+1$ of that section. For the lifted
orbits in Corollary~\ref{cor:strings15} use instead its tame field
after sufficient unramified extension. The largest remaining orbit
has size $p^{f_*-2}$ by the valuation denominator and the
distance table. Hence $a_0=f_*-2$ and there are at most $f_*-2$
steps. Projection does not change the wild exponent there.
The fields used for the present abelian steps need not be those
of the elementary steps in Theorem~\ref{th:tower15}.

To implement a step, factor the polynomial of the roots over $F$,
form one field per irreducible factor, and take norms by determinants
of multiplication. To determine the next field one needs the
subextensions, not just their degrees. One can either keep the
full norm subgroups by adding the norm of a uniformizer for each
field and use local reciprocity, or find the maximal abelian
subfield inside each root field. For the latter, its degree is
the individual unit index proved above. For a simple separable presentation $L=F(x)$ factor the minimal
polynomial over $L$. For each subset of factors containing $X-x$
form the subfield generated over $F$ by the coefficients of the
monic product. Every intermediate field $D$ occurs. Indeed take
the minimal polynomial of $x$ over $D$, a product in this list.
Its coefficient field $D'$ lies in $D$ and
$[L:D']\le[L:D]$ by that polynomial, forcing equality.
A basis for a coefficient field is obtained by closing a span
under multiplication until the dimension stabilizes. To test
abelianity, take a primitive element, factor its minimal polynomial
in this field and, if it splits, test commutation on the generator.
A primitive element can be found by trying integer combinations of
a basis, since only finitely many proper subfields must be avoided.
This describes a finite procedure given exact factorization and
field operations. It does not give a uniform bound on the running
time or recover a closed expression in the digit positions alone.

\section{Character transfer and a nonabelian stabilizer}
\label{sec:heights17}

We compare cyclic extensions over intermediate fields that need
not be normal. The question is how much of the normal closure is
missed by taking a span of characters on a smaller common field.
Here the missing contribution at ten has dimension four.

\subsection{The result and the role of the finite calculations}
Use $K=\Q_3^{\rm nr}$, $v(3)=1$, $s=1/2$, and write
\[
 F_e(z)=\sum_{n<3^e}\binom{2n}{n}^{\!3}64^{-n} z^n,\qquad
 E_e=K(\{z:F_e(z)=0,\ v(z)\ge0\}),\quad h_e=v_3([E_e:K]).
\]
Let $L_e$ be the field over $K$ of one outer root, i.e., one
minimizing $v(1-z)$, and set $S_e=\operatorname{Gal}(E_e/L_e)$.
Write $C_m$ for the cyclic group of order $m$.

\begin{maintheorem}[Successive fields at three, computer-assisted]
\label{th:joint17}
For $e=8,9,10$ the outer orbit generates $E_e$. We have
\[
\begin{gathered}
 [E_e:K]=4\cdot 3^{h_e},\qquad (h_8,h_9,h_{10})=(18,25,36),
 \qquad E_8\subset E_9\subset E_{10},\\
 \operatorname{Gal}(E_9/E_8)\simeq C_3^7,\qquad
 \operatorname{Gal}(E_{10}/E_9)\simeq C_3^{11},\qquad
 \operatorname{Gal}(E_{10}/E_8)\simeq C_9^7\times C_3^4 .
\end{gathered}
\]
The stabilizers satisfy
\[
\begin{aligned}
 S_8&\simeq C_{27}^3\times C_9\times C_3,\\
 S_9&\simeq C_{81}^3\times C_{27}\times C_9\times C_3,\\
 S_{10}'&\simeq C_3^3,\qquad
 S_{10}/S_{10}'\simeq C_{81}^4\times C_{27}\times C_9\times C_3^4.
\end{aligned}
\]
The group $S_{10}$ has order $3^{28}$, class two and exponent
$243$. Its central quotient is $C_3^4$.
\end{maintheorem}

The outer stabilizers in heights five through seven are also
abelian. At five this follows by degree, at six and seven from
the common Galois base and cyclic extensions used in
Corollary~\ref{cor:67exact16}. Indeed a stabilizer fixes the
base, and the normal closure over that base is abelian.
Together with Corollaries~\ref{cor:67exact16} and~\ref{cor:eight16}
the values give
\[
\begin{array}{c|rrrrrr}
 e&5&6&7&8&9&10\\\hline
 h_e&3&7&12&18&25&36\\
 \binom{e-1}{2}-3&3&7&12&18&25&33
\end{array}
\]
This rules out an exact quadratic law starting at five. It leaves
the asymptotic growth undecided. Theorem~\ref{th:tower15} concerns
a unit boundary and zeros common to all digits. Its expression as
a sum of simultaneous ranks places no quadratic constraint on that sum.

The comparison through ten, the three transfer identities
at ten and the commutator argument for the four missing directions
are due to V.~Men\dj{}u\v{s}i\'c. We give the precision bounds and proofs in detail,
extend the commutator argument to arbitrary indexed characters
below, and compute the centre, the group over $E_8$ and a
presentation over the common field of degree $108$. The arithmetic
can be checked using only the integer arrays of
Section~\ref{s:witness17}. No polynomial in that table is assumed
to divide the input.

\subsection{From witness polynomials to root fields}
Write $B$ for the unramified extension of $\Q_3$ of degree six.
For $8\le e\le10$ and $k=e-2,e-4,\ldots\ge0$, use
$J_{e,k}$ from the table and take $x=x_{e,k}$ one of its roots.
The following are the finite tests, with $n=4\cdot3^k$ and
$G_e(X)=F_e(1-X^2)$:
\begin{equation}\label{eq:hensel17}
 \deg J_{e,k}=n,\quad v(G_e(x))\ge 2e+1,\quad v(G_e'(x))=e,\quad
 nv(J_{e,k}'(x))=\delta(n):=nk+n/2+1 .
\end{equation}
To reproduce them, check that each $J$ is monic with
$v(J(0))=1$ and other nonleading coefficients divisible by three.
Compute the central binomials successively by the exact integer
recurrence $b_0=1$, $(j+1)b_{j+1}=(4j+2)b_j$. Reduce
$b_j^3/64^j$ modulo $3^{2e+1}$, substitute $1-X^2$ by Horner's
rule and reduce the resulting polynomial and its formal
derivative separately by $J$. For each remainder $\sum_{j<n}a_jx^j$
read $nv$ as the minimum of $nv_3(a_j)+j$ by distinct fractional
parts. Apply the same test to $J'$ also for $J_{4,2},J_{5,3},J_{6,4}$.
Since $x$ is an Eisenstein uniformizer, the integral power basis
gives different exponent $\delta(n)$ over any unramified base.

By Hensel there is a root $b$ of $G_e$ with $v(b-x)\ge e+1$ in
$\Q_3(x)$. Its valuation $1/n$ forces equality of the two
fields. The unit $3^{-e}G_e'(b)$ has residue in $\mathbb F_3^\times$
by total ramification, and at $-b$ this residue changes sign.
Thus $-b$ is not conjugate to $b$ even over $\Q_3$, and $1-b^2$
generates the same field. In particular the degree remains $n$
over $K$. The resulting orbits have different values $2/n$ of
$v(1-z)$. Lucas' formula gives $\bar F_e=(1-z)^{(3^e-1)/2}$.
In the factorization with constant term one each nonintegral
root contributes a constant factor after reduction, and all
integral roots are units. The degree of $\bar F_e$ therefore
counts the integral roots with multiplicity. The orbit degrees
sum to that number when $e$ is even, and to one less when it is
odd. In the latter case the remaining singleton is rational.
This also identifies the outer orbit.

\subsection{Intermediate fields and precision of the embeddings}
Use $A=B(y_2),D=B(y_3),R=B(y_4)$, where $y_j$ satisfies $J_{j+2,j}$.
A superscript $0$ means compositum with $K$. Let $T=K(3^{1/4})$.
The table below gives the trial image $z$ of the source
uniformizer, interpreted as a polynomial in the target generator.
For $O_e=B(x_{e,e-2})$ we have $O_e^0=L_e$ after choice of
conjugates. Each test on $z$ is direct reduction by the target
polynomial using the minimum above. Here $d$ is the source degree,
$J$ its polynomial and $r$ the tested lower bound for $v(J(z))$.
\[
\begin{array}{cccccr}
\text{source}&\text{target}&z&d&v(z)&r\\\hline
 A&O_8&\mathtt{y6}&36&1/36&18\\
 D&O_9&\mathtt{y7}&108&1/108&18\\
 R&O_{10}&\mathtt{rapid}&324&1/324&14\\
 A&D&\mathtt{y3}&36&1/36&12\\
 D&R&\mathtt{y4}&108&1/108&12
\end{array}
\]
Since $v(z)=1/d$, the distinct fractional parts in $J'(z)$
give $v(J'(z))=\delta(d)/d$, with $\delta(d)=91,379,1459$
for $d=36,108,324$ respectively. As $r>2\delta(d)/d$, the exact
images differ from the trial ones by valuation at least
$r-\delta(d)/d$. In particular, when embedding $D$ in $R$ we
use only
\[
 v(y_3-z)\ge12-379/108=917/108>8.
\]
The extra precision required below comes from divisibility of the
nonconstant coefficients being substituted. The five arrows form
a tree, so we may align them in one algebraic closure by extending
the embeddings away from $A$. Each step is separable. In particular
$[O_8:A]=[O_9:D]=[O_{10}:R]=81$.

\subsection{Characters and a proof of the norm test}\label{s:unit17}
Fix $i^2=-1$ and $a^3-a-1=0$ in $B$. Use arithmetic Frobenius
$\phi$ and the basis
$\theta_l=\phi^{-l}((1+i)a^2)$ for $0\le l<6$. Indeed the cubic
has no root modulo three, and the three conjugate squares reduce
to $(a+j)^2$ for $j\in\mathbb F_3$. They are independent by the
Vandermonde determinant. The residues $1\pm i$ give a basis of
$\mathbb F_9$ over $\mathbb F_3$. Their products give a tensor basis
by coprimality of the two degrees. Hence the six lifts are an
integral basis and $i\theta_l=(-1)^{l+1}\theta_{l+3}$, with indices
modulo six.

For $B\subseteq Q\subseteq L=B(x)$ totally ramified above $B$,
$c\in\OO_Q$ and $H>0$, set
\[
 \chi_{Q,c,H}(u)=3^{-H}\operatorname{Tr}_{Q/\Q_3}(c\log u)
                    \pmod{\Z_3}\qquad(u\in\OO_Q^\times).
\]
Use zero logarithm on residue units of prime-to-three order.
If this character kills the unit norms of $L/Q$ and has order
$[L:Q]$, then $L/Q$ is cyclic. Indeed extend the character to
$Q^\times$ by killing $N_{L/Q}x$, a uniformizer by total
ramification. Its kernel contains the entire norm group. Local
reciprocity and norm limitation
\cite[Theorems 4.1.2 and 4.1.7]{CFT15} give a cyclic subextension
of the required degree. After adjoining $K$, only the unit character
matters. In fact $Q^0=KQ$ is the maximal unramified extension of
$Q$, and the character restricts to inertia, whose abelian image
is the image of the units. This remains true for every finite
compositum used below. In a tower, restriction on inertia is
pullback by the norm. By $\log N=\operatorname{Tr}\log$ and
transitivity of trace, this pullback simply embeds $c$ in the
larger field. For conjugation use
$(\gamma\chi)(g)=\chi(\gamma^{-1}g\gamma)$ on inertia. Equivariance
of reciprocity gives the coefficient $\gamma c$, with the
substitution in this direction.

Put $\mathcal E(Z)=\exp(\sum_{j\ge0}Z^{3^j}/3^j)$ as a formal
series. Comparing formal logarithms with
$\prod_{3\nmid l}(1-Z^l)^{-\mu(l)/l}$ shows integrality, since
every exponent of the product is in $\Z_3$. On principal units
the logarithm converges and the formal identity for
$\log\mathcal E$ can be evaluated at every argument of positive
valuation. For a uniformizer $x$ of degree $n=4\cdot 3^k$ over
$B$ as above, put
\begin{equation}\label{eq:row17}
 R_x(c,m)=\sum_{j\ge0}3^{-j}\phi^{-j}
 \operatorname{Tr}_{B(x)/B}(c x^{m3^j}).
\end{equation}
For each Teichm\"uller representative $b\in B$, the value of
the norm pullback on $\mathcal E(bx^m)$ is the trace to $\Q_3$
of $3^{-H} b R_x(c,m)$. This follows by moving Frobenius off
$b^{3^j}$ under the trace. The unramified trace pairing is
perfect, and these $b$ span $\OO_B$. Thus vanishing for all
$b$ is equivalent to $R_x(c,m)\in3^H\OO_B$.

For $H\le k+1$ it suffices to test $1\le m<n$, $3\nmid m$.
Indeed, cubing an element with leading nonconstant term at depth
$l$ gives the cubed leading coefficient at $3l$ whenever
$3l<n$. All depths below $n$ can therefore be cancelled
successively using the indicated units and their powers. The
remaining logarithms lie in $3\OO_L$. For any nonnegative $t$
the different gives
\[
 \operatorname{Tr}_{L/B}(x^t\OO_L)
 \subseteq 3^{\lfloor (\delta(n)+t)/n\rfloor}\OO_B .
\]
To see the inclusion divide the ideal by the power of three on
the right and use containment in the inverse different.
At $t=n$ the exponent is at least $H$.

For unrestricted $H$ in the tables below, evaluate the character
on its own field of degree $d$ at all depths
$1\le m\le dH-\delta(d)-1$. In each instance $dH-\delta(d)>d/2$,
so logarithm preserves the deeper filtration. The trace bound
again kills that tail. The linear terms of the Artin--Hasse units
give every digit of each remaining depth. Thus the list of rows
\eqref{eq:row17}, in all six normal coordinates modulo $3^H$,
detects exactly the relations on units.

\subsection{Finite arithmetic and precision}
For a polynomial $J$ of degree $n$ use $J^*(t)=t^nJ(1/t)$.
Since $J^*$ is the product of $1-y t$ over all conjugates $y$,
\[
 \sum_{l\ge0}\operatorname{Tr}_{B(x)/B}(x^l)t^l
    =n-t(J^*)'(t)/J^*(t).
\]
Expand by the integral reciprocal recurrence. If
$c=\sum_{l<n} c_l x^l$, take the sum of $c_l$ times the
coefficient at $l+m3^j$, divide by $3^j$, and shift the six
normal coordinates forward by $j$ modulo six. Sum over $j$
as in \eqref{eq:row17}. The following bound holds for every
$k\ge0$:
\[
 \lfloor(\delta(n)+3^j)/n\rfloor-j
  =k-j+\lfloor 1/2+1/n+3^{j-k}/4\rfloor\ge0 .
\]
For $j\le k$ this is direct. For $j-k=1$ the floor is at least
one, and thereafter the real argument of the floor increases by
at least one at each step. In particular the divisions are exact
and changing $c$ by $3^H\OO_L$ leaves each row unchanged modulo
$3^H$. For the norm tests truncate at $m3^j\ge20n$. Then
$k+\lfloor m3^j/n\rfloor-j\ge H$, since at the first omitted term
$j\le k+4$ and $H\le k+1$. The inequality persists as the argument
triples. For the rows on a field of degree $d$ truncate at
$m3^j\ge d(H+j)$. It suffices to compute each numerator modulo
$3^{H+j}$, with $H+j\le21$ in the norm tests and $H+j\le16$
in the row tests. In each case the last retained $j$ is bounded
by setting $m=1$.

For the three outer fields use the following data. An array with
six columns represents $\sum_{l,b} c_{lb} y^l\theta_b$ on the
specified base, with both indices starting at zero.
\[
\begin{array}{c|cccrrr}
 e&\text{character}&Q&c&H&
 \#\text{ norm depths}&\text{order}\\\hline
8&\xi&A&\mathtt{chi}&7&1944&81\\
9&\alpha&D&\mathtt{c9}&8&5832&81\\
10&\beta&R&\mathtt{pos6}&9&17496&81
\end{array}
\]
At all the indicated norm depths the six entries vanish modulo
$3^H$ after substituting the trial images from the first three
lines of the embedding table. The error bounds exceed $H$ in each
case. The orders in the last column are computed on $Q$ by
subtracting from $H$ the least valuation of an entry of the
unit row and taking the corresponding power of three. Thus after
adjoining $K$ the three cyclic fields over $A^0,D^0,R^0$
are precisely $L_8,L_9,L_{10}$.

For each inner field let $Q=B(3^{1/4})$. This lies in every
$B(x)$ above since $x^n/3$ reduces to $\pm1$ and both signs
are fourth powers in $\mathbb F_9$. Hensel lifts a fourth root
of $x^n/3$ and division into $x^{3^k}$ gives the desired root.
The same argument applies to $A,D,R$. At $k=0$ this proves
equality of the fields. For $k>0$ put
\[
 c_*=\sum_{l=0}^5(-1)^l\theta_l,\qquad c=c_*,\qquad H=k+1 .
\]
The norm rows all vanish, with the tested values of $k$ being
$4,2$ at eight, $5,3,1$ at nine and $6,4,2$ at ten. The character
on $Q$ factors through the norm to $B$ and has order $3^k$.
Indeed $\log\OO_B^\times=3\OO_B$, $c_*$ is primitive for the
trace pairing and restricting to units of $B$ multiplies the
character by four, a unit. Hence these fields over $T$ are
nested, and each is stable under conjugation over $K$, since the
character on units is invariant under the tame substitutions.
Let $u$ on $D$ have coefficient $9c_*$ at $H=9$. This is the
restriction of the largest inner character at ten. At nine its
counterpart is $3u$, and at eight the corresponding row on $A$
has coefficient $9c_*$ at $H=7$.

\subsection{Automorphisms and character matrices}
In a two-row array the first row is a polynomial in the
uniformizer and the second multiplies $i$. For $e=8,9$, write
$d=36,108$ respectively, and $y=y_{e-6}$. Let $t,w$ denote
the substitutions given by $\mathtt{t}e,\mathtt{w}e$ respectively,
where the suffix is the height. Make the list of trial images
\[
 t^i w^j(y),\qquad 0\le j<d/4,\quad 0\le i<4,
\]
applying $w$ first and varying $i$ fastest. In the polynomial
ring reduce by $i^2+1$ for the imaginary unit and by the defining
polynomial for $y$ (the index $i$ in the display is an integer).
All $d$ images have valuation $1/d$, are pairwise distinct
modulo $27$ and solve the defining equation modulo $3^{14}$.
Since $\delta(d)/d<4$, they give all automorphisms, accurate modulo
$3^{10}$. In particular $A/B$ and $D/B$ are Galois. For $D$
the first four images have distinct linear residues modulo three.
They represent the four cosets over the tame quartic, since the
action on $3^{1/4}$ multiplies it in residue ratio by the
$27$th power of the linear residue.

On $R$ the trial image $\mathtt{w6}$ solves the defining equation
modulo $3^{12}$, has valuation $1/324$ and linear residue one.
It gives an automorphism $\sigma$ correct modulo $3^7$ since
$\delta(324)/324<5$. Substituting it successively, the first
$81$ images starting from the identity are distinct modulo nine.
Every substitution is integral and fixes $B$, so the same accuracy
persists by induction. This automorphism fixes the tame quartic,
by the linear residue as above and distinctness of the fourth
roots of unity in residue. As $[R^0:T]=81$, the extension $R^0/T$
is cyclic, and $\sigma^{27}$ generates
$\operatorname{Gal}(R^0/D^0)$. In particular $D^0$ is stable
under $\sigma$.

Compute character rows by \eqref{eq:row17}. For $A$ take $H=7$
and for $D,R$ use the common denominator $3^9$, so that the
coefficient for $\alpha$ becomes $3\cdot\mathtt{c9}$. The numbers
of depths are $160,592,1456$ respectively. For $D$ use also
$\rho$ with coefficient $\mathtt{pull1}$ at $H=9$. Subscripts on
$\alpha,\rho$ denote translates in the above order starting at
zero. Set
\[
 \psi=9\alpha_0+18\alpha_4
      =\ell_0+18(\alpha_4-\alpha_0),\qquad \ell_0=27\alpha_0 .
\]
This reduced expression uses $81\alpha=0$.
Let $\psi_i$ be its first four tame translates, $0\le i<4$,
and $\ell_i=27\alpha_i$. In particular $\psi_0=\psi$.

Here are all the transfer equalities needed, with restriction
always to inertia of the indicated larger field:
\begin{equation}\label{eq:transfer17}
\begin{aligned}
 \operatorname{res}_{D/A}\xi&=-3\alpha,\\
 3\beta&=\operatorname{res}_{R/D}\alpha,\\
 (\sigma-1)\beta&=\operatorname{res}_{R/D}\rho,\\
 (\sigma^{27}-1)\beta&=\operatorname{res}_{R/D}\psi .
\end{aligned}
\end{equation}
For a reproducible test take the coefficient difference on each
line. On the first line substitute $\mathtt{y3}$ for $y_2$ in
$\mathtt{chi}$, multiply by nine and add $9\cdot\mathtt{c9}$.
For the second and third
lines embed the right hand coefficients by $\mathtt{y4}$.
On the third left side substitute $\mathtt{w6}$ once into
$\mathtt{pos6}$ and subtract the original coefficient. To multiply
by $i$ in a substitution use the signed shift of the normal basis
above. All $592\cdot6$ differences on the first line and
$1456\cdot6$ on each of the next two lines vanish modulo $3^9$.

The last line can be deduced on the smaller field $D$.
Write $\bar\sigma=\sigma|_{D^0}$. The second line implies that
$\alpha$ restricts to a character of order $27$ since $\beta$
has order $81$. Thus $\ell_0$ is a nonzero character in the
restriction kernel. That kernel is exactly
$\langle\ell_0\rangle$, as $R^0/D^0$ is cyclic of degree three.
Also $w$ at height nine has linear residue one (the two linear
entries of $\mathtt{w9}$ are $1,0$ modulo three). Its $27$
distinct powers therefore run through
$\operatorname{Gal}(D^0/T)=\langle\bar\sigma\rangle$.
In the rows on $D$ used to form the character spans below, the
single sum needed is
\begin{equation}\label{eq:smalltrace18}
 \sum_{j=0}^{26}\rho_{4j}=18(\alpha_4-\alpha_0).
\end{equation}
Explicitly, for each of the $592$ depths and six basis entries
add the entries for $\mathtt{pull1}$ after the substitutions
$w^j$, then subtract $54$ times the difference of the entries
for $\mathtt{c9}$ at $w$ and at the identity. Each result is zero
modulo $3^9$. By equivariance of restriction, the third line
telescopes to
\[
 (\sigma^{27}-1)\beta
   =\operatorname{res}_{R/D}\sum_{j=0}^{26}\bar\sigma^j\rho
   =\operatorname{res}_{R/D}(\psi-\ell_0)
   =\operatorname{res}_{R/D}\psi .
\]
This avoids testing a new iterate on the field of degree $324$.

For the error at $\mathtt{y4}$ observe that all coefficients of
$3\cdot\mathtt{c9}$ and $\mathtt{pull1}$ are divisible by three.
This property is preserved under all the integral substitutions
defining $\psi$. Thus a change of valuation $>8$ in the trial
argument changes each such coefficient by valuation $>9$.
For $\mathtt{w6}$ every nonconstant coefficient of
$\mathtt{pos6}$ is divisible by $27$, gaining three digits.
The bound following \eqref{eq:row17} justifies these substitutions
even before dividing the traces by powers of three.

Denote the span of all translates of $\xi$ by $X_8$, that
of the $\alpha_j$ by $X$, and put
$Y=X+\langle\rho_j:0\le j<108\rangle$. Write $u_8$ for the
inner character on $A$ above. The row calculation gives the
following lists of exponents of nontrivial cyclic factors:
\[
\begin{array}{l|l|r}
 \text{spans with identical lists}&\text{exponents}&\log_3|\cdot|\\\hline
 X_8 &4,3,3,3,2,1&16\\
 X&4,4,4,4,3,2,1&22\\
 Y,\ Y+\langle u\rangle&4,4,4,4,4,3,2,1,1,1,1&29
\end{array}
\]
For each span stack its rows modulo $3^H$. Pick a nonzero entry
of least valuation $l$, put it first by swaps, divide its unit
part out of the first row and use multiples of this row to clear
the first column. The entry $3^l$ divides the rest of the row,
so column operations now clear the row without changing the
lower block. Record $H-l$, discard the first row and column and
repeat until zero. This is a reduction by invertible operations.
Thus equal orders of nested spans give equality.

\paragraph{Consequences of restriction.}
The remaining span inclusions follow without reducing larger
matrices. Indeed the second and third lines of
\eqref{eq:transfer17} imply
\[
 3\rho-(\bar\sigma-1)\alpha\in\langle\ell_0\rangle .
\]
Thus $3\rho\in X$ and, by translation, $3Y\subseteq X$.
Since $u\in Y$ this proves $3u\in X$. Moreover
$\operatorname{res}_{D/A}X_8=3X$ by the first transfer formula
and normality of $D^0/K$. The orders of $X_8$ and $3X$ are
$3^{16}$ and $3^{15}$, respectively. The restriction kernel on
all characters has order at most $[D^0:A^0]=3$, so it lies
entirely in $X_8$. The denominators in the definition of the
inner characters give $\operatorname{res}_{D/A}u_8=9u\in3X$.
It follows that $u_8\in X_8$.

Finally, $(\bar\sigma-1)\alpha\in3Y$, as
$\ell_0\in3Y$. Taking powers of $\bar\sigma$ and telescoping
shows $(w-1)\alpha\in3Y$. Consequently the reduced expression
for $\psi$ puts it in $27Y$. This group has dimension five
over $\mathbb F_3$ by the exponents above, and contains all the
$\ell_i$ and $\psi_i$ by invariance.

\paragraph{Five evaluations determine the commutator coordinates.}
In the ordered basis
$(\ell_0,\ell_1,\ell_2,\ell_3,\psi_0)$ the four rows for $\psi_i$
are
\begin{equation}\label{eq:coef17}
 (a_{ij})_{\substack{0\le i<4\\0\le j\le4}}=
 \begin{pmatrix}
 0&0&0&0&1\\
 0&-1&1&-1&-1\\
 -1&1&1&-1&1\\
 -1&1&-1&0&-1
 \end{pmatrix}\quad\text{over }\mathbb F_3 .
\end{equation}
To prove the basis assertion evaluate the five proposed basis
characters on
$1-a y_3,1-a^2 y_3,1-ia y_3,1-ia^2y_3,1-ia^2y_3^2$ and identify
$t/3$ modulo $\Z_3$ with $t$ modulo three. The result is
\[
 \begin{pmatrix}
 0&0&2&2&2\\0&1&2&2&0\\0&0&2&1&2\\0&2&2&2&0\\2&0&0&0&2
 \end{pmatrix},\qquad \det=8 .
\]
The determinant is a unit modulo three. Thus these five evaluations
are injective on all of $27Y$, by its dimension. On the same
units the four $\psi_i$ give, in order,
\[
 \begin{pmatrix}
 2&0&0&0&2\\
 1&0&1&0&0\\
 2&2&0&2&2\\
 1&1&1&2&0
 \end{pmatrix}.
\]
Multiplication by the inverse of the preceding square matrix
on the right gives \eqref{eq:coef17}. There is no need to compare
all unit coordinates of each proposed linear combination.
For these evaluations one can use $-\sum_{h=1}^{4095} z^h/h$ for $\log(1-z)$ in this
minor. Indeed $v(z)\ge1/108$, and for $h\ge4096$ we have
$h/108-\log_3 h>9$. In particular
\begin{equation}\label{eq:five17}
 \langle\ell_i,\psi_i:0\le i<4\rangle=27Y,\quad
 \dim_{\mathbb F_3}(27Y)=5,\quad
 \psi_i\notin\langle\ell_0,\ldots,\ell_3\rangle .
\end{equation}
This finishes the finite calculation. We next deduce the field
and group statements from these data.

\subsection{Restriction from nine to eight}
The normal closures of $L_8,L_9$ over $K$ contain $A^0,D^0$
respectively, both Galois over $K$. By the cyclic character
calculation the groups above those bases have duals $X_8,X$.
Indeed all automorphisms of each base extend to the algebraic
closure, and two lifts give the same character by abelianity
of the cyclic extension. The rows for the inner fields lie in
the respective spans. Consequently these normal closures are
$E_8,E_9$ themselves, with wild exponents $2+16=18$ and
$3+22=25$. Taking the stabilizer amounts on the dual side to
dividing out by $\xi$ or $\alpha$. Each has order $81$, the
largest cyclic order. A unit coordinate on such a factor permits
using the character itself as a generator of that factor. This
gives the two abelian stabilizers in Theorem~\ref{th:joint17}.

Every automorphism of $A^0/K$ lifts to one of $D^0/K$ by normality.
The first line of \eqref{eq:transfer17} therefore gives the whole
span $3X$ for the compositum $E_8D^0$ over $D^0$. In particular
$E_8D^0\subseteq E_9$. Now
\[
 [E_8D^0:K]=4\cdot3^3 |3X|=4\cdot 3^{3+15}=[E_8:K].
\]
Thus $D^0\subseteq E_8$ and $E_8\subseteq E_9$. By restriction
$\operatorname{Gal}(E_9/E_8)$ has dual $X/3X\simeq C_3^7$.

\subsection{Transfer from nine to ten}\label{s:transfer17}
The second line of \eqref{eq:transfer17} gives order $27$ for
the restriction of $\alpha$ to $R^0$. The extension cut out
there is $L_9R^0/R^0$, of degree
$[L_9:L_9\cap R^0]$. Hence $[L_9\cap R^0:D^0]=3=[R^0:D^0]$.
This proves
\[
 R^0\subset L_9\subset L_{10},\qquad
 R^0/D^0\ \text{is cut out by }\ell_0=27\alpha .
\]
Here the second inclusion uses that $3\beta$ is a multiple of
$\beta$. Taking normal closures puts $E_9$ in the outer normal
closure at ten.

Let $M$ be the field over $D^0$ dual to $Y$. It is normal over
$K$ since $D^0/K$ is Galois and $Y$ is stable under its group.
The field of $\operatorname{res}_{R/D}\rho$ lies in the outer
normal closure at ten by the third line of \eqref{eq:transfer17}.
It is the compositum of $R^0$ and the field cut out by $\rho$
over $D^0$. The outer normal closure therefore contains $M$
by conjugation. Since $u\in Y$, it contains the inner fields as
well. Thus it equals $E_{10}$.

Choose lifts $\tau_i$, $0\le i<4$, of the four tame representatives
in the order of the substitutions on $D$, taking $\tau_0=1$.
Set $R_i^0=\tau_iR^0$, $\beta_i=\tau_i\beta$. Put
\[
 P=\operatorname{Gal}(E_{10}/D^0),\qquad
 C=\operatorname{Gal}(E_{10}/M),\qquad P/C=Y^\vee .
\]
Here $Y^\vee$ denotes the additive character dual of $Y$. The characters
of $Y$ are now viewed on $P$. Each $\beta_i$ is a character
on $H_i=\ker\ell_i$ in $P$ since the cyclic extension over
$R_i^0$ lies in $E_{10}$. There $3\beta_i=\alpha_i|_{H_i}$.
All conjugates of $L_{10}$ arise by first lifting powers of
$\sigma$ and then applying some $\tau_i$. Indeed $R^0/T$ is
cyclic, a lift fixing $R^0$ preserves $L_{10}$, and the $\tau_i$
cover the four cosets over $T$. For $j\ge0$ telescoping gives
\[
 (\sigma^j-1)\beta
   =\operatorname{res}_{R/D}\sum_{l=0}^{j-1}\sigma^l\rho .
\]
The sum is in $Y$. Hence on $C$ every such character in sector
$i$ equals $\beta_i$, with order dividing three. Their restrictions
separate elements of $C$ because all outer fields generate
$E_{10}$. We have an injection
\begin{equation}\label{eq:inj17}
 C\longrightarrow C_3^4,\qquad c\longmapsto(\beta_i(c))_{i<4}.
\end{equation}
Each coordinate is invariant under $P$, since conjugation over
$D^0$ preserves each $R_i^0$ and acts there by a conjugate of
a power of $\sigma^{27}$. Thus $C$ is central, and $P'\subseteq C$.

\subsection{A commutator formula for any number of sectors}
We isolate the input needed to calculate the central part. For this
paragraph write $C_p$ additively as $\mathbb F_p$ by $t/p\mapsto t$.
Use $[g,b]=g^{-1}b^{-1}gb$.

\begin{proposition}[Character differences on index-$p$ subgroups]
\label{p:wedges17}
Let $P$ be a finite group with $P'\subseteq C\subseteq Z(P)$,
$C$ elementary abelian. Let $\ell_i,\psi_i:P/C\to\mathbb F_p$
be characters, with each $\ell_i$ nonzero. On $H_i=\ker\ell_i$
let $\beta_i$ be an additive character into $\Q/\Z$.
Assume the restrictions to $C$ separate its points. Suppose that
for some $s_i$ with $\ell_i(s_i)=m_i\ne0$ one has
\[
 \beta_i(s_i^{-1}bs_i)-\beta_i(b)=\psi_i(b),\qquad b\in H_i,
\]
using the indicated identification for the right side.
For any subgroup $U\le P$ one has
\[
 \begin{aligned}
 \beta_i([g,b])&=-m_i^{-1}(\ell_i\wedge\psi_i)(g,b)
                        &&(g,b\in P),\\
 \log_p|U'|&=\dim_{\mathbb F_p}
  \langle(\ell_i\wedge\psi_i)|_U:i\rangle,\qquad
 Z(U)=\bigcap_i\operatorname{rad}((\ell_i\wedge\psi_i)|_U).
 \end{aligned}
\]
Here the radical is pulled back to $U$. In particular if the
$\ell_i$ are independent and each $\psi_i$ is outside their
span, then $C=P'$ and its rank equals the number of indices.
\end{proposition}
\begin{proof}
The commutator is multiplicative in each argument since its image
is central. It factors through $P/C$, then through its quotient
by $p$th powers. Each coordinate under $\beta_i$ is alternating.
On pairs from $H_i$ it vanishes because $\beta_i$ is a character.
On $(s_i,b)$ with $b\in H_i$ the defining equation gives
$-\psi_i(b)$, since $[s_i,b]=(s_i^{-1}bs_i)^{-1}b$.
The displayed wedge has these same values with the stated factor.
Every element is a power of $s_i$ times an element of $H_i$.
This proves the coordinate formula. Restrict to $U$ and linearize
on the exterior square of the image of $U$ in the elementary
quotient. Its image identifies with $U'$ because the coordinates
separate points on $C$. The rank equals the row rank of the
alternating forms, and the common radical characterizes centrality.
For the last assertion choose $g_i$ whose $\ell$-values vanish
except at $i$, and $b_i$ annihilated by all $\ell_j$ with
$\psi_i(b_i)\ne0$. Such elements exist by duality on the elementary
quotient. The commutator has only the $i$th coordinate nonzero.
This proves surjectivity onto all coordinates.
\end{proof}

Apply the proposition with $p=3$, identifying the finite
$3$-primary character targets with their counterparts in $\Q/\Z$.
Choose $s_i$ inducing the translate of $\sigma^{27}$ on $R_i^0$.
The last identity of \eqref{eq:transfer17} gives the required
difference on $H_i$. Any other lift differs by an element of
$H_i$, so gives the same difference. Taking the $s_i$ to be
conjugate lifts gives a common $m_i=m=\pm1$. The independence
in \eqref{eq:five17} yields
\begin{equation}\label{eq:degree17}
 C=P'\simeq C_3^4,\qquad |P|=3^{29+4},\qquad
 h_{10}=3+29+4=36 .
\end{equation}
For each wedge the two linear forms are independent, so its radical
is their common kernel. By \eqref{eq:five17} this gives
\[
 Z(P)/C=\operatorname{Ann}_{Y^\vee}(27Y),\qquad P/Z(P)\simeq C_3^5 .
\]
Here $\operatorname{Ann}$ denotes annihilator for the evaluation
pairing. This identifies the source of the failure of the quadratic
prediction. The abelian span over $D^0$ adds seven powers of three
from $X$ to $Y$, then the four independent commutators give four
more.

\subsection{The two successive layers over the eighth field}
Put $U=\operatorname{Gal}(E_{10}/E_8)$ and
$V=\operatorname{Gal}(E_{10}/E_9)$. We have
\[
 U/C=\operatorname{Ann}(3X),\qquad V/C=\operatorname{Ann}(X).
\]
Since $3Y\subseteq X$, we have $27Y\subseteq3X$ and therefore
$V\subseteq U\subseteq Z(P)$. Every $g\in U$ belongs to every
$H_i$. Also $g^3\in C$ if and only if $g$ annihilates $3Y$.
In that case $g^3=1$ exactly when all
$\beta_i(g^3)=\alpha_i(g)$ vanish, by \eqref{eq:inj17}. Now
\[
 3Y+\langle\alpha_0,\ldots,\alpha_3\rangle=X .
\]
Indeed the left side is contained in the right. The four
characters are independent modulo $3Y$ by multiplying a relation
by $27$, since $81Y=0$ and the $\ell_i$ are independent. The
profile of $Y$ gives $\log_3|3Y|=29-11=18$, so the left side
has length $22$. We conclude that $U[3]=V$. The orders are
$3^{18}$ and $3^{11}$ respectively by the degree calculation.
The dual of $U/V$ is $X/3X$, killed by three. Thus $U$ has
exponent at most nine, and the orders of $U$ and $U[3]$ give
\[
 U\simeq C_9^7\times C_3^4,\qquad V\simeq C_3^{11}.
\]

\subsection{A presentation and simultaneous stabilizers}
The five independent generators of $27Y$ in \eqref{eq:five17}
permit an explicit presentation for $P$. We state the details
also for the subgroups obtained by fixing one root in each of
several different tame sectors. Start with the four choices
$\tau_i L_{10}$. For $J\subseteq\{0,1,2,3\}$ put
\[
 S_J=\{g\in P:\ g\text{ fixes }\tau_i L_{10}
                  \text{ pointwise for each }i\in J\}.
\]
Thus $S_\varnothing=P$, $S_{\{0\}}=S_{10}$.
Write $r=4-|J|$ and $W=C_{27}\times C_9\times C_3^4$.

\begin{proposition}[The stabilizers in distinct sectors]\label{p:sectors17}
With the notation above,
\[
 S_J'\simeq C_3^r,\qquad
 S_J/S_J'\simeq C_{81}^{r+1}\times W .
\]
If $r>0$ then $S_J$ has exponent $243$, class two and
\[
 Z(S_J)\simeq C_{81}^r\times C_{27}\times W,\qquad
 S_J/Z(S_J)\simeq C_3^{r+1}.
\]
At $r=0$ the group is abelian. These isomorphism types and the
presentation below hold for any choice of one outer root in each
of the specified sectors.
\end{proposition}
\begin{proof}
Choose $\lambda_4\in Y$ with $27\lambda_4=\psi_0$, and set
$\lambda_j=\alpha_j$ for $0\le j<4$. Since the five multiples
by $27$ are independent, the $\lambda_j$ generate a direct
summand $C_{81}^5$ of $Y$. In detail, write $Y=C_{81}^5\times W$
using the computed profile. The first five coordinates of the
$\lambda_j$ give an invertible matrix modulo three and therefore
modulo $81$. Their span projects isomorphically onto the first
factor and is complementary to $W$.

For $0\le j\le4$ lift the dual generators to $g_j\in P$,
taking values $\lambda_i(g_j)=m\delta_{ij}/81$ and annihilating
the complement. Choose lifts of the dual generators of the
complement as well, annihilating all $\lambda_i$. For $i<4$
and $j\ne i$, $g_j\in H_i$ and $3\beta_i(g_j)=\alpha_i(g_j)=0$.
This also holds for each complementary lift. Since the map in
\eqref{eq:inj17} is onto, we can make all these $\beta_i$-values
zero at once by multiplying each lift by a suitable element of
$C$. No adjustment is imposed on the undefined $\beta_i(g_i)$.

For $i<4$ put $z_i=g_i^{81}\in C$. Then
\[
 \beta_i(z_i)=9\alpha_i(g_i^3)=27\alpha_i(g_i)=m/3,
 \qquad \beta_j(z_i)=0\quad(j\ne i).
\]
Indeed $g_i^3\in H_i$, so $27\beta_i(g_i^3)=9\alpha_i(g_i^3)$.
It follows that these four $z_i$ form a basis of $C$ and the
$g_i$ have order $243$. The element $g_4$ has order $81$ and
the complementary lifts retain their orders in $P/C$, since
raising to those orders lands in $C$ and all four coordinates
then vanish. Those complementary lifts are central by the
description of $Z(P)$ and generate a copy of $W$.

For the following display put $z_4=1$ and $a_{4j}=0$.
The full presentation for $P$ consists of the indicated central
factor $W$, the generators $g_0,\ldots,g_4$ of the given orders,
centrality of the $z_i=g_i^{81}$ for $i<4$, and
\begin{equation}\label{eq:presentation17}
 [g_i,g_j]=z_i^{-a_{ij}}z_j^{a_{ji}}\qquad(0\le i<j\le4).
\end{equation}
To verify the signs, apply Proposition~\ref{p:wedges17}. Only
coordinates $i$ and $j$ can survive. The $i$th value is
$-\psi_i(g_j)=-ma_{ij}/3$ in the additive target, and for
$j<4$ the $j$th is $ma_{ji}/3$, proving the relations.
The generators cover $P/C$ and contain $C$. Conversely the
relations collect every word into the ordered product of the
five powers and a member of $W$. There are at most
$243^4\cdot81\cdot|W|=3^{33}$ such products. By \eqref{eq:degree17}
this upper bound is attained, so there are no further relations.

The subgroup $S_J$ has the same presentation with the generators
$g_i$ for $i\in J$ omitted. Indeed an element fixing $\tau_i L_{10}$
annihilates $\alpha_i$, so in the collected word its exponent
at $g_i$ is a multiple of $81$. The remaining test on $H_i$ is
$\beta_i=0$. By the adjustment of the lifts this forces the
multiple of $81$ to be zero modulo $243$. Conversely the other
generators all pass the test. The normal forms remain unique.
For each surviving $i<4$, $[g_i,g_4]=z_i^{-a_{i4}}$ with
$a_{i4}\ne0$, so the derived group is precisely the span of the
surviving $z_i$. This gives the claimed abelianization.
If $r>0$, commuting with $g_4$ forces every surviving exponent
at $i<4$ to be divisible by three, by independence of the $z_i$.
Commuting also with one surviving $g_i$ forces the exponent at
$g_4$ to be divisible by three. Conversely all cubes are central
by \eqref{eq:presentation17}. The centre is therefore the product
of these cyclic cube groups and $W$. When no $i<4$ remains the
presentation is abelian.

Finally, for a different choice of root in a sector the
corresponding $\beta_i$ differs on $H_i$ by restriction of some
$\eta_i\in Y$, by the telescoping formula of
Section~\ref{s:transfer17}. The subgroup $H_i$ is unchanged
because $R^0/T$ is normal. Use $\alpha_i+3\eta_i$ in place of
$\alpha_i$ in the choice of dual generators. It has the same
multiple by $27$ as before. The conjugation difference on $H_i$
is unchanged, since $\eta_i$ is defined on $P$. Thus the same
presentation follows. This proves the proposition.
\end{proof}

Taking $J=\{0\}$ proves the remaining assertions of
Theorem~\ref{th:joint17}. The presentation is over $D^0$.
An action and extension data over $K$ would still be required
to present the absolute splitting group.

\subsection{Integer arrays for the three heights}\label{s:witness17}
The source file \texttt{witness17.tex} contains the exact integers.
The five arguments of each \texttt{\string\CoefficientTable}
are the name, row count, column count, check value and entries in
row order, separated by spaces. In a one-row array read powers in
increasing order from zero. In two-row and six-column arrays use
the bases specified above. The name $\mathtt{J10\text{-}8}$, for
example, means $J_{10,8}$. For entries $v_1,\ldots,v_N$ the
check value is $\sum_{j=1}^N jv_j\bmod 1000003$.
The check values serve only to detect copying errors. The proof
uses the actual entries in the stated congruences.
\input{witness17}

\clearpage
\section{Limitations and open problems}
\enlargethispage{2\baselineskip}
The finite invariant, the digit formula, the regular discriminant
valuation and the unboundedness result of Li and Sun
\cite[Theorem 6.2, Corollary 6.5 and Remark 6.6]{LS} are prior
results. In particular their formula at the original singular
residue subtracts $\frac12v(F(1))$ from $nd$. Our discriminant
unit in Theorem~\ref{th:A} at that residue is for the lifted
polynomial. We distinguish the sign partition, its congruences,
and the second-height index test from the input identities.
No claim of absolute priority is made.

For three or more vanishing digits the coefficient bounds still
apply. They do not determine all cluster depths or ramification
breaks. We also leave open the exact splitting field of the
separable square root in Proposition~\ref{prop:zero} at large
multiplicities. In particular the finite test does not give a
short formula for the patterns $p^2$ and $p^2+1$. For the four modular signatures and the parameter classes in
\eqref{eq:three14}, Theorem~\ref{th:four14} determines
the rank at the third height. Theorem~\ref{th:tower15} disproves
universal sharpness of the divisor of Corollary~\ref{cor:half}.
The norm recursion of Theorem~\ref{th:normtower16} applies without
the restrictions on the shallow correction.
A closed expression for the successive ranks is open, even
for the single singular disc at three beyond height ten.
The exact values at nine and ten come from Theorem~\ref{th:joint17}.
A quadratic extrapolation from five through nine fails. This
excludes neither eventual polynomial growth nor an asymptotic
quadratic equivalent.
Theorem~\ref{th:correction16} gives an alternative at any
height when the relative norm equations have small depth
and the corrected characters have full order. Neither
condition has been established uniformly.
The new distances concern one sign at a time. No assertion about independence of periods
is needed.

\section{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{I/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

Directory \texttt{I/} of the computational supplement contains
the source listings, inputs and logs. The program \texttt{check.py} uses Python's standard library
and exact rational arithmetic. It checks the first possible
coefficient valuations at nonzero boundary, the quadratic test inputs and the
displayed examples at rational residues. An independent binomial formula and Horner composition
check the coefficients modulo $p^5$. The file
\texttt{tests.txt} records the run. The script \texttt{zero\_check.py}
also compares the terminating cases with the squares of Legendre
polynomials for 204 pairs of parameters and checks the coefficient
tests on 307 rational discs, counting each pair once. Its output
is \texttt{zero\_tests.txt}. Field indices reported in the tests
are predictions of the theorems, not independent splitting-field
computations. The additional script \texttt{higher\_tests.py}
checks the two Taylor rows at seven independently and tests
2,280 extracted coefficients and 439 paired slopes across
1,624 rational discs. It includes both nonzero and vanishing
boundaries. These diagnostics do not evaluate the Kummer ranks.
The separate calculation in Section~\ref{sec:additive}
uses Python with \texttt{python-flint} 0.9.0. Its output is
\texttt{rank12.txt}, \texttt{quadratic12.txt} and
\texttt{uniform13.txt}. A further check in
\texttt{return13.py} tests the two-step estimate of \cite{Return}
by direct integer moments on $99$ regular discs at the four
levels, with two lifts, four lengths and three rows per disc.
This includes two negative signs at level one for $p=37$.
The parameters are obtained using the polynomial in
\eqref{eq:clausen13} and the rational $j$-functions of
\cite[Table~7]{Maier}, with the Fricke change of parameter.
The output is \texttt{return13.txt}. The calculation of $294$ has two mathematical proofs here.
The second uses the valuation of a difference of two roots,
without constructing their compositum computationally.

The additional script \texttt{four14.py} checks the Taylor
identities of Theorem~\ref{th:four14} on the four signatures
through $37$, with shifts and boundary changes through $13$.
It uses integral parameter representatives and \texttt{python-flint}.
Its columns in \texttt{four14.txt} group the local data by the
rank formula. The separate \texttt{sectors14.py} solves the full
implicit equation on both signs and all sectors for the four
examples at seven and computes matrix ranks directly. The data
in \texttt{sectors14.txt} include the ramified signs.

The finite calculations in Section~\ref{sec:tower15} are
recorded in \texttt{norm15.txt} and \texttt{even15.txt}.
The first file includes failed congruences as diagnostics.
Failure of one sufficient test alone would not prove strictness.
The two incompatible operator equations give the obstruction.
The general congruence system of Proposition~\ref{prop:normgeneral15}
is proved here but has not been implemented.

For Section~\ref{sec:heights17}, the integer input arrays of
V.~Men\dj{}u\v{s}i\'c, the recurrence for each finite check and
the matrix reduction are part of this manuscript and its source.
The computations use exact integer arithmetic. An additional
check of the three identities at height ten and of the
commutator coordinates uses ordinary units $1-bx^l$ in place
of Artin--Hasse units. At each depth take $b$ in the integral
basis $1,a,a^2,i,ia,ia^2$ of $B$. The leading coefficients
span the residue field at every depth. The same trace bound
applies to the logarithm series by replacing $3^j$ by $h$
and $j$ by $v_3(h)$ in the corresponding summand estimate.
The two computations agree. The driver
\texttt{verify\_all.py} checks the height calculations in
\texttt{h67/}, \texttt{h89/} and \texttt{h10/}. The independent
unit computations are in \texttt{ordinary/}.

\subsection*{Provenance statement}
ChatGPT and Codex assisted with mathematical derivation,
literature checks, computation and drafting. The authors are
responsible for the statements and arguments.


\begin{thebibliography}{9}
\bibitem{LS}
Y.-T. Li and Z.-H. Sun,
\emph{Supercongruences and local splitting of hypergeometric
truncations}, HexagonMath (30 December 2026),
\href{https://hexagonmath.org/2612.11271v1}{2612.11271v1}.
\bibitem{Return}
V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
\emph{Prime dilations on supersingular discs and weighted
supercongruences at CM parameters}, companion manuscript,
30 December 2026, Sections~2, 3 and~6.
\bibitem{CFT15}
K.~S.~Kedlaya, \emph{Notes on class field theory},
\href{https://kskedlaya.org/cft/sec_localrecip.html}{Section~4.1},
local reciprocity and norm limitation.
\bibitem{Stacks}
The Stacks Project Authors,
\emph{Galois extensions and ramification},
\href{https://stacks.math.columbia.edu/tag/09E3}{The Stacks Project, Tag 09E3}.
\bibitem{Kummer}
The Stacks Project Authors,
\emph{Kummer extensions},
\href{https://stacks.math.columbia.edu/tag/09I6}{The Stacks Project, Tag 09I6}.
\bibitem{Elder}
G.~G. Elder, \emph{Ramified extensions of degree $p$ and their
Hopf--Galois module structure}, 2015,
\href{https://arxiv.org/abs/1511.05503}{arXiv:1511.05503}.
\bibitem{Sun14}
Z.-H.~Sun, \emph{Ramanujan-type supercongruences involving
$\binom{2k}k\binom{3k}k\binom{6k}{3k}$}, HexagonMath (2026),
\href{https://hexagonmath.org/2612.10570v1}{2612.10570v1}.
\bibitem{Maier}
R.~S.~Maier, \emph{On rationally parametrized modular equations},
\href{https://arxiv.org/abs/math/0611041}{arXiv:math/0611041}.
\end{thebibliography}
\end{document}